\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite}
\usepackage{needspace}
\usepackage{enumitem}
\usepackage{thmtools}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}

\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{question}{Question}{Questions}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\Crefname{theorem}{Theorem}{Theorems}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{question}{Question}{Questions}
\Crefname{definition}{Definition}{Definitions}
\Crefname{section}{Section}{Sections}

\newcommand{\Ch}{\mathfrak C}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Vcal}{\mathcal V}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sel}{\mathcal S}
\newcommand{\C}{\mathbb C}
\newcommand{\Primes}{\mathcal P}
\newcommand{\Xs}{\mathfrak X}
\newcommand{\1}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\pair}[3][x]{\langle #2,#3\rangle_{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}

\providecommand{\Z}{\mathbb Z}
\providecommand{\N}{\mathbb N}
\providecommand{\Q}{\mathbb Q}
\providecommand{\ee}{\mathrm e}
\providecommand{\op}{\operatorname}
\providecommand{\cA}{\mathfrak A}
\providecommand{\cF}{\mathcal F}
\providecommand{\cJ}{\mathcal J}
\providecommand{\cK}{\mathcal K}
\providecommand{\cL}{\mathcal L}
\providecommand{\cR}{\mathcal R}
\providecommand{\cT}{\mathcal T}
\providecommand{\GR}{\Gamma_{\R}}
\providecommand{\SU}{\mathrm{SU}}
\providecommand{\Res}{\operatorname*{Res}}
\providecommand{\GC}{\Gamma_{\C}}
\providecommand{\Th}{\Theta}
\providecommand{\scrit}{\sigma_*}
\providecommand{\Dr}{\Pi}
\providecommand{\OmD}{\dd\Omega}
\providecommand{\bb}{\mathbf b}
\providecommand{\Pstar}{P_*}
\newcommand{\nw}[1]{\lVert#1\rVert_w}
\providecommand{\nx}[1]{\lVert#1\rVert_{\cF}}
\providecommand{\ord}{\operatorname{ord}}

\hypersetup{pdftitle={The Riemann hypothesis, the orthogonality conjectures and the degree conjecture fail in the Selberg class},
  pdfauthor={Qiyuan Gu and Jonas Iskander},
  pdfsubject={Prime sums, functional equations and zeros of Dirichlet series in the Selberg class}}
\title{The Riemann hypothesis, the orthogonality conjectures\\and the degree conjecture fail in the Selberg class}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA.\@ Email: \texttt{phoenix1203@uchicago.edu}.}
\and Jonas Iskander\thanks{University of Cambridge, Cambridge, UK.\@ Email: \texttt{jli27@cam.ac.uk}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Selberg's orthogonality conjectures predict that the matrix of prime sums of distinct primitive functions is the identity times $\log\log x$, up to bounded error. We determine all possible leading matrices in each integer degree $d\ge5$ for Euler products with $d$ distinct unimodular parameters at every prime. In particular, two primitive functions can have diagonal sums $\tfrac12\log\log x+O(1)$ and mixed sum $-\tfrac12\log\log x+O(1)$. Both functions violate the Riemann hypothesis, the Lindel\"of hypothesis and the density hypothesis.

In each integer degree $d\ge11$ we construct a second pair with all three sums equal to $\log\log x+O(1)$. Every primitive Dirichlet twist preserves these main terms and gives distinct primitive functions satisfying the Riemann hypothesis. We disprove Piatetski-Shapiro's converse conjecture in every integer degree $d\ge9$.

For each real $d>3$ we construct a primitive function of degree $d$ whose completion has no zeros on the critical line. Its zero-density exponent is $\min\{1,d(1-\sigma)\}$ simultaneously for $1/2\le\sigma<1$, even for simple zeros alone.
\end{abstract}

\section{Introduction}

Can one read the factorization of an $L$-function from its coefficients at the primes? In his 1989 Amalfi lecture Selberg~\cite{Sel} proposed a class $\Sel$ of Dirichlet series defined by analytic continuation, a functional equation, the Ramanujan bound and an Euler product. His orthogonality conjectures would recover the multiplicity of every primitive factor from a single prime sum. We recall the axioms in \Cref{sec:products}. For surveys see Perelli~\cite{Per1,Per2}.

A function $P\in\Sel$ is \emph{primitive} if $P\ne1$ and every factorization $P=GH$ in $\Sel$ has $G=1$ or $H=1$. For $F,G\in\Sel$ with Dirichlet coefficients $a_F(n),a_G(n)$ we write
\[
 \pair{F}{G}=\sum_{p\le x}\frac{a_F(p)\overline{a_G(p)}}p
\]
and call this sum \emph{diagonal} if $F=G$ and \emph{mixed} otherwise. For primitive characters $\chi,\chi'$, Mertens' theorem and the prime number theorem in progressions~\cite{Mer,Dav} give
\[
 \pair{L(s,\chi)}{L(s,\chi')}=\1_{\chi=\chi'}\log\log x+O(1).
\]
Selberg proposed the following generalization, in the formulation of Murty~\cite{Mur}.

\begin{conjecture}[Selberg, Conjecture~A]\label{conj:diag}
For every $F\in\Sel$ with $F\ne1$ there is a positive integer $n_F$ such that $\pair FF=n_F\log\log x+O(1)$.
\end{conjecture}

\begin{conjecture}[Selberg, Conjecture~B]\label{conj:mixed}
For primitive $F,G\in\Sel$ we have \textup{(i)} $\pair FF=\log\log x+O(1)$ and \textup{(ii)} $\pair FG=O(1)$ if $F\ne G$.
\end{conjecture}

Under \Cref{conj:mixed}, the coefficient of $\log\log x$ in $\pair FP$ would count the occurrences of $P$ in a primitive factorization of $F$. Murty~\cite[Propositions~2.4--2.5 and Theorem~3.1]{Mur} deduced unique factorization in $\Sel$ and Artin's holomorphy conjecture. Bombieri and Hejhal~\cite[Section~3]{BH} used quantitative orthogonality to study zeros of linear combinations of Euler products.

For unitary cuspidal representations of $\GL_m$ over $\Q$, Rankin--Selberg theory gives the diagonal relation under a hypothesis on prime powers that Rudnick and Sarnak verified for $m\le3$~\cite[Section~1 and Proposition~2.4]{RS}. Liu, Wang and Ye~\cite[Corollary~1.5]{LWY} proved orthogonality for two such representations of ranks $m,m'$ when at least one is self-contragredient, unconditionally for $m,m'\le4$ and under the prime-power hypothesis in general.

We disprove \Cref{conj:diag,conj:mixed}. Even when both diagonal sums have the predicted main term, the mixed sum of two distinct primitive functions can have that same main term. This remains possible under the Riemann hypothesis for every primitive Dirichlet twist.

\subsection{Prime sums}

The functional equation determines the degree $d_F$ of $F\in\Sel$ (\Cref{sec:products}). We begin with functions of integer degree $d$ whose local degree is $d$ at every prime and whose Euler products have the form
\begin{equation}\label{eq:unit}
 F(s)=\prod_p\prod_{j=1}^{d}(1-\alpha_{p,j}p^{-s})^{-1},
 \qquad |\alpha_{p,j}|=1,\qquad
 \alpha_{p,j}\ne\alpha_{p,j'}\quad(j\ne j').
\end{equation}
For $F_1,\ldots,F_N$ of this form, the column $w_p=(a_{F_j}(p))_{j=1}^N$ has entries of modulus at most $d$. Dividing the matrix of prime sums by $\sum_{p\le x}1/p$ gives a convex combination of the matrices $w_pw_p^*$. Every point of the resulting convex hull occurs as a limit, with bounded error in the unnormalised sums.

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:range}
Let $d\ge5$ and $N\ge1$ be integers. A Hermitian matrix $\mathbf M$ of order $N$ occurs in
\begin{equation}\label{eq:range}
 \big(\pair{F_j}{F_l}\big)_{j,l=1}^{N}=\mathbf M\log\log x+O(1)
\end{equation}
for pairwise distinct primitive functions $F_1,\ldots,F_N\in\Sel$ of degree $d$ with Euler products \eqref{eq:unit} if and only if
\[
 \mathbf M\in \mathcal C_{d,N}:=\overline{\operatorname{conv}}\{ww^*:w\in\C^N,\ |w_j|\le d\}.
\]
One may take all $F_j$ entire with the same functional equation. For functions with real coefficients the same assertion holds with $w\in\R^N$.
\end{theorem}

For $w=(1,-1)^{\mathsf T}/\sqrt2$ we obtain distinct real-coefficient primitive functions with
\begin{equation}\label{eq:counterpair}
 \big(\pair{F_i}{F_j}\big)_{i,j=1}^2
 =\frac{\log\log x}{2}\begin{pmatrix}1&-1\\-1&1\end{pmatrix}+O(1).
\end{equation}
The diagonal entries contradict \Cref{conj:diag} and part~(i) of \Cref{conj:mixed}, and the mixed entry contradicts part~(ii). Neither function is automorphic (\Cref{cor:nonauto}). We can choose this same pair so that each function has infinitely many zeros in $1/2<\Real s<1$, disproving the generalized Riemann hypothesis for the Selberg class. Both also violate the density and Lindel\"of hypotheses (\Cref{thm:density,cor:lindelof}).

The choice $w=(1,1)^{\mathsf T}$ gives $\log\log x+O(1)$ for all three sums, again with infinitely many zeros off the critical line. Without \eqref{eq:unit} the diagonal sums can grow as fast as $\log x$ (\Cref{thm:large}). Strict positivity of all coefficients is compatible with a mixed sum of $\log\log x+O(1)$ (\Cref{j8:sec:proofs}).

\subsection{Orthogonality under the Riemann hypothesis}

The Riemann hypothesis for $F\in\Sel$ asserts that its zeros in $0<\Real s<1$ lie on $\Real s=1/2$. It implies $\pair FF\ll_F\log\log x$ (\Cref{thm:rhdiag}). The mixed sum can attain this order even if the hypothesis holds for every twist.

Let $\Ch$ denote the primitive Dirichlet characters, including $\chi_0$ of conductor one. The twist $F_\chi$ has coefficients $a_F(n)\chi(n)$. We specify the archimedean parameters indexed by $L$ and the functional equation in \eqref{eq:twdata} and \eqref{eq:twfe}.

\begin{theorem}\label{thm:twists}
For every integer $d\ge11$ and all sufficiently large integers $L$ there are two self-dual irreducible admissible representations $\Pi_+,\Pi_-$ of $\GL_d(\mathbb A_{\mathbb Q})$ with trivial central character. Both are everywhere tempered and locally generic, regular algebraic at infinity and unramified at every finite prime, with distinct Satake parameters. Neither is nearly equivalent to an automorphic representation.

Let $F_\pm$ be their finite standard $L$-functions. For each $\chi\in\Ch$, the functions $F_{+,\chi}$ and $F_{-,\chi}$ are distinct primitive entire members of $\Sel$. Their completions are entire of finite order, bounded in vertical strips, satisfy \eqref{eq:twfe} and have all their zeros on $\Real s=1/2$. Moreover
\[
 \big(\pair{F_{i,\chi}}{F_{j,\chi}}\big)_{i,j\in\{+,-\}}
       =\log\log x\,\begin{pmatrix}1&1\\1&1\end{pmatrix}+O_\chi(1).
\]
\end{theorem}

In every integer degree $d\ge9$ all the twists can also have bounded diagonal sums while remaining primitive and satisfying the Riemann hypothesis (\Cref{thm:rh}). In these degrees we disprove Piatetski-Shapiro's conjecture that character twists suffice in the converse theorem for $\GL_d$ (\Cref{cor:ps}).

The failure of orthogonality extends to its predicted consequence for factorization. Neither $\Sel$ nor its submonoid satisfying the Riemann hypothesis has a prime element. Already in degree seven a function satisfying the Riemann hypothesis has two distinct factorizations into primitive functions (\Cref{thm:noprime,thm:ufd}).

\subsection{Degree and zeros}

The degree conjecture asserts that $d_F$ is a nonnegative integer for every $F\in\Sel$. Conrey and Ghosh~\cite[Theorem~3.1]{CG} proved that $d_F\ge1$ unless $F=1$. Kaczorowski and Perelli proved that a function of degree one is either $\zeta(s)$ or a vertical translate of a primitive nonprincipal Dirichlet $L$-function~\cite[Theorem~3]{KP99}. They also excluded degrees strictly between one and two~\cite[p.~1399]{KP11}.

For every real $d>3$ we construct a primitive entire function of degree $d$ whose completion has no zeros on the critical line (\Cref{thm:combined}). For $d>4$ we can hold the completion factor $(Q\pi^{-d/2})^s\Gamma(ds/2)$ fixed. For each sufficiently large real $Q$, \Cref{thm:rhdegree} gives a second function with this factor whose completion has only simple zeros, all on the critical line. In particular, the Riemann hypothesis does not force the degree to be an integer.

Let $N_F(\sigma,T)$ count, with multiplicity, the zeros of $F$ with $\Real s\ge\sigma$ and $T\le\Imag s\le2T$. Every $F\in\Sel$ of degree $d\ge3$ satisfies
\[
 N_F(\sigma,T)\ll_{F,\sigma,\eps}T^{\min\{1,d(1-\sigma)\}+\eps}
 \qquad (1/2\le\sigma\le1,\ \eps>0)
\]
by \Cref{thm:densityupper}. The single function of \Cref{thm:combined} attains this exponent for every $1/2\le\sigma<1$, even when we count only simple zeros.

\subsection{The construction and outline of the proof}\label{sec:outline}

The entry at $p$ in the matrix of prime sums depends on $w_pw_p^*$, which is unchanged when we replace $w_p$ by $-w_p$. A common sign at each prime can therefore supply cancellation in short intervals without changing any of the sums. To impose the functional equation we can also afford errors summable against $1/p$.

We replace $p^{-s}$ by $\epsilon_p p^{-s}$ in each initial Euler factor. At $p\ge L$ we then vary the factors separately, adding $c_p$ to each linear coefficient subject to the prime-power bounds in \Cref{def:local}.

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:main}
Fix an integer $d\ge5$ and $\theta=1/(800d(d-1))$. For any finite collection of systems of local data as in \Cref{def:local} and every sufficiently large integer $L$, there are signs $\epsilon_p$ common to all the systems and, for each system, corrections $|c_p|\le p^{-\theta}(\log p)^{-3}$ such that the Euler product \eqref{eq:Fdef} defines a primitive entire function $F\in\Sel$ of degree $d$ satisfying \eqref{eq:twfe} for $\chi=\chi_0$. Its completion is entire of finite order and bounded in vertical strips. For real data the coefficients of $F$ are real.
\end{theorem}

Changing one Euler factor affects the coefficients at all multiples of its prime. We recover a test function from sums over these multiples, then solve for the corrections by a contraction (\Cref{sec:reflection,sec:manyfixed}). A density satisfying the functional equation supplies an oscillatory main term whose first moment exceeds that of every product of two nonunits. For positive coefficients, subtraction of the polar terms in two measures replaces the cancellation from the signs (\Cref{j8:sec:setting,j8:sec:recovery}).

To put all zeros on the critical line, we use a sum whose two terms are related by reflection and have equal modulus only on that line. A common Artin factor supplies the mixed main term. Varying neighbouring zeros in opposite directions lets us exclude factorizations by the explicit formula (\Cref{sec:rh,sec:artin,sec:rhprimitive}).

For real $d>3$ we interpolate a radial density in the variable $n^{1/d}$. The Schauder--Tychonoff theorem gives the prime coefficients and a main term that excludes zeros from a central strip. Increasing this term at selected heights produces the simple zeros needed for the sharp density bound (\Cref{sec:twocounts,j4:sec:zeros}).

\begingroup\small
The public repository \url{https://github.com/FireflySentinel/selberg-class-counterexamples} contains a Lean formalization of the proof.
\par\endgroup

\section{The Selberg class and Dirichlet twists}\label{sec:products}

\subsection{Degree, zeros and Euler factors}

We recall the axioms of the Selberg class in the form of Booker~\cite[Definition~1.1]{Boo}. A Dirichlet series $F(s)=\sum_{n\ge1}a_F(n)n^{-s}$ in the Selberg class converges absolutely for $\Real s>1$, has $a_F(1)=1$ and satisfies $a_F(n)\ll_\eta n^\eta$ for every $\eta>0$. The function $(s-1)^{m_F}F(s)$ extends to an entire function of finite order for some integer $m_F\ge0$, which we take to be minimal. The completed function and its functional equation are
\begin{equation}\label{eq:fe}
 \Lambda_F(s)=Q_F^s F(s)\prod_{j=1}^{r_F}\Gamma(\lambda_j s+\mu'_j),
 \qquad
 \Lambda_F(s)=w_F\,\overline{\Lambda_F(1-\bar s)},
\end{equation}
where $Q_F,\lambda_j>0$, $\Real\mu'_j\ge0$ and $|w_F|=1$. The degree is $d_F=2\sum_j\lambda_j$. Finally, for some $c_0<1/2$, the Euler product is given by
\[
  \log F(s)=\sum_p\sum_{l\ge1}b_F(p^l)p^{-ls},
  \qquad b_F(p^l)\ll p^{lc_0}
  \qquad(\Real s>1),
\]
where the logarithm tends to zero as $\Real s\to+\infty$. The degree is intrinsic to $F$ and additive under multiplication~\cite[Proposition~2.2]{Mur}. In this notation the conductor of Kaczorowski and Perelli~\cite{KP99} is $q_F=(2\pi)^{d_F}Q_F^2\prod_j\lambda_j^{2\lambda_j}$.

A function $F\in\Sel$ has a \emph{polynomial Euler product} if for every prime $p$ its Euler factor is $\prod_{j=1}^{\partial_p}(1-\alpha_{j,p}p^{-s})^{-1}$ for some $\partial_p\ge0$ and complex $\alpha_{j,p}$~\cite[Section~2]{KPpoly}.

The functional equation and the Phragm\'en--Lindel\"of principle give polynomial growth in every fixed vertical strip at large heights. There the zeros of $F$ lie in $0\le\Real s\le1$ and are symmetric about $\Real s=1/2$. Taking differences in Selberg's zero-counting formula~\cite[Proposition~2.2]{Mur} gives, for $t_0\asymp T$ and $1\le U\le T$,
\begin{equation}\label{eq:rvm}
 \#\{\rho:F(\rho)=0,\ t_0\le\Imag\rho\le t_0+U\}=\frac{d_F}{2\pi}U\log T+O_F(U+\log T),
\end{equation}
with multiplicity. Littlewood's lemma~\cite[\S9.9]{Tit}, with the horizontal contributions bounded by $O_F(\log T)$, gives for $1/2\le u<x\le1$ heights $T_1\in[T-1,T]$ and $T_2\in[2T,2T+1]$ with
\begin{equation}\label{eq:little}
 2\pi(x-u)N_F(x,T)\le\int_{T_1}^{T_2}\log|F(u+it)|\dd t+O_F(\log T).
\end{equation}

For a polynomial Euler product of bounded local degree, the condition $|\alpha_{j,p}|\le1$ gives the Ramanujan bound~\cite[\S2.2]{Taf25}. In particular, for \eqref{eq:unit} we have $c_0=0$ and
\begin{equation}\label{eq:localbound}
 |a_F(p^l)|\le\binom{l+d-1}{d-1},\qquad
 b_F(p^l)=\frac1l\sum_{j=1}^d\alpha_{p,j}^{\,l}\quad(l\ge1).
\end{equation}
We shall use Mertens' formula~\cite{Mer} with a constant $B_1$
\begin{equation}\label{eq:mertens}
 \sum_{p\le x}\frac1p=\log\log x+B_1+o(1).
\end{equation}

\subsection{Functional equations of twists}\label{sec:twists}

For $\chi\in\Ch$ let $q_\chi$ be its conductor and $\mathfrak g(\chi)=\sum_{a\bmod q_\chi}\chi(a)\ee^{2\pi i a/q_\chi}$ its Gauss sum. We put $\GR(s)=\pi^{-s/2}\Gamma(s/2)$ and $\GC(s)=2(2\pi)^{-s}\Gamma(s)$. For integers $d=2g+\delta$ with $\delta\in\{0,1\}$ and $L\ge1$, set $k_j=2L+2j+\delta$, $\mu_j=(k_j-1)/2$ for $1\le j\le g$. Write $\chi(-1)=(-1)^{\mathfrak p_\chi}$ and $e_\chi\equiv g+\mathfrak p_\chi\bmod2$, with $\mathfrak p_\chi,e_\chi\in\{0,1\}$. The local representations of \Cref{sec:localrep} give
\begin{equation}\label{eq:twdata}
 G_\chi(s)=\GR(s+e_\chi)^\delta\prod_{j=1}^g\GC(s+\mu_j),\qquad
 w_\chi=i^{-\sum_j k_j-\delta e_\chi}
           \left(\frac{\mathfrak g(\chi)}{\sqrt{q_\chi}}\right)^d .
\end{equation}
With these conventions the standard functional equation for the twist is
\begin{equation}\label{eq:twfe}
 \Lambda_\chi(s)=q_\chi^{ds/2}G_\chi(s)F_\chi(s)
             =w_\chi\overline{\Lambda_\chi(1-\bar s)} .
\end{equation}

\section{Prime sums and automorphy}\label{sec:primesums}

\subsection{Prescribing the products of prime coefficients}

For a column vector $t(p)=(t_1(p),\ldots,t_N(p))^{\mathsf T}$ we first prescribe the entries of $t(p)t(p)^*$ up to an error summable against $1/p$. We prove the following theorem in \Cref{sec:main} and deduce \Cref{thm:range} from it here.

\Needspace{8\baselineskip}
\begin{theorem}\label{thm:prescription}
We fix integers $d\ge5$ and $N\ge1$, and let $t_1,\ldots,t_N$ be complex functions on the primes with $|t_j(p)|\le d$. There are pairwise distinct primitive entire functions $F_1,\ldots,F_N\in\Sel$ of degree $d$ with Euler products \eqref{eq:unit} and the same functional equation such that
\begin{equation}\label{eq:prescription}
 \sum_p\frac{\big|a_{F_j}(p)\overline{a_{F_l}(p)}-t_j(p)\overline{t_l(p)}\big|}{p}<\infty
 \qquad(1\le j,l\le N).
\end{equation}
If the $t_j$ are real, the $F_j$ have real coefficients.
\end{theorem}

\begin{proof}[Proof of \Cref{thm:range}]
By \eqref{eq:mertens}, the convex combinations described before the statement converge to $\mathbf M$, proving necessity. Conversely, compactness and Carath\'eodory's theorem give
\[
 \mathbf M=\sum_{j=1}^m\alpha_j w_jw_j^*,\qquad
 m\le N^2+1,\qquad \alpha_j>0,\quad\sum_j\alpha_j=1,\quad
 \|w_j\|_\infty\le d .
\]
By Niederreiter's lemma~\cite[Lemma~1, (3)]{Nie}, there is a sequence $(i_n)$ in $\{1,\ldots,m\}$ in which the number of occurrences of $j$ among the first $n$ terms differs from $n\alpha_j$ by at most $m-1$. Thus $\sum_{h\le n}(w_{i_h}w_{i_h}^*-\mathbf M)=O_{d,N}(1)$. If $p_n$ is the $n$th prime, partial summation gives convergence of $\sum_n(w_{i_n}w_{i_n}^*-\mathbf M)/p_n$. Applying \Cref{thm:prescription} with $t(p_n)=w_{i_n}$ now gives \eqref{eq:range} by \eqref{eq:mertens}. The same argument applies to real vectors.
\end{proof}

\subsection{Automorphic representations}

We use the following consequence of the theory of Rankin--Selberg $L$-functions. For two systems of unitary Satake parameters as in \eqref{eq:unit}, now allowing repetitions, let $\mathcal R_{12}$ be the formal Rankin--Selberg convolution of the first with the dual of the second, omitting any fixed finite set of primes. We say that a system \emph{comes from an automorphic representation} if it coincides at almost all primes with the Satake parameters of an automorphic representation of some $\GL_n(\mathbb A_{\mathbb Q})$.

\begin{lemma}\label{lem:aut}
If both systems come from automorphic representations, then $\mathcal R_{12}$ is meromorphic on $\C$. Its pole order at $1$ is a nonnegative integer, positive for a system paired with itself. In particular, if
\[
 \sum_{p\le x}\frac{a_1(p)\overline{a_2(p)}}p
       =c\log\log x+O(1),
\]
then $c$ equals that pole order.
\end{lemma}

\begin{proof}
Outside a finite set, the parameters of an automorphic representation are the union of the parameters of unitary cuspidal representations $\sigma_i$ multiplied by $p^{-s_i}$, $s_i\in\C$. Indeed, in the cuspidal support decomposition of the $K_\infty$-finite automorphic forms~\cite[Theorems~4.20 and 4.33]{GZ}, a vector with nonzero image in the irreducible quotient involves only finitely many summands. Filtering its cyclic module by those summands puts the subquotient in a single support. This summand is generated by derivatives of Eisenstein series after removal of poles. At a spherical place, differentiating the Hecke eigenvalue identity shows that subtraction of the eigenvalue lowers the derivative order. Taking compact invariants is exact, so the spherical subquotient has the same eigencharacter as the normalized induction. This gives the asserted union, with any overall norm power included in the $s_i$.

Each block has parameters of modulus one, so its determinant has modulus $p^{-\deg(\sigma_i)\Real s_i}=1$. Absorbing the imaginary shifts gives two isobaric sums of unitary cuspidal representations. By the Rankin--Selberg product and pole formulas~\cite[\S\S3.2--3.4]{HT}, with the incomplete factors as in~\cite[p.~12]{Mur}, $\mathcal R_{12}$ is meromorphic with pole order
\begin{equation}\label{eq:pole-order}
 \sum_\pi \nu_1(\pi)\nu_2(\pi)
\end{equation}
at one, where $\nu_j(\pi)$ is the multiplicity of the cuspidal constituent $\pi$ in the $j$th sum. Any further changes at finitely many primes with unimodular parameters preserve this order.

By partial summation, $\log\mathcal R_{12}(s)=c\log\frac1{s-1}+O(1)$ as $s\downarrow1$, since the higher prime powers contribute $O(1)$. Comparing with the Laurent expansion gives the claim.
\end{proof}

Kaczorowski and Perelli~\cite[Introduction]{KP11} describe the expectation that the members of $\Sel$ of integral degree $d$ are precisely the automorphic $L$-functions of degree $d$.

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:nonauto}
For every integer $d\ge5$ there is a primitive entire function $G\in\Sel$ of degree $d$ with Euler product \eqref{eq:unit} such that no automorphic representation of $\GL_n(\mathbb A_{\mathbb Q})$, $n\ge1$, has the local parameters of $G$ as its Satake parameters at almost all primes. In particular, no change of finitely many Euler factors makes $G$ an automorphic $L$-function.
\end{corollary}

\begin{proof}
Either function in \eqref{eq:counterpair} has diagonal coefficient $1/2$, whereas \Cref{lem:aut} would make this coefficient a positive integer.
\end{proof}

\section{Choosing the Euler factors}\label{sec:construction}

\subsection{Local data}

To prove \Cref{thm:prescription}, we must be able to change a trace slightly without losing the local conditions in \eqref{eq:unit}. The following bounds on the local factors also allow us to control the changes at prime powers when imposing the functional equation.

Fix an integer $d=2g+\delta\ge5$, $\delta\in\{0,1\}$, and put $h=d/2$. We take the factor $G=G_{\chi_0}$ and sign $w=w_{\chi_0}\in\{1,-1\}$ of \eqref{eq:twdata}, with $L$ a large positive integer. Our equation is
\begin{equation}\label{eq:basefe}
 \Lambda(s)=G(s)F(s)=w\overline{\Lambda(1-\bar s)} .
\end{equation}
At the primes $p\in\Primes=\{p:p\ge L\}$ we replace an initial Euler factor $1/A_p(T)$, $T=p^{-s}$, by $1/Q_{p,c_p}(T)$, adding $c_p$ to its linear coefficient. For this construction, through the end of \Cref{sec:manyfixed}, we use
\[
 \tau=\frac1{100d(d-1)},\quad \theta=\tau/8,\quad
 \varpi=0.001,\quad \ell=d(1/2-\varpi),\quad
 \eps_1=\tau/100,\quad \eta_0=\eps_1/4 .
\]
We use the weight $x^{-\varpi}$ to recover a test function from its prime sums. Since $\tau<\varpi$, the resulting error in an oscillatory sum will be smaller than its main term of order $Z^{1-\tau}$.

\begin{definition}\label{def:local}
A \emph{system of local data} consists of the following objects.
\begin{enumerate}
\item For each prime $p$ a power series $A^0_p(T)$ with constant term one, independent of $L$, and for each choice of signs $\epsilon_p\in\{-1,1\}$ the power series $A_p(T)=A^0_p(\epsilon_pT)$.
\item For each prime $p$ in $\Primes$, power series $Q_{p,c}(T)$ with constant term one for $c\in\C$, $|c|\le1/\log p$, with $Q_{p,0}=A_p$.
\end{enumerate}
These objects satisfy the following bounds, with a constant $C_0$ independent of $L$ and of the signs. For $l\ge1$ let $\gamma_l$ be the coefficient of $T^l$ in any of $A^0_p$, $A_p$, $Q_{p,c}$, $\log A_p$, $\log Q_{p,c}$, and let $\gamma'_l$ be that in any of $1/A^0_p$, $1/A_p$, $1/Q_{p,c}$. Then
\begin{equation}\label{eq:localcoef}
 |\gamma_l|\le C_0(1+l)^{C_0}\min\big\{(1+\log p)^{C_0l},\,p^{\eta_0l}\big\},\qquad
 |\gamma'_l|\le C_0\big((1+l)(1+\log p)\big)^{C_0}.
\end{equation}
We write $A_p(T)/Q_{p,c}(T)=\sum_{l\ge0}\beta_{p,l}(c)T^l$. We require $\beta_{p,1}(c)=c$ and
\begin{equation}\label{eq:Qlip}
 |\beta_{p,l}(c)-\beta_{p,l}(c')|\le\big(C_0(1+\log p)^{C_0}\big)^l|c-c'|\quad(l\ge2).
\end{equation}
A system has \emph{real data} if $A^0_p$ and $A_p$ have real coefficients and $Q_{p,\bar c}=\overline{Q_{p,c}}$ coefficientwise.
\end{definition}

Given signs $\epsilon_p$ and \emph{corrections} $c_p\in\C$, the function attached to a system of local data is
\begin{equation}\label{eq:Fdef}
 F(s)=\prod_{p\notin\Primes}A_p(p^{-s})^{-1}\prod_{p\in\Primes}Q_{p,c_p}(p^{-s})^{-1}.
\end{equation}

\Cref{thm:main} gives a common choice of the signs and small corrections for any finite collection of these systems. We prove it in \Cref{sec:reflection,sec:manyfixed}.

\subsection{Polynomial Euler products}\label{sec:main}

To prescribe a prime coefficient $z$ we use two families of denominator polynomials $P_z^\epsilon$ and $R_z$, each with simple roots on the unit circle. They cover $|z|<1$ and $1/2\le|z|<d$, respectively. Their overlap lets us switch families at $|z|=3/4$ while retaining room to perturb the trace.

For $|z|<1$ and $\epsilon\in\{-1,1\}$ let
\begin{equation}\label{eq:twpoly}
 P_z^\epsilon(T)=1-zT+\epsilon T^{d-1}(T-\bar z),\qquad P^*_z=P_z^{(-1)^d}.
\end{equation}

\begin{lemma}\label{lem:Pz}
The $d$ roots of $P_z^\epsilon$ are distinct and unimodular. They are real analytic functions of $z$ with bounded derivatives on $|z|\le3/4$. Its reciprocal roots $\alpha_j$ satisfy $\sum_j\alpha_j^k=z^k$ for $1\le k\le d-2$ and $\prod_j\alpha_j=(-1)^d\epsilon$, which is $1$ for $P^*_z$. Moreover $P_{\bar z}^\epsilon=\overline{P_z^\epsilon}$ coefficientwise, and
\begin{equation}\label{eq:Psign}
 P^\epsilon_z(\epsilon'T)=P^{\epsilon\epsilon'^d}_{\epsilon'z}(T)\qquad(\epsilon'=\pm1).
\end{equation}
\end{lemma}

\begin{proof}
The roots are the preimages of $-\epsilon$ under the degree-$d$ Blaschke product $T^{d-1}(T-\bar z)/(1-zT)$. Hence they are distinct and unimodular~\cite[Corollary~7.6]{GMR}. Simplicity and the implicit function theorem give the asserted real analytic dependence and derivative bounds. Since $-\log P_z^\epsilon(T)=-\log(1-zT)-\log\big(1+\epsilon T^{d-1}(T-\bar z)/(1-zT)\big)$ and the second logarithm starts in degree $d-1$, the power sums are $z^k$ for $k\le d-2$. Comparing leading coefficients gives $\prod_j(-\alpha_j)=\epsilon$, and the remaining identities are immediate.
\end{proof}

For $1/2\le|z|<d$ we write $\hat z=z/|z|$ and
\[
 u=\frac{|z|-\delta}{2g},\qquad
 u_i=u+(1-|u|)\frac{2i-g-1}{2g}\quad(1\le i\le g),
\]
and let $R_z(T)=(1-\hat z T)^\delta\prod_{i=1}^{g}(1-2u_i\hat z T+\hat z^2 T^2)$. The $u_i$ are distinct points of $(-1,1)$ with average $u$. Hence all roots of $R_z$ are simple and on the unit circle, and the linear coefficient of $1/R_z$ is $\hat z(\delta+2gu)=z$. The coefficients of $R_z$ are Lipschitz functions of $z$, and $R_z(\epsilon T)=R_{\epsilon z}(T)$.

A polynomial $Q$ of degree $d$ with constant term one and all roots of modulus one has coefficients of modulus at most $2^d$, and $1/Q$ and $\log Q$ satisfy \eqref{eq:localbound}. Hence such polynomials satisfy \eqref{eq:localcoef} with $C_0=2^d$. Let $A,Q,Q'$ be three such polynomials. Then
\begin{equation}\label{eq:coefdiff}
 \frac AQ-\frac A{Q'}=\frac{A(Q'-Q)}{QQ'}
\end{equation}
has coefficients of order $l$ bounded by $C_d(1+l)^{2d}$ times the largest coefficient of $Q-Q'$. This gives \eqref{eq:localcoef} and \eqref{eq:Qlip} in the examples below.

\begin{proof}[Proof of \Cref{thm:prescription}]
For $p\ge3$ let $z_{j,p}=t_j(p)(1-1/\log p)$, and let $z_{j,2}=j/(N+1)$. If $|z_{j,p}|\ge3/4$ we take $A^0_{j,p}=R_{z_{j,p}}$, and otherwise $A^0_{j,p}=P^1_{z_{j,p}}$. Let $A_{j,p}(T)=A^0_{j,p}(\epsilon_pT)$, which is $R_{\epsilon_pz_{j,p}}$ or $P^{\epsilon_p^d}_{\epsilon_pz_{j,p}}$ by \eqref{eq:Psign}. We take $Q_{j,p,c}=R_{\epsilon_pz_{j,p}+c}$ or $P^{\epsilon_p^d}_{\epsilon_pz_{j,p}+c}$, respectively. For large $p$ these are defined when $|c|\le1/\log p$, since $|z_{j,p}|\le d(1-1/\log p)$ and the threshold $3/4$ lies between $1/2$ and $1$. The linear coefficient of $A_{j,p}/Q_{j,p,c}$ is $c$, and \eqref{eq:coefdiff} gives \eqref{eq:Qlip}. If $t_j$ is real-valued, then $A^0_{j,p}$ and $A_{j,p}$ have real coefficients and $Q_{j,p,\bar c}=\overline{Q_{j,p,c}}$.

\Cref{thm:main} gives primitive entire functions $F_j\in\Sel$ of degree $d$ with Euler products \eqref{eq:unit} and the functional equation \eqref{eq:basefe}, which is the same for all $j$. The coefficients $\epsilon_2j/(N+1)$ at $2$ distinguish them. For $p\ge3$ the common sign cancels, and
\[
 a_{F_j}(p)\overline{a_{F_l}(p)}=t_j(p)\overline{t_l(p)}(1-1/\log p)^2+O(p^{-\theta}),
\]
so that the error in \eqref{eq:prescription} is summable by $\sum_p1/(p\log p)<\infty$.
\end{proof}

\subsection{Orthogonality and natural boundaries}\label{sec:boundary}

The automorphic results in the introduction use the analytic continuation of Rankin--Selberg convolutions to prove orthogonality. In the reverse direction, even orthogonality with a convergent error term permits a natural boundary at the line of absolute convergence.

\begin{theorem}\label{thm:boundary}
For every pair of integers $d\ge5$ and $N\ge1$ there are distinct primitive entire functions $F_1,\ldots,F_N\in\Sel$ of degree $d$ with real coefficients, the same functional equation and Euler products \eqref{eq:unit}, such that for every $1\le i,j\le N$,
\[
 \pair{F_i}{F_j}=\1_{i=j}\log\log x+c_{ij}+o(1)
\]
with constants $c_{ij}$. Writing $\alpha_{i,p,k}$ for the parameters of $F_i$ at $p$, both the formal Rankin--Selberg convolution and the coefficientwise product
\[
 \prod_p\prod_{k,l=1}^d
    (1-\alpha_{i,p,k}\overline{\alpha_{j,p,l}}p^{-s})^{-1},
 \qquad \sum_{n\ge1}\frac{a_{F_i}(n)\overline{a_{F_j}(n)}}{n^s}
\]
have $\Real s=1$ as a natural boundary for meromorphic continuation, including when $i=j$.
\end{theorem}

\begin{proof}[Proof of \Cref{thm:boundary}]
We shall give the prime coefficients a common perturbation. Its square will be summable against $1/p$, but the logarithmic derivative of each convolution will detect it on a dense subset of the line $\Real s=1$.

Let $\xi_l$, $l\ge1$, be distinct and dense in $(0,\infty)$, and choose $b_l>0$ with $\sum_l(1+\xi_l)b_l<1/100$. Put
\[
 W(v)=\tfrac1{50}+\sum_{l\ge1}b_l\cos(\xi_lv),\qquad
 u(p)=\sqrt{W(\log p)/\log p}.
\]
Thus $W$ has bounded derivative, $1/100<W<3/100$, and $u(p)<1/4$. Choose $N$ periodic sequences $\eta_i(n)$ with values in $\{-1,1\}$ such that, over a common period, $\eta_i$ has mean zero and $\eta_i\eta_j$ has mean $\1_{i=j}$. For instance, the columns of the matrix with rows all the elements of $\{-1,1\}^N$ have these properties. At the $n$th prime $p_n$ we prescribe
\[
 t_i(p_n)=\eta_i(n)+u(p_n).
\]
Since $3/4<|t_i(p_n)|<5/4$, the proof of \Cref{thm:prescription} applies with $z_{i,p}=t_i(p)$ at every prime, using $R_{z_{i,p}}$ throughout. Here the traces stay in a compact subinterval of the allowed range in modulus. With the same signs for all $i$ we obtain real coefficients $a_i(p)=\epsilon_p t_i(p)+O(p^{-\theta})$. Hence for $p=p_n$,
\begin{equation}\label{eq:boundarytrace}
 a_i(p)a_j(p)=\eta_i(n)\eta_j(n)+(\eta_i(n)+\eta_j(n))u(p)
                   +\frac{W(\log p)}{\log p}+O(p^{-\theta}).
\end{equation}
The first two terms, after subtraction of $\1_{i=j}$, give convergent series against $1/p$ by partial summation. The last two give absolutely convergent series. Mertens' theorem gives the claimed prime sums, which also distinguish the $F_i$.

Let $D$ be either convolution in \Cref{thm:boundary}. Its local factor is $1+a_i(p)a_j(p)p^{-s}+O_d(p^{-2\Real s})$ near $\Real s=1$, by \eqref{eq:localbound}. We retain the letter $D$ after omitting finitely many small primes. This does not affect meromorphic continuation across the line, since the omitted factors are holomorphic and not identically zero on $\Real s>0$. Omitting enough primes makes the contribution beyond the linear term in the negative logarithmic derivative holomorphic on $\Real s>3/4$. The error in \eqref{eq:boundarytrace} gives an absolutely convergent sum for $\Real s>1-\theta$. The mean-zero periodic terms in \eqref{eq:boundarytrace} also give holomorphic functions there. Indeed, for $s$ in a compact subset of $\Real s>0$, both $x^{-s}\log x$ and $x^{-s}\sqrt{W(\log x)\log x}$ tend to zero with uniformly integrable derivatives on $[2,\infty)$. Thus in $\Real s>1$ we have
\[
 -\frac{D'}D(s)=-\1_{i=j}\frac{\zeta'}{\zeta}(s)
                +\sum_p W(\log p)p^{-s}+H(s),
\]
where $H$ is holomorphic in a neighbourhood of the line $\Real s=1$.

For each $l$ and either sign,
\[
 \lim_{\sigma\downarrow1}
  \frac{-(D'/D)(\sigma\pm i\xi_l)}{\log(1/(\sigma-1))}=\frac{b_l}2 .
\]
In fact $\sum_p p^{-\sigma-iv}$ stays bounded as $\sigma\downarrow1$ for every fixed $v\ne0$, by the nonvanishing of $\zeta$ on the line, and at $v=0$ it is $\log(1/(\sigma-1))+O(1)$. The latter sum bounds all the former in modulus, so the limit passes through the series defining $W$. The logarithmic derivative of a meromorphic continuation would be regular or have a simple pole at each of these points. Both possibilities contradict the limit. Their density proves the theorem.
\end{proof}

\subsection{Non-polynomial Euler products}\label{sec:large}

It is expected that every $F\in\Sel$ has a polynomial Euler product~\cite[Section~1]{KPpolyI}, and Kaczorowski and Perelli proved this for functions of degree two under hypotheses on their twists by Dirichlet characters~\cite{KPpolyI,KPpoly}.

Kaczorowski and Perelli~\cite[p.~257, Theorem~2]{KP03} showed that their \emph{normality conjecture} implies the nonvanishing of every $F\in\Sel$ on $\Real s=1$. For each $F\in\Sel$ of positive degree it predicts
\[
 \sum_{p\le x}\frac{|a_F(p)|^2}p=n_F\log\log x+o(\log\log x)
\]
with a constant $n_F>0$ satisfying $n_F\le1$ if $F$ is primitive.

For $N=1$, \Cref{thm:range} gives all diagonal coefficients in $[0,d^2]$, disproving normality in every integer degree $d\ge5$. With linear factors $1+a(p)p^{-s}$ even the order of magnitude can change.

\begin{theorem}\label{thm:large}
Let $d\ge5$ be an integer. There are distinct primitive entire functions $F_+,F_-\in\Sel$ of degree $d$ with real coefficients, the same functional equation and Euler products $\prod_p(1+a(p)p^{-s})$, such that $\pair{F_+}{F_+}$, $\pair{F_-}{F_-}$ and $-\pair{F_+}{F_-}$ are all equal to $\log x+O(1)$. Neither function has a polynomial Euler product, and their prime coefficients are unbounded.
\end{theorem}

\begin{proof}[Proof of \Cref{thm:large}]
Take $\alpha_\pm(p)=\pm\sqrt{\log p}$ above a fixed cutoff where $2\sqrt{\log p}\le p^{\eta_0}$, and zero below it. For $\alpha=\alpha_\pm$ put
\[
 A_p^0(T)=(1+\alpha(p)T)^{-1},\qquad
 Q_{p,c}(T)=(1+(\epsilon_p\alpha(p)+c)T)^{-1}.
\]
Above the cutoff the coefficients of order $l$ of these series and their logarithms are at most $(2\sqrt{\log p})^l$ in modulus, and the reciprocals are linear. Since $A_p/Q_{p,c}=1+cT/(1+\epsilon_p\alpha(p)T)$, these are real data satisfying \eqref{eq:localcoef} and \eqref{eq:Qlip}. By \Cref{thm:main},
\[
 a_{F_\pm}(p)=\pm\epsilon_p\sqrt{\log p}+O(p^{-\theta})
\]
for large $p$. Mertens' estimate $\sum_{p\le x}(\log p)/p=\log x+O(1)$ gives all three sums, as the errors are summable against $1/p$. The traces are unbounded and the nonconstant linear Euler factors cannot be reciprocals of polynomials.
\end{proof}

\section{Recovering test functions from prime sums}\label{sec:reflection}

To prove \Cref{thm:main} we shall impose the functional equation by testing the Dirichlet coefficients against two families of functions. Changing one Euler factor affects all multiples of its prime. We therefore need to recover a test function $f$ from sums over primes in which each value $f(p)$ has been replaced by a weighted sum of the values $f(mp)$.

\subsection{The functional equation on test functions}

The two sides of \eqref{eq:basefe} are Mellin transforms. We first identify the two real equations on their inverse transforms, then construct a continuous density satisfying the same equations. Its oscillation will give a lower bound for the mean of $|F|$ on the critical line.

For a measurable complex function $f$ on $(0,\infty)$ let
\[
 \norm f_\sigma=\int_0^\infty|f(x)|x^{-\sigma}\dd x,\qquad
 \norm f=\norm f_\varpi .
\]
We use the real Banach space of functions of finite norm, up to equality almost everywhere. The kernel and the real linear transform associated to $G$ are
\[
 K(v)=\frac1{2\pi i}\int_{(\varpi)}\mathcal G(s)v^{-s}\dd s,\qquad
 \mathcal G(s)=\frac{G(s)}{G(1-s)},\qquad
 Rf(x)=w\int_0^\infty K(xy)\overline{f(y)}\dd y .
\]
The kernel is real. By Stirling's formula, uniformly in $L$,
\begin{equation}\label{eq:gammaratio}
 |\mathcal G(\varpi+it)|
 \ll (1+|t|)^{-\delta(1/2-\varpi)}(L+|t|)^{-2g(1/2-\varpi)} .
\end{equation}
Splitting the integral at $|t|=L$ gives
\begin{equation}\label{eq:Randq}
 |Rf(x)|\ll L^{1-\ell}x^{-\varpi}\norm f .
\end{equation}

Let $g_0$ be the inverse Mellin transform of $G$. Moving the line of integration to $\Real s=\eps$ gives $g_0(x)\ll_{L,\eps}x^{-\eps}$ near zero. Since $\GC(s)=\GR(s)\GR(s+1)$, the product $G$ consists of $d$ shifted real gamma factors. The asymptotic expansion of their inverse Mellin transform~\cite[(17)--(18)]{Dok}, with $2/d=1/h$, gives
\begin{equation}\label{eq:g0}
  g_0(x)\ll_L \exp(-c_d x^{1/h})\qquad(x\ge1).
\end{equation}

For $y>0$ put $\Psi_y(x)=g_0(xy)$. Since $\int_0^\infty u^{-s}g_0(uy)\dd u=y^{s-1}G(1-s)$, cancellation of $G(1-s)$ gives $R\Psi_y=wy^{-1}\Psi_{1/y}$. The two test functions
\begin{equation}\label{eq:twotests}
 \Psi_y-wy^{-1}\Psi_{1/y},\qquad i(\Psi_y+wy^{-1}\Psi_{1/y})
\end{equation}
therefore satisfy $Rf=-f$. For these functions we require
\begin{equation}\label{eq:tests0}
 \Real\sum_{n\ge1}a(n)f(n)=0 .
\end{equation}

\subsection{Pointwise bounds for the kernel}

To interpolate at primes we shall subtract an affine function on each interval of relative length $\lambda$. Absolute integration in \eqref{eq:gammaratio} gives an error of order $\lambda^a$ only for $a<\ell-1$. We need $a=1.99$ even at $d=5$, where $\ell=2.495$. The extra half power comes from oscillation in the gamma ratio.

Let $\mathbb T=\{0\}\cup\{2^k:k\ge0\}$ and fix smooth functions $\Omega_{t_0}$ on $\R$, $t_0\in\mathbb T$, with $\sum_{t_0}\Omega_{t_0}=1$, $\Omega_0$ supported in $|t|\le2$, $\Omega_{t_0}$ supported in $t_0/2\le|t|\le2t_0$ for $t_0\ge1$, and $|\Omega_{t_0}^{(i)}|\ll_i(1+t_0)^{-i}$. We put
\[
 K_{t_0}(v)=\frac1{2\pi i}\int_{(\varpi)}\mathcal G(s)\Omega_{t_0}(\Imag s)v^{-s}\dd s,\qquad
 \mathfrak B(t_0)=\frac{\min\{1+t_0,\ (L+t_0)(1+t_0)^{-1/2}\}}{(L+t_0)^{2g(1/2-\varpi)}(1+t_0)^{\delta(1/2-\varpi)}},
\]
and $c_{t_0}=\sum_j2\log|\mu_j+i(1+t_0)|+\delta\log(1+t_0)$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:kernel}
There is a constant $K_0$, depending only on $d$ and $\varpi$, with the following property. For $j\ge0$ and $v>0$,
\[
 |(v\partial_v)^jK_{t_0}(v)|\ll_{j}v^{-\varpi}(1+t_0)^j\mathfrak B(t_0),
\]
and if $|\log v-c_{t_0}|\ge K_0$, then for every $k_0\ge0$
\[
 |(v\partial_v)^jK_{t_0}(v)|\ll_{j,k_0}v^{-\varpi}(1+t_0)^{j+3/2}\mathfrak B(t_0)\big((1+t_0)|\log v-c_{t_0}|\big)^{-k_0}.
\]
Consequently, with $\xi=1.99$ and $0<\lambda\le1$,
\begin{equation}\label{eq:betasum}
 \sum_{t_0}(1+t_0)^{\eps_1}\mathfrak B(t_0)
 \min\{(\lambda(1+t_0))^2,\lambda(1+t_0)\}\ll\lambda^\xi .
\end{equation}
\end{lemma}

\begin{proof}
The integrand of $(v\partial_v)^jK_{t_0}(v)$ is $\mathcal G(s)\Omega_{t_0}(t)(-s)^jv^{-s}$ with $s=\varpi+it$. We write $\mathcal G(\varpi+it)=|\mathcal G(\varpi+it)|e^{i\mathcal A(t)}$. For $x>0$ the function $S(x,t)=-\Imag(\Gamma'/\Gamma)'(x+it)=\sum_{n\ge0}2(x+n)t/((x+n)^2+t^2)^2$ has the sign of $t$, and $|S(x,t)|$ is comparable to $|t|/((1+x)^2+t^2)$ for $|t|\ge1$. Since $\mathcal A''(t)$ is a sum of the terms $S(\varpi+\mu_j,t)$ and $S(1-\varpi+\mu_j,t)$ and, in odd degree, $S((\varpi+e_{\chi_0})/2,t/2)/4$ and $S((1-\varpi+e_{\chi_0})/2,t/2)/4$, it has the sign of $t$, and $|\mathcal A''(t)|\gg(1+t_0)/(L+t_0)^2$ on the support of $\Omega_{t_0}$ for $t_0\ge1$. Similarly $\partial_t\log|\mathcal G(\varpi+it)|=O(1/(1+|t|))$, so the amplitude $|\mathcal G|\Omega_{t_0}(-s)^j$ has total variation bounded by a constant times its supremum, which is $O((1+t_0)^j|\mathcal G(\varpi+it_0)|)$. The trivial bound, and the second derivative test~\cite[Lemma~4.4]{Tit} with partial integration, give the factor $\min\{1+t_0,(L+t_0)(1+t_0)^{-1/2}\}$, and \eqref{eq:gammaratio} gives the rest.

For the second bound, Stirling's formula, including the factors $(2\pi)^{-s}$ and $\pi^{-s/2}$ of the gamma factors, gives $\mathcal A'(t)=c_{t_0}+O(1)$ on the support of $\Omega_{t_0}$, with an implied constant depending only on $d$ and $\varpi$. If $|\log v-c_{t_0}|\ge K_0$ for a suitable such constant $K_0$, then $|\mathcal A'(t)-\log v|\gg|\log v-c_{t_0}|$ there, while $\mathcal A''=O(1/(1+t_0))$ and each derivative of the amplitude contributes a factor $1/(1+t_0)$. Integrating $k_0$ times by parts against $e^{i(\mathcal A(t)-t\log v)}$ proves the bound.

For \eqref{eq:betasum}, bound the minimum by $(\lambda(1+t_0))^\xi$. The second entry of the minimum in $\mathfrak B$ gives $\mathfrak B(t_0)\ll(1+t_0)^{1/2-\ell}$, and $\xi+\eps_1+1/2<\ell$.
\end{proof}

\subsection{Main terms}

To prescribe an oscillating density satisfying the functional equation, we choose its completed Mellin transform first. The cosine factor below cancels the exponential decay of the gamma factors. The remaining power of $|t|$ determines the size of the oscillation.

Let $h=d/2>5/4$ and let $G$ be $G_\chi$ from \eqref{eq:twdata}, $\GR(s)^d$ or $\pi^{-hs}\Gamma(hs)$. For $-0.4\le\sigma\le1.4$ Stirling's formula gives, with a continuous choice of argument at either end,
\begin{equation}\label{eq:stirlingG}
 \begin{aligned}
 |G(\sigma+it)|&\asymp_G |t|^{h\sigma+\kappa_G}e^{-\pi h|t|/2},\\
 \arg G(\sigma+it)&=ht\big(\log(|t|/c_G)-1\big)
       +\tfrac\pi2(h\sigma+\kappa_G)\op{sgn}(t)+O_G(|t|^{-1})
       \qquad(|t|\to\infty).
 \end{aligned}
\end{equation}
For $G_\chi$ and $\GR(s)^d$ we have $c_G=2\pi$. The corresponding exponents $\kappa_G$ are $\sum_j(\mu_j-1/2)+\delta(e_\chi-1)/2$ and $-h$. For $\pi^{-hs}\Gamma(hs)$ we have $c_G=\pi/h$ and $\kappa_G=-1/2$. For $0\le\tau\le1/(4h)$ put $\nu=1/2+h\tau$ and $Z_*(s)=(s+2)(3-s)$. Let $\mathcal B$ be bounded and holomorphic on the strip $-0.4\le\Real s\le1.4$, real on the real axis, with $\mathcal B(1-s)=\varsigma\mathcal B(s)$ for some $\varsigma\in\{1,-1\}$. We use the principal powers in
\begin{equation}\label{eq:mainterm}
 \begin{gathered}
 \mathcal H(s)=\frac{Z_*(s)^{(h+\kappa_G-\nu)/2}}{(2\cos(\pi(s-1/2)/2))^h}\,\mathcal B(s),\\
 M(s)=\frac{\mathcal H(s)}{G(s)},\qquad
 \mathcal W(x)=\frac1{2\pi i}\int_{(1.4)}M(s)x^{s-1}\dd s .
 \end{gathered}
\end{equation}
Both bases have positive real part there, so $\mathcal H(1-s)=\varsigma\mathcal H(s)$. We take $\mathcal B=\mathcal B_\varsigma$ with $\mathcal B_1=1$, $\mathcal B_{-1}(s)=\tan(s-1/2)$ in the first two constructions. In \Cref{j4:sec:density} we vary $\mathcal B$ to prescribe the size of $M$ at selected heights. The following bounds from \eqref{eq:stirlingG} are two-sided for $\mathcal B=\mathcal B_\varsigma$.
\begin{equation}\label{eq:Msize}
 |\mathcal H(\sigma+it)|\ll |t|^{h+\kappa_G-\nu}e^{-\pi h|t|/2},\qquad |M(\sigma+it)|\ll |t|^{h(1-\sigma)-\nu}\qquad(|t|\ge1).
\end{equation}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:mainterm}
The function $\mathcal W$ is real and continuous, and $\mathcal W(x)\ll x^{0.4}$ for $0<x\le1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $\mathcal B=\mathcal B_\varsigma$, there is a $c>0$ such that, with $\beta=\pi(\kappa_G+h/2)/2+\pi/4-\pi(1-\varsigma)/4$,
\[
 \mathcal W(x)=c\,x^{-\tau}\cos\big(hc_Gx^{1/h}-\beta\big)+O(x^{-\tau-1/(4h)})\qquad(x\ge1).
\]
\item For any bounded holomorphic multiplier with the stated symmetries, if $\Phi_G$ is the inverse Mellin transform of $G$, then $\mathcal I(y)=\int_0^\infty\mathcal W(x)\Phi_G(xy)\dd x$ satisfies $\mathcal I(y)=\varsigma y^{-1}\mathcal I(1/y)$, and $\int_0^\infty\mathcal I(y)y^s\dd y/y=\mathcal H(s)$ for $0<\Real s<1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $-0.4h-\nu<-1$, \eqref{eq:Msize} gives absolute convergence in \eqref{eq:mainterm}, continuity and the bound near zero. Conjugation gives reality. For (ii) we integrate first against $\Phi_G(xy)$ on the original line to obtain
\[
 \mathcal I(y)=\frac1{2\pi i}\int_{(1.4)}\mathcal H(s)y^{-s}\dd s .
\]
The exponential decay in \eqref{eq:Msize} permits a shift to $-0.4$. Replacing $s$ by $1-s$ gives the reflection law, and Mellin inversion gives the asserted transform.

For (i) we replace $s$ by $1-s$ in \eqref{eq:mainterm} and shift from $-0.4$ to $\sigma_V=\tau+1/(4h)$. This is valid with symmetric truncation since $\mathcal H(s)/G(1-s)\ll |t|^{h\sigma-\nu}$ for $|t|\ge1$. On the new line, $\varsigma\mathcal B_\varsigma(s)=\ee^{-i\pi(1-\varsigma)/4}+O(e^{-2t})$ as $t\to+\infty$. The two powers in \eqref{eq:mainterm} contribute the phase $\pi h(\sigma_V-1/2)/2+O(t^{-1})$. Thus \eqref{eq:stirlingG} gives, for some $C>0$,
\[
 \frac{\varsigma\mathcal H(s)}{G(1-s)}
 = C t^{-1/4}\exp\big(iht(\log(t/c_G)-1)+i\beta-i\pi/4\big)\big(1+O(t^{-1})\big).
\]
The Mellin transform of $x^{-\tau}\cos(hc_Gx^{1/h}-\beta)$ is
\[
 \mathcal M(s)=h(hc_G)^{-h(s-\tau)}\Gamma(h(s-\tau))\cos\big(\pi h(s-\tau)/2-\beta\big).
\]
At $h(s-\tau)=1/4+iht$ the gamma and cosine factors contribute constant phases $-\pi/8$ and $\beta-\pi/8$, so $\mathcal M(s)$ has the same expansion up to a positive factor. By conjugation, for some $c>0$ the difference $\varsigma\mathcal H(s)/G(1-s)-c\mathcal M(s)$ is $O(|t|^{-5/4})$ at both ends of the line. For the inversion of $\mathcal M$ we may first insert $e^{-\eps x^{1/h}}$ in the oscillation. The transforms then involve $(\eps\mp ic_Gh)^{-h(s-\tau)}\Gamma(h(s-\tau))$, of uniformly polynomial growth on the line. Passing to the limit against smooth compactly supported functions, and using continuity of the inverse transform of the integrable difference, gives (i).
\end{proof}

We now take $G=G_{\chi_0}$ and $\mathcal B=\mathcal B_w$ in \Cref{lem:mainterm}, with $\beta$ as in part~(i). The real function
\[
 V(x)=\frac{\mathcal W(x)}{1+\sup_{u>0}u^\tau|\mathcal W(u)|}
\]
satisfies $|V(x)|\le x^{-\tau}$, and for some $c_L>0$ we have
\begin{equation}\label{eq:vphase}
 V(x)=c_Lx^{-\tau}\cos(2\pi h x^{1/h}-\beta)+O_L(x^{-\tau-1/(4h)}).
\end{equation}
Since $g_0=\Phi_G$, part~(ii) shows that the real linear functional $\Vcal(f)=\Real\int_0^\infty V(x)f(x)\dd x$ vanishes on both functions in \eqref{eq:twotests}.

\subsection{Interpolation at the primes}\label{sec:characters}

Shorter intervals give smaller interpolation errors, but once their length falls below the square root of the scale, the pointwise prime number theorem no longer guarantees enough nodes. We therefore subdivide only where all the smaller intervals contain enough primes. To bound the total length left at each scale we need a maximal form of Selberg's mean-square estimate.

For an interval $I$ we put
\[
 E_\Lambda(I)=\sum_{n\in I}\Lambda(n)-|I|,
\]
where $\Lambda$ is the von Mangoldt function.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:shortprimes}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $E_\Lambda((x,x+h])\ll\sqrt x\log^2x$ for $x\ge2$ and $0\le h\le x$.
\item $\int_X^{2X}|E_\Lambda((x,x+h])|^2\dd x\ll Xh\log^2X$ for $X\ge2$ and $1\le h\le X$.
\item If an interval in $[X,3X]$ is tiled by intervals $I$ of a common length $h\in[1,X]$, then $\sum_I\sup_{J\subset I}|E_\Lambda(J)|^2\ll X\log^4X$, where $J$ runs over the subintervals of $I$.
\end{enumerate}
The same bounds hold with $[X,2X]$ and $[X,3X]$ replaced by $[c_1X,c_2X]$ for fixed $0<c_1<c_2$.
\end{lemma}

\begin{proof}
The Riemann hypothesis for $\zeta$~\cite{Alp} gives (i) by the explicit formula~\cite{Dav} and (ii) by Selberg's theorem~\cite{Sel43}.

For (iii) we use the dyadic maximal inequality of Lewko and Lewko~\cite[Lemma~16 and the estimate following (7)]{LL}. In each $I$ choose a subinterval approaching the supremum. A grid of spacing $h$ with uniform offset in $[0,h]$ splits each chosen subinterval into at most two pieces. Subdividing down to spacing in $[1,2)$ gives at most four cells of each size in the dyadic decomposition of a chosen subinterval. The two end pieces of length at most two contribute $O(X\log^2X)$ in total to the sum of squares. By (ii) the expected sum of $|E_\Lambda|^2$ over the cells at each level contained in the tiled region is $O(X\log^2X)$. The maximal inequality costs the square of the number of levels, giving (iii). A bounded number of dyadic ranges suffices for fixed $c_1,c_2$.
\end{proof}

\begin{definition}\label{def:subdivision}
Let $k\ge2$ be a fixed integer, and fix levels $u_0<u_1<\cdots<u_M<1$ with $u_0<1/2$. For large $P$ and each level $u$, the \emph{pieces of level $u$} are the $2^{\lfloor u\log_2P\rfloor}$ intervals of common length $H_u\asymp P^{1-u}$ into which $[P,2P)$ is divided. Divide each piece $I$ into $k$ equal subintervals and let $J_r(I)$ be the middle third of the $r$th, $1\le r\le k$. Fix a sufficiently small $c=c_k>0$. Starting at level $u_0$, we subdivide a piece of level $u_i$, $i<M$, precisely when every piece $I$ of level $u_{i+1}$ inside it has at least $c|I|/\log P$ primes in each $J_r(I)$. The \emph{retained} pieces are those we do not subdivide, including all those reached at level $u_M$.
\end{definition}

The same lower bound for the number of primes holds at level $u_0$ by \Cref{lem:shortprimes}(i). Thus it holds on every retained piece, and these pieces tile $[P,2P)$.

\begin{lemma}\label{lem:ulevels}
For $i<M$ the retained pieces of level $u_i$ have total length $O(P^{2u_{i+1}-u_i}\log^4P)$.
\end{lemma}

\begin{proof}
Let $u=u_i$ and $u'=u_{i+1}$. Every piece retained at level $u$ contains a piece $I'$ of level $u'$ for which some $J'=J_r(I')$ contains fewer than $cH_{u'}/\log P$ primes. Thus $\sum_{n\in J'}\Lambda(n)\le2cH_{u'}+o(H_{u'})$, since higher prime powers contribute $O((1+H_{u'}/\sqrt P)\log^2P)$, and so $|E_\Lambda(J')|\gg H_{u'}$ once $c<1/(12k)$. By \Cref{lem:shortprimes}(iii) for the tiling by pieces of level $u'$ there are $O(P\log^4P/H_{u'}^2)$ such $I'$, and the retained pieces of level $u$ have total length $O(H_uP\log^4P/H_{u'}^2)=O(P^{2u'-u}\log^4P)$.
\end{proof}

For \Cref{thm:main} we take $k=2$ and the levels $\mathcal U=\{0.49+0.03i:0\le i\le7\}$ in each range $[P,2P)$, $P=2^aL$ with $a\ge0$ an integer. \Cref{lem:ulevels} then gives
\begin{equation}\label{eq:ulevels}
 \sum_{I\text{ retained at level }u}|I|\ll P^{\lambda_u},\qquad\text{where }\lambda_u=u+0.07\ (u<0.70),\quad\lambda_{0.70}=1 .
\end{equation}

We use the same interpolation formula here, for positive coefficients and in the radial construction. On an interval $I$ of length $H$ at scale $X$, let $t_x\in[0,1]$ be a coordinate, $\mathcal P_I$ a set of primes in $I$, $\mathbf v(t)=(1,t,\ldots,t^{J-1})^{\mathsf T}$ and $B_I=\sum_{p\in\mathcal P_I}\mathbf v(t_p)\mathbf v(t_p)^{\mathsf T}$. We assume $H\gg X^\nu$ for some fixed $\nu>0$ and that $J$ mutually separated subintervals of the coordinate range each contain $\gg H/\log X$ nodes. The equal-weight least squares formula~\cite[(11) and Theorem~3.2]{LRRY} gives, for $\deg P_1<J$,
\begin{equation}\label{eq:ls}
 \omega_p(x)=\mathbf v(t_p)^{\mathsf T}B_I^{-1}\mathbf v(t_x),\qquad
 \sum_{p\in\mathcal P_I}\omega_p(x)P_1(t_p)=P_1(t_x).
\end{equation}
One node from each subinterval gives a Vandermonde matrix with uniformly bounded inverse. Summing over $\gg H/\log X$ disjoint such choices bounds the least eigenvalue of $B_I$ from below by $\gg H/\log X$. Brun--Titchmarsh~\cite{MV73} bounds the number of nodes by $O(H/\log X)$, whence
\begin{equation}\label{eq:Minverse}
 \|B_I^{-1}\|+\max_{p,x}|\omega_p(x)|\ll\frac{\log X}{H},
 \qquad \sup_{x\in I}\sum_p|\omega_p(x)|\ll1 .
\end{equation}

For $I=[X,X+H)$ we use all primes in $I$ and $t_x=(x-X)/H$, with $J=2$ here and $J=40$ in \Cref{j8:sec:recovery}. For a function $g$ on the primes and $0\le r<J$ put
\begin{equation}\label{eq:recovermom}
 z_{Ir}(g)=\sum_{p\in I}t_p^rg(p),\qquad
 (\Dcal z)(x)=\mathbf v(t_x)^{\mathsf T} B_I^{-1}z_I\quad(x\in I).
\end{equation}
We take $\Dcal z=0$ below $L$ and write $\Delta g=g-\Dcal z(g)$ for functions on $(0,\infty)$. For a real basis vector $e$ on $I$ (one entry $1$ or $i$), \eqref{eq:Minverse} gives
\begin{equation}\label{eq:Dinfty}
 \sup_I|\Dcal e|\ll(\log X)/H,\qquad \sup_I|\Dcal z(g)|\ll\sup_{p\in I}|g(p)|.
\end{equation}
The moments are dual to the corrections in the Euler factors. For coordinates $\mathbf u=(u_{Ir})$ we take
\begin{equation}\label{eq:duality}
 c_p=\sum_{r<J}u_{Ir}t_p^r\quad(p\in I),\qquad
 \sum_{p\in I}c_pg(p)=\sum_{r<J}u_{Ir}z_{Ir}(g).
\end{equation}

\subsection{Choice of the signs}

Let $A(n)$ be the coefficients of the unperturbed product $\prod_pA_p(p^{-s})^{-1}$ and $b(n)$ those of its Dirichlet inverse. By \eqref{eq:localcoef}, $A(n)\ll_\eps n^\eps$ and $b(n)\ll_\eps n^{\eta_0+\eps}$ uniformly in $L$. We write $A=A^0\epsilon$ and $b=b^0\epsilon$, where $A^0,b^0$ denote the sequences for positive signs and $\epsilon(n)=\prod_{p^l\parallel n}\epsilon_p^l$. We fix real functions $\kappa\in C_c^\infty((0,1))$ of integral one and first moment zero, and $\psi\in C_c^\infty((1,2))$, nonnegative and nonzero. Write $R_Ig(x)=g(x)-g(X)-(x-X)g'(X)$, and $m\sim M$ for $M\le m<2M$.

\begin{lemma}\label{lem:twsigns}
For each $L$ there is a choice of the signs common to the given systems for which the following estimates hold uniformly in $L$. Let $M$ be a nonnegative integral power of two. For $D_0\in\{A,b\}$ and every integer interval $I'\subset[M,2M)$,
\begin{equation}\label{eq:twsigns}
 \left|\sum_{n\in I'}D_0(n)\right|\ll M^{\eps_1}\sqrt{\#I'} .
\end{equation}
For $y>0$, $x\in I$, $B=M^{0.02}$ and $\Delta_B K(my)=\int_0^1\kappa(z)K((m+Bz)y)\dd z-K(my)$,
\begin{align}
 \Big|\sum_{m\sim M}A(m)R_I[K(my\,\cdot)](x)\Big|
   &\ll (MX)^{\eps_1}M^{1/2}(MXy)^{-\varpi}(H/X)^\xi,\label{eq:ksum1}\\
 \Big|\sum_{m\sim M}A(m)\Delta_B K(my)\Big|
   &\ll M^{1/2+\eps_1}(My)^{-\varpi}(B/M)^\xi.\label{eq:ksum2}
\end{align}
For $1/2\le r\le2$ and $0\le v\le M^4$,
\begin{equation}\label{eq:phaseblock}
 \Big|\sum_{n\sim M}A(n)\psi(rn/M)e^{\pm i\pi v(n/M)^{2/d}}\Big|\ll M^{1/2+\eps_1}.
\end{equation}
\end{lemma}

\begin{proof}
We choose the signs independently with equal probabilities. For finite sums over squarefree $s$ and $k'\ge1$, the $(2,2k')$-hypercontractivity theorem of Bonami~\cite{Bon}, in the form of~\cite[Chapter~9]{OD}, applied to the real and imaginary parts gives
\[
 \Big\|\sum_s c_s\epsilon(s)\Big\|_{2k'}^2\le 2\sum_s(2k'-1)^{\omega(s)}|c_s|^2 ,
\]
where $\omega(s)$ is the number of prime factors of $s$ and the norm is taken on the probability space of signs. For $I'\subset[M,2M)$ let $n_s$ be the number of integers in $I'$ of the form $sn^2$. Consecutive such integers differ by at least $2\sqrt{sM}$, so $n_s\le1+\#I'/(2\sqrt{sM})$ and $\sum_sn_s^2\ll\#I'\log(2M)$. Grouping by squarefree parts gives, for deterministic weights $|W_n|\le1$,
\begin{equation}\label{eq:moment}
 \Big\|\sum_{n\in I'}D_0(n)W_n\Big\|_{2k'}
       \ll_{k',\eta} M^{\eta_0+\eta}\sqrt{\#I'}
       \qquad(\eta>0).
\end{equation}

We take $\eta=\eps_1/4$ in \eqref{eq:moment}. By Markov's inequality the probability of exceeding $C_1M^{\eps_1}\sqrt{\#I'}$ in \eqref{eq:twsigns} is $O_{k'}(C_1^{-2k'}M^{-k'\eps_1})$. The same estimate holds for \eqref{eq:phaseblock} at fixed $r,v$. There are $O(M^2)$ intervals $I'$, and a grid of polynomial size suffices for $r,v$ since the first derivatives of the sum are bounded by a fixed power of $M$.

For \eqref{eq:ksum1} and \eqref{eq:ksum2} we split $K=\sum_{t_0}K_{t_0}$. Write $(Y,\lambda)=(MX,H/X)$ or $(M,B/M)$ respectively. By \Cref{lem:kernel} the weights in each piece are bounded by a constant times
\[
 (Yy)^{-\varpi}\mathfrak B(t_0)\min\{(\lambda(1+t_0))^2,\lambda(1+t_0)\}.
\]
Indeed Taylor's formula gives the quadratic bound using the two moments of $\kappa$ in the second sum, and the first derivative gives the linear bound. After division by this expression the weights are $O(\mathfrak Z^{-10})$ outside $|\log(Yy)-c_{t_0}|\le C\mathfrak Z^{1/2}$, with $\mathfrak Z=Y(1+t_0)$, by the second bound of \Cref{lem:kernel}. Inside this interval the derivatives of the normalized sums in $\log y$ and, for \eqref{eq:ksum1}, in $x/X$, are $O(\mathfrak Z^C)$ by the first bound, using $\lambda^{-1}\ll Y$. A grid of mesh $\mathfrak Z^{-C-1}$ therefore suffices. At each grid point \eqref{eq:moment} gives probability $O_{k'}(C_1^{-2k'}\mathfrak Z^{-k'\eps_1})$ of exceeding $C_1\mathfrak Z^{\eps_1}M^{1/2}$.

The grid sizes are independent of $k'$, and there are $O(P)$ pieces $I$ in $[P,2P)$. Taking $k'$ large and then $C_1$ large, the sum of the probabilities over all indices and the finite collection of systems is less than one. Summation over $t_0$ by \eqref{eq:betasum} proves both kernel estimates.
\end{proof}

For the rest of the proof of \Cref{thm:main} we fix signs as in \Cref{lem:twsigns}.

\subsection{Recovery from moments}\label{sec:manyrecovery}

Varying the Euler factor at $p$ introduces a sum of the values $f(mp)$ over all $m\ge1$. For the moment let $\mathfrak a,\mathfrak b$ be the discrete measures with masses $A(m),b(m)$ at $m\ge1$. We write
\begin{equation}\label{eq:twsample}
 S_{\mathfrak a}f(x)=\int f(mx)\dd\mathfrak a(m),\qquad
 S=S_{\mathfrak a},\qquad z=z(Sf).
\end{equation}
For smooth $f$ of finite norm rapidly decreasing at infinity, Dirichlet inversion gives $S_{\mathfrak b}Sf=f$. In \Cref{j8:sec:intervals} the measures will also have continuous parts. We describe the recovery in a form that applies in both cases.

For $Rf=-f$ the interpolation error $\Delta Sf$ can be written as an operator $Ef$ bounded in terms of $\norm f$. For small $m$ we can interpolate $-Rf(mx)$ directly. For large $m$ we add a smooth average of $f+Rf=0$ to exploit cancellation in $\mathfrak a$ on intervals shorter than $m$.

Let $I_M=[M,2M)$ for powers $M=2^j$, $j\ge0$, including $(0,1)$ in $I_1$. Take a cutoff $M_0\ge1$ constant on each interpolation interval, and a smooth $\kappa$ supported in $(0,1)$ with integral one and vanishing moments of orders $1,\ldots,J-1$. For $B_M>0$ define
\begin{equation}\label{eq:recoveryE}
 \begin{aligned}
 W_Mf(x)&=\int_{I_M}\left(-Rf(mx)+\1_{M>M_0}
    \int_0^1\kappa(v)(f+Rf)((m+B_Mv)x)\dd v\right)\dd\mathfrak a(m),\\
 Ef&=\sum_M\Delta W_M f .
 \end{aligned}
\end{equation}
In the present case $J=2$, $M_0=X^{0.72}$, $B_M=M^{0.02}$, and $\kappa$ is as in \Cref{lem:twsigns}. Below $L$ we need $Ef$ only at $1$, where $X=M_0=1$. We extend $Ef$ by zero elsewhere below $L$.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:manyerror}
For $f$ of finite norm and each interval $I$ of level $u$ we have
\begin{equation}\label{eq:manyerror}
 |Ef(1)|\ll\norm f,\qquad \sup_I|Ef|\ll X^{-\lambda_u-0.004}\norm f .
\end{equation}
If in addition $f$ is smooth, rapidly decreasing at infinity and satisfies $Rf=-f$, then $Sf=\Dcal z+Ef$ on $\{1\}\cup[L,\infty)$.
\end{proposition}

\begin{proof}
The identity follows block by block from \eqref{eq:recoveryE}. For the small blocks on $I$, the affine Taylor terms disappear under $\Delta$. Applying \eqref{eq:Dinfty} to the remainders and integrating \eqref{eq:ksum1} against $|f(y)|\dd y$ gives
\[
 \sum_{M\le X^{0.72}}\sup_I|\Delta W_Mf|
 \ll X^{0.36-\varpi-u\xi+3\eps_1}\norm f
 \ll X^{-\lambda_u-0.004}\norm f ,
\]
where $\xi=1.99$ and we used \eqref{eq:ulevels}. At $1$ only $M=1$ occurs in this sum and \eqref{eq:Randq} suffices.

In a large block with $B=B_M$ the kernel multiplying $f(t)\dd t$ is
\[
 \frac1{xB}\sum_{m\sim M}A(m)\kappa((t/x-m)/B).
\]
It is supported on $t\asymp MX$ and is $O(X^{-1}M^{\eps_1}B^{-1/2})$ by \eqref{eq:twsigns} and partial summation. The terms involving $Rf$ give the kernel difference $\Delta_B K$ in \eqref{eq:ksum2}. Hence
\[
 |W_Mf(x)|\ll\left(X^{-1+\varpi}M^{\eps_1+\varpi-0.01}
       +X^{-\varpi}M^{1/2+\eps_1-\varpi-0.98\xi}\right)\norm f .
\]
Both powers of $M$ are negative. Summing over $M>X^{0.72}$ gives $O(X^{-1-0.004}\norm f)$, which also bounds the interpolated sum by \eqref{eq:Dinfty}. This proves \eqref{eq:manyerror}.
\end{proof}

To recover $f$ from $Sf=\Dcal z+Ef$ we apply $S_{\mathfrak b}$ for $x\ge L$ and use $Rf=-f$ for $x<L$. We put
\begin{equation}\label{eq:recoverU}
 \begin{aligned}
 Uf&=S_{\mathfrak b}Ef,\qquad \mathcal Jz=S_{\mathfrak b}(\Dcal z) && (x\ge L),\\
 Uf&=-Rf,\qquad\quad \mathcal Jz=0 &&(0<x<L).
 \end{aligned}
\end{equation}
The identity $f=Uf+\mathcal Jz$ reduces the problem to inverting $1-U$. The following estimates apply to both real and complex moments.

\begin{proposition}\label{prop:twrecover}
Suppose $0<\tau<\varpi$, $\eps_1=\tau/100$, and $\mathfrak b$ has total variation $O(M^{1+\eps_1})$ on $[1,M]$ and density $O(m^{-\delta_\circ})$ on $(0,1)$ for some $0\le\delta_\circ<\tau$. For $\sigma\in\{\tau,\varpi\}$ assume
\begin{align}
 \int_0^L\big(|Rf(x)|x^{-\sigma}+|Ef(x)|x^{-\delta_\circ}\big)\dd x
 +\sum_I H X^{\eps_1}\sup_I|Ef|&=o(1)\norm f,\label{eq:recoveryU}\\
 \int_{L\le x\le X^{1/4}}|\mathcal Je(x)|\dd x&\ll X^{-3\sigma/16}\log X\label{eq:recoveryJ}
\end{align}
for each basis vector $e$ on $I$. Then for $L$ sufficiently large,
\begin{equation}\label{eq:Ke}
 \norm{Uf}_\sigma=o(1)\norm f,\qquad
 \mathcal K=(1-U)^{-1}\mathcal J,\qquad
 \norm{\mathcal Ke}_\sigma\ll X^{-3\sigma/16}\log X .
\end{equation}
If $Rf=-f$, $Sf(x)\ll_{f,\eps}x^{-1+\eps}$ at infinity for every $\eps>0$, and for $x\ge L$ we have $S_{\mathfrak b}Sf(x)=f(x)$ as an improper integral with $Sf(mx)=(\Dcal z+Ef)(mx)$ for $|\mathfrak b|$-almost every $m$, then $f=\mathcal Kz(Sf)$.
\end{proposition}

\begin{proof}
For $D_0\ge L$ the change of variable $y=mx$ gives
\begin{equation}\label{eq:SBnorm}
 \int_{D_0}^\infty |S_{\mathfrak b}Y(x)|x^{-\sigma}\dd x
 \le\int_0^\infty |Y(y)|y^{-\sigma}
       \int_{(0,y/D_0]}m^{\sigma-1}\dd|\mathfrak b|(m)\dd y .
\end{equation}
The inner integral is $O((y/D_0)^{\sigma-\delta_\circ})$ below $D_0$ and $O((y/D_0)^{\sigma+\eps_1})$ above it. For $Y=Ef$, $D_0=L$, this proves the bound for $U$ by \eqref{eq:recoveryU}. For $Y=\Dcal e$, $D_0=\max(L,X^{1/4})$, the support is $I$ and \eqref{eq:Dinfty} gives the bound
\[
 \ll X^{-\sigma}\log X\cdot X^{3(\sigma+\eps_1)/4}
 \ll X^{-3\sigma/16}\log X .
\]
Together with \eqref{eq:recoveryJ} this bounds $\mathcal Je$ in \eqref{eq:recoverU}. Inversion in the norm $\norm{\cdot}_\varpi$, followed by $\mathcal Ke=\mathcal Je+U\mathcal Ke$ for $\sigma=\tau$, proves \eqref{eq:Ke}. The moments of $Sf$ are $O_{f,\eps}(HX^{-1+\eps})$, so the series for $\mathcal Kz$ converges absolutely in both norms. For $x\ge L$ we restrict the inversion integral to $m<X'/x$, with $X'$ running through the right endpoints of the half-open intervals. The part with $Ef$ converges absolutely for almost every $x$ by \eqref{eq:SBnorm}, and the interpolant gives the partial sums of $\mathcal Jz$, convergent in norm by the basis estimates. Thus $f-Uf=\mathcal Jz$ almost everywhere, proving the identity.
\end{proof}

Here $\delta_\circ=0$ and $b(m)\ll m^{\eps_1}$. In \eqref{eq:recoveryU} the integral is $O(L^{2-\ell-\varpi-\sigma}\norm f)$ by \eqref{eq:Randq} and the sum is $O(L^{\eps_1-0.004}\norm f)$ by \eqref{eq:manyerror} and \eqref{eq:ulevels}. For $L\le x\le X^{1/4}$, partial summation of \eqref{eq:twsigns} against the affine function $(\Dcal e)(mx)$ gives
\[
 |\mathcal Je(x)|\ll\frac{\log X}{H}(X/x)^{\eps_1}\big((H/x)^{1/2}+1\big).
\]
Since $H\gg X^{0.30}$, integration gives $O(X^{-0.02})$ in \eqref{eq:recoveryJ}. This proves recovery for the signed coefficients.

\section{The functional equation and primitivity}\label{sec:manyfixed}

Write $B_{\mathbf u}$ for the coefficients of the quotient of the corrected product by the initial one. The Dirichlet coefficients $a$ of \eqref{eq:Fdef} then satisfy $a=A*B_{\mathbf u}$. For a rapidly decreasing test function $f$,
\[
 \sum_n a(n)f(n)=\sum_n B_{\mathbf u}(n)(Sf)(n).
\]
The contribution from primes is linear in the corrections by \eqref{eq:duality}. To solve for the corrections we need a smaller bound for the contribution from composite integers, even on the shortest intervals of the partition.

\subsection{The composite coefficients}

For an interval $I\subset[X,2X]$ of length $Y\ge X^\eta$, $\eta>0$ fixed, Shiu's theorem~\cite[Lemma~3.2]{MR} gives for multiplicative $0\le f\le1$
\begin{equation}\label{eq:shiu}
 \sum_{n\in I} f(n)\ll_\eta \frac{Y}{\log X}
               \exp\left(\sum_{p\le2X}\frac{f(p)}p\right).
\end{equation}
We shall apply this to a weight multiplied by $n^\lambda$, here and in \Cref{j4:sec:equations}. A further factor per prime divisor makes the contribution from composites smaller than that from primes.

\begin{lemma}\label{lem:squarefree}
Suppose $w\ge0$ is multiplicative, supported on squarefree integers with prime factors at least $L$, and $w(p)\le C(\log p)^{-3}$ with $C\ge1$. For $L$ large in terms of $C$ and $Y\ge X^{0.29}$,
\[
 \sum_{n\in I}w(n)+(\log L)\sum_{\substack{n\in I\\n\ {\rm composite}}}w(n)
 \ll_C Y(\log X)^{-4}\qquad(X\ge2).
\]
\end{lemma}

\begin{proof}
We may assume $K=\log L\le A=\log(2X)$. Put $\lambda=A^{-1}\log(A^3/(CK))$ and $f(n)=K^{\omega(n)}w(n)n^\lambda$, setting $f(n)=0$ if a prime divisor exceeds $2X$. For $K\le t=\log p\le A$ we have $CKt^{-3}\ee^{\lambda t}\le1$ since $t^{-1}\log(t^3/(CK))$ decreases on $[K,\infty)$. Hence $f\le1$. For $2t\le A$, $\lambda t\le(3/2)\log(2t)$, giving $f(p)\ll_C Kt^{-3/2}$. By \eqref{eq:mertens} these primes contribute $O_C(K^{-1/2})$ to $\sum f(p)/p$, and the primes above $\sqrt{2X}$ contribute $O(1)$. Now \eqref{eq:shiu} and $X^{-\lambda}\asymp_C K A^{-3}$ give the result since $\omega(n)\ge2$ on the composite support.
\end{proof}

For $\mathbf u=(u_{Ir})$ we take the closed ball of radius $1/2$ in the norm
\[
 \norm{\mathbf u}_*=\sup_I X^\theta(\log X)^3\sum_{r<J}|u_{Ir}|.
\]
The corrections of \eqref{eq:duality} satisfy $|c_p|\le p^{-\theta}(\log p)^{-3}$ for large $L$. The quotient of the corrected local factor by the original one is $A_p/Q_{p,c_p}$. Its coefficients define the multiplicative function $B_{\mathbf u}$ by
\begin{equation}\label{eq:rub}
 \sum_{l\ge0}B_{\mathbf u}(p^l)T^l=\frac{A_p(T)}{Q_{p,c_p}(T)}\quad(p\ge L),\qquad
 r_{\mathbf u}(n)=\begin{cases}0&n\text{ prime},\\ B_{\mathbf u}(n)&\text{otherwise}.\end{cases}
\end{equation}
The quotient is one below $L$. Thus $B_{\mathbf u}(p)=c_p$ above the cutoff and $r_{\mathbf u}(1)=1$. We write $\Delta_{\mathbf u,\mathbf u'}r=(r_{\mathbf u}-r_{\mathbf u'})/\norm{\mathbf u-\mathbf u'}_*$ for $\mathbf u\ne\mathbf u'$.

Let $\mathfrak m$ be the nonnegative multiplicative function vanishing on the positive powers of primes outside $\Primes$, with
\begin{equation}\label{eq:maj}
 \mathfrak m(p)=Cp^{-\theta}(\log p)^{-3},\qquad \mathfrak m(p^l)=\big(C(\log p)^{C_0}\big)^l\quad(l\ge2,\ p\in\Primes).
\end{equation}
By \eqref{eq:Qlip} a sufficiently large $C$ makes $\mathfrak m(n)$ a majorant at composite $n$ for $B_{\mathbf u}(n)$ and $r_{\mathbf u}(n)$ and for their difference quotients. Indeed, expanding a difference of products by changing one prime factor at a time gives at most $\omega(n)$ terms, a factor absorbed by increasing $C$. In the fixed point argument below the estimates for the linear expressions in $r_{\mathbf u}$ apply also with $r_{\mathbf u}$ replaced by $\Delta_{\mathbf u,\mathbf u'}r$, for the same pair of parameters throughout.

The function $\mathfrak m_*(n)=n^\theta\mathfrak m(n)$ is supported on integers whose prime factors are at least $L$. Since $\mathfrak m_*(p^j)\le(C(\log p)^{C_0}p^\theta)^j$ for $j\ge2$ and $\theta<1/2000$, for large $L$
\begin{equation}\label{eq:uh}
 \mathfrak m_*(p)\le C(\log p)^{-3},\qquad\sum_{n>1}\frac{\mathfrak m_*(n)}n=o(1),\qquad\mathfrak m_*(n)\le n^{\theta+\eps_1} .
\end{equation}

\begin{lemma}\label{lem:usquare}
Let $x\asymp X$ and $Y\asymp X^{0.30}$. The number of $n\in[x,x+Y)$ divisible by $m^2$ for some $m>X^{1/1500}$ is $O(YX^{-1/1500})$.
\end{lemma}

\begin{proof}
The values $X^{1/1500}<m\le X^{0.29}$ contribute $O(YX^{-1/1500}+X^{0.29})$ multiples of $m^2$. If $m\ge X^{0.355}$, then $n=rm^2$ with $r\ll X^{0.29}$, and each $r$ allows at most $1+O(Y/\sqrt{rX})$ values of $m$, in total $O(X^{0.29}+YX^{-0.355})$.

In a dyadic block $M<m\le2M$ with $X^{0.29}\ll M\ll X^{0.355}$, each $m$ contributes at most once and must satisfy $\|x/m^2\|<Y/M^2$. We apply the fractional part estimate of Filaseta and Trifonov~\cite[Theorem~6]{FT} to $f(u)=x/u^2$ with $r=3$, $N=M$, $T=x/M^2$ and $\delta=Y/M^2$. Here $|f^{(j)}(u)|\asymp TM^{-j}$ for $1\le j\le3$, and the condition on $\delta$ follows from $Y=o(\min\{X/M,M^4/X+X/M^2\})$. Consequently
\[
 \#\{M<m\le2M:\|x/m^2\|<Y/M^2\}
 \ll (XM)^{1/6}+Y/M+(XY)^{1/4}M^{-1/2}\ll X^{0.226}.
\]
Summing over the $O(\log X)$ blocks proves the claim.
\end{proof}

\begin{lemma}\label{lem:ucomposite}
Uniformly for $x\ge L/2$ and $Y\asymp x^{0.30}$,
\[
 \sum_{\substack{x\le n<x+Y\\ n\ {\rm composite}}}\mathfrak m_*(n)=o\big(Y(\log x)^{-4}\big).
\]
\end{lemma}

\begin{proof}
Write $n=ls$, where $l$ is the product of the prime powers $p^j\parallel n$ with $j\ge2$. Then $s$ is squarefree and coprime to $l$. If $l>x^{1/500}$, then $m^2\mid n$ with $m=\prod_{p^j\parallel l}p^{\lfloor j/2\rfloor}\ge l^{1/3}$, and \Cref{lem:usquare} with $\mathfrak m_*(n)\le n^{\theta+\eps_1}$ and $\theta+\eps_1<1/1500$ settles these $n$. For $l\le x^{1/500}$ the interval for $s$ has length $Y/l\ge(x/l)^{0.29}$. Applying \Cref{lem:squarefree} to the squarefree restriction of $\mathfrak m_*$, using that $s$ is composite if $l=1$, bounds the remaining sum by
\[
 \ll \frac{Y}{(\log x)^4}
    \left(\frac1{\log L}+\sum_{l>1}\frac{\mathfrak m_*(l)}l\right).
\]
This suffices by \eqref{eq:uh}.
\end{proof}

Since $H\gg X^{0.30}$, $I$ is covered by $O(H/X^{0.30})$ intervals of length $X^{0.30}$, so \Cref{lem:ucomposite} gives
\begin{equation}\label{eq:twshort}
 \sum_{\substack{n\in I\\ n\ {\rm composite}}} \mathfrak m(n)
           =o\big(X^{-\theta}H(\log X)^{-4}\big).
\end{equation}

\subsection{The fixed point}

The argument uses only the estimates above and works also for the real moments in \Cref{j8:sec:recovery}. To match the main term $\Vcal(f)$ we use $f=\mathcal Kz$ and subtract the terms of the convolution at $1$ and at the composites. This gives the map
\begin{equation}\label{eq:tfunctional}
 \Real\sum_{I,r}(\mathcal T\mathbf u)_{Ir}z_{Ir}
 =\Vcal(\mathcal Kz)-\Real\sum_n r_{\mathbf u}(n)\big(\Dcal z+E\mathcal Kz\big)(n)
\end{equation}
on finitely supported moments. The right side is real linear in $z$ and hence determines the coefficients uniquely.

\begin{proposition}\label{prop:twfixed}
Suppose \eqref{eq:Dinfty}--\eqref{eq:duality} hold for fixed $J$ and \eqref{eq:recoveryU}, \eqref{eq:Ke} hold with $|Ef(1)|\ll\norm f$. Assume the majorant for $r_{\mathbf u}$ and its difference quotients satisfies \eqref{eq:uh} and \eqref{eq:twshort}, where $0<\tau<\varpi$ and $\theta=\tau/8$. Let $\Vcal$ be real linear with $|\Vcal(f)|\ll\norm f_\tau$. For sufficiently large $L$ the map \eqref{eq:tfunctional} has a unique fixed point in $\norm{\mathbf u}_*\le1/2$. If a test function $f$ satisfies $\norm f_\varpi+\norm f_\tau<\infty$ and $Sf(x)\ll_{f,\eps}x^{-1+\eps}$ at infinity for every $\eps>0$, then with $z=z(Sf)$ this fixed point satisfies
\begin{equation}\label{eq:twmaster}
 \Real\sum_n B_{\mathbf u}(n)Sf(n)
 =\Vcal(\mathcal Kz)+\Real\sum_n r_{\mathbf u}(n)\big(\Delta Sf-E\mathcal Kz\big)(n).
\end{equation}
The right side equals $\Vcal(f)$ if $\mathcal Kz=f$ and $\Delta Sf=Ef$ on the support of $r_{\mathbf u}$. In general it differs from $\Vcal(f)$ by at most a constant times
\begin{equation}\label{eq:testloss}
 \norm f+\sum_{\sigma\in\{\tau,\varpi\}}\norm{\mathcal Jz-f}_\sigma
           +\sum_n|r_{\mathbf u}(n)\Delta Sf(n)|.
\end{equation}
\end{proposition}

\begin{proof}
The bound \eqref{eq:twshort} applies to both $r=r_{\mathbf u}$ and $r=\Delta_{\mathbf u,\mathbf u'}r$. In either case $\sum_n|r(n)Ef(n)|\ll\norm f$ by \eqref{eq:recoveryU} and the bound at $1$. On a basis vector $e$ on $I$, the terms involving $\mathcal Ke$ in \eqref{eq:tfunctional} are $O(X^{-3\tau/16}\log X)$ by \eqref{eq:Ke}. The remaining term is bounded by
\[
 \frac{\log X}{H}\sum_{n\in I}|r(n)|=o(X^{-\theta}(\log X)^{-3})
\]
up to a constant. Since $3\tau/16>\theta$ and $\Vcal$ is independent of $\mathbf u$, the norm of $\mathcal T\mathbf u$ and the Lipschitz constant on the ball are both $o(1)$. The contraction mapping theorem gives the fixed point.

For $z=z(Sf)$ we have $z_{Ir}\ll_{f,\eps}HX^{-1+\eps}$ by \eqref{eq:recovermom} and Brun--Titchmarsh. With $\eps<\theta$, \eqref{eq:Ke} and \eqref{eq:uh} justify summation over all intervals and absolute convergence of the coefficient sums. By \eqref{eq:duality} the left side of \eqref{eq:tfunctional} at the fixed point is the prime contribution to \eqref{eq:twmaster}. Adding the remaining terms gives the identity. Finally $\mathcal Kz-f=\mathcal Jz-f+U\mathcal Kz$, so \eqref{eq:Ke} bounds $\norm{\mathcal Kz}$ and $\norm{\mathcal Kz-f}_\tau$ by the first two terms of \eqref{eq:testloss} up to a constant. This proves the error bound.
\end{proof}

For \Cref{thm:main} we take $L$ large enough for the given finite collection and the signs of \Cref{lem:twsigns}. The left side of \eqref{eq:twmaster} is $\Real\sum_n a(n)f(n)$ by convolution. For real local data the operators commute with conjugation and $\Vcal$ is invariant under it. Hence conjugating both $\mathbf u$ and $z$ preserves \eqref{eq:tfunctional}, so uniqueness makes the fixed point real.

\subsection{The functional equation and a weighted sum of coefficients}\label{sec:manyfinish}

When $Rf=-f$, \Cref{prop:twrecover,prop:manyerror} give $\mathcal Kz=f$ and $Sf-\Dcal z=Ef$ on the support of $r_{\mathbf u}$. Thus \eqref{eq:twmaster} reduces to $\Real\sum_n a(n)f(n)=\Vcal(f)$. For the two functions in \eqref{eq:twotests} the right side vanishes, giving \eqref{eq:tests0}. These two identities are the real and imaginary parts of
\[
 \Theta(y)=w y^{-1}\overline{\Theta(1/y)},\qquad
 \Theta(y)=\sum_{n\ge1}a(n)g_0(ny).
\]
The theta transformation with the conjugate series~\cite[(3)--(6), (9) and Remark~2.5]{Dok} now gives the entire continuation of $G(s)F(s)$ and \eqref{eq:basefe}. Indeed, \eqref{eq:g0} and $a(n)\ll_\eps n^\eps$ give $\Theta(y)\ll_L\exp(-c'_L y^{1/h})$ for $y\ge1$. The split Mellin integral is therefore bounded in vertical strips and at most $\exp(O_L((1+R_0)\log(2+R_0)))$ on $|s|\le R_0$. Since $1/G$ is entire of finite order and \eqref{eq:localcoef} gives both coefficient bounds, $F\in\Sel$ has degree $d$.

To prove primitivity we use \eqref{eq:twmaster} a second time, taking the phase from \eqref{eq:vphase}. We put
\[
 f(x)=\psi(x/Z)\ee^{\mp i\vartheta(x)},\qquad
 \vartheta(x)=2\pi h x^{1/h}-\beta ,
\]
for large $Z$ and either sign. Here $z=z(Sf)$ and the interpolation error must be estimated directly. We claim that
\begin{equation}\label{eq:oscerror}
 |\Delta Sf(x)|\ll Z^{1-\varpi}x^{-1-0.004}\qquad (x=1\ \text{or}\ x\ge L).
\end{equation}
For $x=1$ or $L\le x\le Z^{7/8}$ only $O(1)$ blocks $M\asymp Z/x$ contribute to $Sf(y)$ for $y$ in the interval containing $x$ (or $y=1$). In \eqref{eq:phaseblock} we have $r=My/Z$ and $v=2h(My)^{2/d}\le M^4$ for large $Z$, since $M\gg Z^{1/8}$. Thus \eqref{eq:Dinfty} bounds $x^{1+0.004}|\Delta Sf(x)|$ by
\[
 O(Z^{1/2+2\eps_1}x^{1/2+0.004})=O(Z^{1-\varpi}).
\]
For $Z^{7/8}<x\le3Z$ in an interval of level $u$, the affine Taylor terms of $f(my)$ are reproduced exactly. Since $y^2|f''(y)|\ll Z^{4/d}$, the corresponding bound is $O(Z^{1+\eps_1+4/d}x^{0.004-2u})=O(Z^{1-\varpi})$ by $u\ge0.49$ and $d\ge5$. For $x>3Z$ the left side of \eqref{eq:oscerror} vanishes.

On $[L,\infty)$ we have $f-\mathcal Jz=S_{\mathfrak b}\Delta Sf$, and both $f$ and $\mathcal Jz$ vanish below $L$. Thus \eqref{eq:oscerror}, $\sum_m|b(m)|m^{-1-0.004}\ll1$ and \eqref{eq:uh} bound \eqref{eq:testloss} by $O(Z^{1-\varpi})$. Finally, the leading term of $\Vcal(f)$ in \eqref{eq:vphase} is the integral of $c_L x^{-\tau}\psi(x/Z)\cos^2\vartheta(x)$. Integration by parts in the term $\cos(2\vartheta(x))$ and $\varpi>\tau$ give
\begin{equation}\label{eq:signed}
 \Real\sum_{n\ge1}a(n)f(n)=\frac{c_L}2Z^{1-\tau}\int_1^2\psi(y)y^{-\tau}\dd y+o(Z^{1-\tau}).
\end{equation}

\subsection{Primitivity and zeros off the critical line}\label{sec:zeros}

The Lindelöf hypothesis for $\Sel$ asserts that $F(1/2+it)\ll_{F,\eps}(2+|t|)^\eps$ for every $F\in\Sel$. For entire $F$ it follows from the Riemann hypothesis for $F$ by the argument of~\cite[\S14.2]{Tit}.

Fix one of the functions $F$ constructed above. The asymptotic formula \eqref{eq:signed} forces a large mean value on vertical lines. The following mean value bounds, valid in all of $\Sel$, show how this excludes a factorization into nonunits.

\begin{lemma}\label{lem:rd-moments}
Let $H\in\Sel$ have degree $d_H$. For $1/2\le\sigma\le1$ and $\eps>0$ the following bounds hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\int_T^{2T}|H(\sigma+it)|^2\dd t\ll_{H,\sigma,\eps}T^{\max(1,d_H(1-\sigma))+\eps}$.
\item If the Dirichlet series of $H$ converges absolutely at $\alpha\in(0,1]$, then
\[
 \int_T^{2T}|H(1/2+it)|^2\dd t\ll_{H,\eps}T^{\max(1,d_H\alpha/2)+\eps}.
\]
\item If $d_H\ge3$ and $H=H_1H_2$ with nonunits $H_1,H_2\in\Sel$, then
\begin{equation}\label{eq:productmean}
 \int_T^{2T}|H(1/2+it)|\dd t\ll_{H_1,H_2,\eps}T^{(d_H+1)/4+\eps}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For $H\ne1$ suppose $\sum_{n\le x}|a_H(n)|^2\ll_\eta x^{\beta+\eta}$ for all $\eta>0$, $0<\beta\le1$. Potter's mean-square theorem~\cite[Theorem~3, p.~476]{Pot} gives the exponent $1$ on $\Real s=b$ for $b>b_0=\max(1/2,(1+\beta)/2-1/d_H)$. His two series are $H(s)$ and $\overline{H(\bar s)}$ with $l_n=k_n=n$, $l=a=1$ and $c=d_H$, since the modulus of the functional equation factor is $\asymp_{H,\sigma}|t|^{d_H(1/2-\sigma)}$ at large heights. By reflection the exponent at $1-b$ is at most $1+d_H(2b-1)$. Mean-square convexity~\cite[pp.~467--468]{Pot} between these lines and $b\downarrow b_0$ give
\[
 \int_T^{2T}|H(\sigma+it)|^2\dd t
 \ll_{H,\sigma,\eps}T^{\max\{1,d_H((1+\beta)/2-\sigma)\}+\eps}.
\]
The Ramanujan bound allows $\beta=1$ in (i) and $\beta=\alpha$ in (ii) by absolute convergence. These bounds also hold for $H=1$. In (iii) the degrees $d_i=d_{H_i}\ge1$~\cite[Theorem~3.1]{CG} sum to $d_H\ge3$, so $\sum_i\max(1,d_i/2)\le(d_H+1)/2$. Cauchy--Schwarz and (i) give \eqref{eq:productmean}.
\end{proof}

\begin{proposition}\label{prop:meanbig}
Let $1/2\le\sigma<1-1/d-\tau$, $I=[11T/10,19T/10]$ and $\kappa(\sigma)=\frac12+\frac d2(1-\tau-\sigma)$. For either sign and all large $T$,
\[
 \int_{\pm t\in I}|F(\sigma+it)|\dd t\gg_{F,\sigma}T^{\kappa(\sigma)}.
\]
\end{proposition}

\begin{proof}
Choose $Z$ with $2\pi Z^{1/h}=5T/4$, and let $\widehat f_\pm(s)=\int_0^\infty f(x)x^{s-1}\dd x$ for the test function $f=\psi(x/Z)\ee^{\mp i\vartheta(x)}$ of \eqref{eq:signed}. After the substitution $x=Z\ee^v$ the phase of $\widehat f_\pm(\sigma+it)$ has derivative $t\mp(5T/4)\ee^{v/h}$ on $0<v<\log2$ and second derivative of size $\asymp T$. Since $(5/4)2^{1/h}<19/10$, the derivative is $\gg T+|t|$ unless $\pm t\in I$. The second derivative test and repeated integration by parts give
\[
 |\widehat f_\pm(\sigma+it)|\ll Z^\sigma T^{-1/2}\quad(\pm t\in I),\qquad
 |\widehat f_\pm(\sigma+it)|\ll_A Z^\sigma(T+|t|)^{-A}\quad(\pm t\notin I).
\]
Writing the sum in \eqref{eq:signed} as a Mellin integral of $F\widehat f_\pm$ and moving the line to $\Real s=\sigma$, which is possible since $F$ is entire of polynomial growth in vertical strips, we obtain $Z^{1-\tau}\ll Z^\sigma T^{-1/2}\int_{\pm t\in I}|F(\sigma+it)|\dd t+O(1)$, which is the claim since $Z\asymp T^{d/2}$.
\end{proof}

\begin{corollary}\label{cor:primitive}
The function $F$ is primitive, and it does not satisfy the Lindel\"of hypothesis.
\end{corollary}

\begin{proof}
At $\sigma=1/2$ the exponent is $\kappa(1/2)=\frac12+\frac d4-\frac{d\tau}2$. It exceeds the exponent $(d+1)/4$ of \eqref{eq:productmean} by $\frac14-\frac{d\tau}2>0$, so $F$ has no factorization into nonunits, and it exceeds $1$, so $F(1/2+it)\ll(2+|t|)^\eps$ fails for small $\eps$.
\end{proof}

This completes the proof of \Cref{thm:main}. We now use \Cref{prop:meanbig} away from the critical line to count zeros. The density hypothesis for the Riemann zeta function asserts that $N_\zeta(\sigma,T)\ll_\eps T^{2(1-\sigma)+\eps}$ for $1/2\le\sigma\le1$.

\begin{theorem}\label{thm:density}
Let $\tau=1/(100d(d-1))$. The functions in \Cref{thm:range,thm:large,thm:boundary} may be chosen so that each satisfies
\[
 N_F(b,T)-N_F(1,T)\gg_{F,b,\eps}T^{1-d\tau-\eps}\log T
 \qquad(1/2\le b<1-1/d-\tau,\ \eps>0)
\]
for all sufficiently large $T$. In particular each has infinitely many zeros in $b<\Real s<1$ for every $b<1-1/d-\tau$, and the analogue of the density hypothesis fails at $\sigma=1-2/d$.
\end{theorem}

\begin{proof}
Fix $b<\sigma<1-1/d-\tau$, so that $\kappa=\kappa(\sigma)>1$, and $0<\lambda<\kappa-1$. On $I=[11T/10,19T/10]$ put $\mathcal E_+=\{t\in I:|F(\sigma+it)|\ge T^\lambda\}$. By \Cref{prop:meanbig} at positive heights, the integral of $|F(\sigma+it)|$ over $\mathcal E_+$ is $\gg T^\kappa$, since the complement contributes $O(T^{1+\lambda})$. As $d(1-\sigma)>1$, \Cref{lem:rd-moments}(i) and Cauchy--Schwarz give $|\mathcal E_+|\gg T^{2\kappa-d(1-\sigma)-\eps}=T^{1-d\tau-\eps}$.

Take $2-\sigma<r<2-b$ and put $\delta=\sigma-2+r$. Littlewood's lemma in the form of Smith~\cite[Lemma~6]{Smi} applies with centre $2+it$ and radius $r$. Indeed $F$ and $1/F$ are bounded on $\Real s\ge2$, and on $\Real s=-1$ the functional equation gives $|F(-1+it)|\asymp_F |t|^{3d/2}$ at large heights. If the disc contains fewer than $\gamma\log t$ zeros, the lemma gives $\log|F(\sigma+it)|\ll_{F,\delta}\gamma\log t$. For sufficiently small fixed $\gamma>0$ this excludes $t\in\mathcal E_+$. Thus for every $t\in\mathcal E_+$ there are $\gg_{F,b}\log T$ zeros with $\Real\rho>b$ and $|\Imag\rho-t|<2$.

A maximal $4$-separated subset of $\mathcal E_+$ has at least $|\mathcal E_+|/8$ points. The open intervals of radius two about them are disjoint and lie in $(T,2T)$. Their zeros contribute $\gg T^{1-d\tau-\eps}\log T$ in total. At most $O_{F,\eps}(T^\eps)$ have real part at least one by \Cref{thm:densityupper}, negligible for $\eps<(1-d\tau)/2$. The same lower bound follows for larger $\eps$. This proves the assertion for $b\ge1/2$ and implies the infinitude for every smaller $b$. At $b=1-2/d$ the conjectured exponent $4/d$ is smaller than $1-d\tau$.
\end{proof}

\section{Positive coefficients and zeros near one}\label{j8:sec:setting}

To obtain positive coefficients we replace the cancellation from the signs in \Cref{thm:main} by subtraction of the polar terms. A pole of order $k$ at $1$ contributes $k$ to each prime coefficient, while a zero at $1-z$ contributes $-p^{-z}$. This suggests prescribing the traces below before imposing the functional equation.

Fix $0<\eta\le1$, a prime $\ell$, a large integer $d$ and $Q=\ell^{n_\ell}$ with $n_\ell$ a large positive integer. Put $\delta=\eta/(1000d)$ and $\mathsf L(x)=1+\log^+x$.
We use the completion factor $Q^s\GR(s)^d$ of conductor $Q^2$. For real coefficients the functional equation with root number one is
\begin{equation}\label{j8:eq:nearfe}
 Q^s\GR(s)^dF(s)=Q^{1-s}\GR(1-s)^dF(1-s).
\end{equation}

We fix integers $k\ge0$ and $N_\cA\ge0$ and a real number $R_0\ge1$. We consider sets $\cA\subset\C$ of at most $N_\cA$ elements, closed under complex conjugation, such that
\begin{equation}\label{j8:eq:Aset}
 0\le\Real z\le\delta/2,\qquad |z|\le R_0\qquad(z\in\cA),\qquad\qquad |z-z'|\ge1\qquad(z\ne z'),
\end{equation}
and $0\notin\cA$ if $k\ge1$. We put
\begin{equation}\label{j8:eq:Tp}
 T_p=k-\sum_{z\in\cA}p^{-z}\quad(p\ne\ell),\qquad s_z=1-z\quad(z\in\cA),
\end{equation}
so that $T_p$ is real, and we fix $e\in\{k,d\}$.

\begin{proposition}\label{j8:thm:additional}
Let $d$ be sufficiently large in terms of $\eta$, $k$, $N_\cA$ and $R_0$, and $n_\ell$ sufficiently large in terms of these, $d$ and $\ell$. For every set $\cA$ as above there is a primitive $F\in\Sel$ with real coefficients, satisfying \eqref{j8:eq:nearfe}, with
\begin{align}
 F(s)&=(1-\ell^{-s})^{-e}\prod_{p\ne\ell}\det(I-U_pp^{-s})^{-1},\label{j8:eq:local}\\
 a_F(p)&=T_p+c_p,\qquad |c_p|\le Q^{-\delta}p^{-\delta}\mathsf L(p)^{-6}\qquad(p\ne\ell),\label{j8:eq:trace}
\end{align}
where $U_p\in\SU(d)$ has an eigenvalue multiset invariant under conjugation, and $c_p=0$ unless $p\ge Q^{0.35}$. In $\Real s>1-\delta$ the zeros of $F$ are precisely the simple zeros $s_z$ for $z\in\cA$, and the only pole, present when $k\ge1$, is of order $k$ at $1$. The function $F$ has no zeros in
\begin{equation}\label{j8:eq:middle}
 (1+\eta)/d\le\Real s\le1-(1+\eta)/d,
\end{equation}
and $|F(1/2+it)|\asymp_F|t|^{d/4-1/2-\eta/8}$ as $|t|\to\infty$. If $k=0$, then $F$ and its completion are entire. If $k\ge1$ and $T_p\ge Q^{-\delta}/4$ for all $p\ne\ell$, then all Dirichlet coefficients of $F$ and all prime-power coefficients of $\log F$ are strictly positive.
\end{proposition}

\subsection{Consequences for prime sums and real zeros}\label{j8:sec:proofs}

With $\eta=k=N_\cA=R_0=1$, $e=d$ and $\cA=\{a\}$, vary $a$ in $[Q^{-\delta},2Q^{-\delta}]\subset(0,\delta/2]$. The resulting primitive functions $F_a$ have a simple pole at $1$ and are distinguished by their zeros $1-a$. Their coefficients are strictly positive since $1-p^{-a}\ge a/3$. By \eqref{j8:eq:trace} and \eqref{eq:mertens}, $\pair{F_a}{F_{a'}}=\log\log x+O_{a,a'}(1)$ even for $a\ne a'$, contradicting part~(ii) of \Cref{conj:mixed}.

A real zero of a Dirichlet $L$-function sufficiently close to $1$ in terms of its conductor would be a Landau--Siegel zero. Such zeros are excluded by the generalized Riemann hypothesis for Dirichlet $L$-functions, proved by Alp\"oge~\cite{Alp}. Liu~\cite[Theorem~1.1]{Liu} gives a written account. In $\Sel$ real zeros can approach $1$ at fixed degree and conductor even for positive coefficients. For the relation between zeros near $1$ in $\Sel$ and the constant term of the logarithmic derivative, see T\'afula~\cite{Taf25}.

In the next two theorems $d$ is any sufficiently large integer and $n_\ell$ is sufficiently large in terms of $d$ and $\ell$. All functions have real coefficients, local factors $\det(I-U_pp^{-s})^{-1}$ with $U_p\in\SU(d)$ at every prime, and functional equation \eqref{j8:eq:nearfe}.

\begin{theorem}\label{thm:nearone}
For every sufficiently small $a>0$ there is a primitive $F\in\Sel$ with a double pole at $1$ and a simple zero at $1-a$. All Dirichlet coefficients of $F$ and all prime-power coefficients of $\log F$ are strictly positive. A primitive entire function in $\Sel$ with the same simple zero also exists.
\end{theorem}

\begin{proof}[Proof of \Cref{thm:nearone}]
Take $\eta=N_\cA=R_0=1$, $e=d$ and $\cA=\{a\}$ with $0<a\le\delta/2$ in \Cref{j8:thm:additional}. For $k=2$ the traces $2-p^{-a}\ge1$ give both positivity assertions. Taking $k=0$ gives the entire function.
\end{proof}

Positivity restricts the number of zeros that can approach $1$ in this way. Suppose that $F\in\Sel$ has real coefficients, satisfies \eqref{j8:eq:nearfe} with $Q\ge2$ and has a pole of order $k\ge1$ at $1$. Assume that $a_F(p)\ge0$ and that each local factor has degree at most $d$ with parameters of modulus at most one. For $0<u<1$ and $t=u/\log Q$, the logarithmic derivative formula~\cite[(2.6), (3.1)--(3.2)]{Taf25} for the zeros of the completion, counted with multiplicity, gives
\[
 \sum_{\rho}\Real\frac{t}{1+t-\rho}
 = k+u+t\Real\frac{F'}F(1+t)+O_{d,k}(t)
 \le k+u+O_{d,k}(t).
\]
The prime terms of $F'/F$ are nonpositive, and the higher powers contribute $O_d(1)$. Every summand on the left is nonnegative and is at least $(1+u)^{-2}$ if $|\rho-1|\le ut$. Thus for $u=u_{d,k}>0$ sufficiently small, the disc $|\rho-1|\le u^2/\log Q$ contains at most $k$ zeros, including nonreal zeros.

For example, taking $\eta=R_0=1$, $N_\cA=2$, $k=e=3$ and $\cA=\{i,-i\}$ gives $T_p=3-2\cos(\log p)\ge1$, hence a primitive function with a triple pole at $1$, simple zeros at $1\pm i$ and both positivity properties.

For $F\in\Sel$ we extend $b_F(n)$ by zero off the prime powers. Kaczorowski and Perelli~\cite[(1.1) and Theorem~1]{KP03} proved that the prime number theorem
\[
 \sum_{n\le x}b_F(n)\log n=m_Fx+o(x)
\]
is equivalent to nonvanishing on $\Real s=1$. The construction can place a zero at $1$ itself.

\begin{theorem}\label{thm:one}
There is a primitive entire $F\in\Sel$ with a simple zero at $1$ and no other zeros in $\Real s\ge1$, for which
\[
 \sum_{n\le x}b_F(n)\log n=-x+o(x).
\]
\end{theorem}

\begin{proof}[Proof of \Cref{thm:one}]
\Cref{j8:thm:additional} with $k=0$, $\eta=N_\cA=R_0=1$, $e=d$ and $\cA=\{0\}$ gives the required zero. Since $F\zeta\in\Sel$ is regular and nonzero on $\Real s=1$, we have $\sum_{n\le x}b_{F\zeta}(n)\log n=o(x)$, while $\zeta$ alone contributes $x+o(x)$.
\end{proof}

\subsection{Local factors with a prescribed trace}\label{j8:sec:initial}

We now prove \Cref{j8:thm:additional}. All constants may depend on $\eta$, $k$, $N_\cA$, $R_0$, $\ell$ and, once it is fixed, on $d$, but not on $\cA$ or $Q$. We put \(A_0=k+N_\cA\), so that \(|T_p|\le A_0\).

At $p\ne\ell$ we need to vary the trace from $t=T_p$ to $t+b$ with $b=c_p$, keeping determinant one and, in the positive case, all power sums positive. The block
\[
 B_\theta=\op{diag}(1,1,\ee^{i\theta},\ee^{-i\theta}),\qquad
 \det(I-B_\theta X)=(1-X)^2(1-(v-2)X+X^2)
\]
has trace $v=2+2\cos\theta$ ranging over $[0,4]$ and nonnegative power sums $2+2\cos(j\theta)$. They are all positive if $\theta/\pi$ is irrational.

When $k\ge1$ and all $T_p\ge Q^{-\delta}/4$, put $\xi=\min(t,1/4)$. We take one such irrational block with trace $0<v_0<\xi/2$ and $R=\lceil(A_0+1)/4\rceil$ blocks of trace $(t+b-v_0)/R$. These traces belong to $[0,4]$ for $|b|\le\xi/4$, which includes \eqref{j8:eq:trace} since changes occur only for $p\ge Q^{0.35}$. Otherwise we use $J'=\lceil A_0\rceil+1$ conjugate pairs with common cosine $(t+b)/(2J')$ for $|b|\le1/2$. In either case complete sets of cube and fifth roots of unity fill the remaining dimensions, since every integer at least eight is a sum of threes and fives. These sets have determinant one, trace zero and nonnegative power sums. At $\ell$ we use $(1-\ell^{-s})^{-e}$. Thus in the positive case $\log F$ has positive coefficients at all prime powers, and exponentiation gives $a_F(n)>0$.

The resulting diagonal matrix $U(b)\in\SU(d)$ has trace $t+b$. The coefficients of $\det(I-U(b)X)$ are polynomials in $b$ with uniformly bounded coefficients. By \eqref{eq:coefdiff},
\begin{equation}\label{j8:eq:ratio}
 \begin{aligned}
 C_p(b,X)&=\frac{\det(I-U(0)X)}{\det(I-U(b)X)}
          =1+bX+\sum_{j\ge2}c_{p,j}(b)X^j,\\
 |c_{p,j}(b)-c_{p,j}(b')|&\ll_d (1+j)^{2d}|b-b'|,\qquad c_{p,j}(0)=0 .
 \end{aligned}
\end{equation}

\subsection{Dirichlet inversion in the presence of poles}\label{j8:sec:intervals}

With $b=0$ at every prime, let $A(s)$ denote the initial Euler product, $B(s)=1/A(s)$, and denote their Dirichlet coefficients by $a_A(n),a_B(n)$. The traces in \eqref{j8:eq:Tp} give
\begin{equation}\label{j8:eq:factor}
 A(s)=\frac{\zeta(s)^k}{\prod_{z\in\cA}\zeta(s+z)}\,D(s).
\end{equation}
The linear coefficient of $D$ at every $p\ne\ell$ vanishes. Thus $D^{\pm1}$ converge absolutely and are uniformly bounded on $\Real s\ge1/2+\eps$. The coefficients of $A,B,D^{\pm1}$ are bounded by the divisor function $\tau_{d+k+N_\cA}$, since $|p^{-z}|\le1$.

For $C=A,B$ subtract the poles with $\Real\rho>4/5$ from the coefficient measure by putting
\[
 \varrho_C(x)=\sum_\rho\Res_{s=\rho} C(s)x^{s-1},\qquad
 C^\circ=\sum_{n\ge1}a_C(n)\delta_n-\varrho_C(x)\dd x ,
\]
where $\delta_n$ denotes unit mass at $n$. By \eqref{j8:eq:factor} and the Riemann hypothesis for $\zeta$~\cite{Alp}, $\varrho_A$ is a polynomial in $\log x$ of degree $k-1$ (zero if $k=0$), and
\[
 \varrho_B(x)=\sum_{z\in\cA}
 \frac{\prod_{z'\ne z}\zeta(1-z+z')}{\zeta(1-z)^k D(1-z)}x^{-z}.
\]
The factor $\zeta(1-z)^k$ is omitted for $k=0$. The coefficients are uniformly bounded. Indeed the separation in \eqref{j8:eq:Aset} keeps the numerator away from the pole of $\zeta$, and $1/\zeta$ is holomorphic near the compact set of arguments in the denominator, including at $1$. The same bound for $\varrho_A$ follows by expanding $(s-1)^kA(s)$ near $1$.

\begin{lemma}\label{j8:lem:signed}
For \(C\in\{A,B\}\), \(X\ge1\) and every interval \(I\subset(0,X]\), \(|C^\circ(I)|\ll X^{0.8}\), uniformly in \(\cA\).
\end{lemma}

\begin{proof}
By the Riemann hypothesis~\cite{Alp} and the argument of~\cite[\S14.2]{Tit}, \(\zeta(s)^{\pm1}\ll_\eps|t|^\eps\) on \(\Real s\ge3/4\), \(|t|\ge1\). Since \(\Real z\ge0\) for \(z\in\cA\), the series \(A(s)\) and \(B(s)\) are \(O_\eps(|t|^{\eps})\) on \(\Real s\ge3/4\), \(|t|\ge2R_0+2\), and bounded on the rest of \(3/4\le\Real s\le2\) away from their poles. We apply the truncated Perron formula at half-integers \(X\), with height \(X^2\) and line \(\Real s=1+1/\log X\), and move the line to \(\Real s=3/4\). By the divisor bounds the truncation error is \(O(X^{2\eps})\). The vertical side contributes \(O(X^{3/4+2\eps})\), and the horizontal sides less. The residues are \(\sum_\rho\Res_{s=\rho}C(s)X^s/s=\int_0^X\varrho_C(x)\dd x\), since \(\int_0^Xx^{\rho-1}(\log x)^j\dd x\) is the corresponding derivative of \(X^\rho/\rho\) for \(\Real\rho>0\). Hence \(C^\circ((0,X])\ll X^{0.8}\), also at all real \(X\ge1\), and subtraction proves the lemma.
\end{proof}

For a function \(f\) on \((0,\infty)\) and \(C\in\{A,B\}\) we put
\[
 S_Cf(x)=\int_{(0,\infty)}f(mx)\dd C^\circ(m),\qquad \widetilde f(s)=\int_0^\infty f(x)x^{s-1}\dd x .
\]

\begin{lemma}\label{j8:lem:inverse}
Let \(f\) be smooth on \((0,\infty)\). Suppose that for some \(C_f\ge0\) and each \(j=0,1,2\), \((x\partial_x)^jf(x)\) is \(O_f(\mathsf L(1/x)^{C_f})\) for \(0<x\le1\) and \(O_f(x^{-2})\) for \(x\ge1\). Then \(S_Af\) and \(x\partial_xS_Af\) are \(O_f(x^{-4/5})\) for \(0<x\le1\) and \(O_{f,\eps}(x^{-1+\eps})\) for \(x\ge1\). For \(4/5<\Real s<1-\delta\),
\begin{equation}\label{j8:eq:multiplier}
 \widetilde{S_Af}(s)=A(s)\widetilde f(s),
\end{equation}
and
\begin{equation}\label{j8:eq:SBSA}
 S_BS_Af=f .
\end{equation}
\end{lemma}

\begin{proof}
Let \(U_C(m)=C^\circ((0,m])\). Then \(U_C(m)\ll m^{0.8}\) for \(m\ge1\) by \Cref{j8:lem:signed}, \(U_A(m)\ll m\mathsf L(1/m)^k\) and \(U_B(m)\ll m^{1-\delta/2}\) for \(m\le1\). Integration by parts gives
\[
 S_Cf(x)=-\int_0^\infty U_C(m)\,(x\partial_xf)(mx)\frac{\dd m}m ,
\]
the boundary terms vanishing by these bounds. Splitting at \(m=1\) and \(m=1/x\) gives the two bounds for \(S_Af\), and the same argument with \(x\partial_xf\) in place of \(f\) gives those for \(x\partial_xS_Af\). For \(4/5<\sigma=\Real s<1-\delta\) we have \(\int_0^\infty|U_C(m)|m^{-\sigma-1}\dd m<\infty\), so Fubini's theorem and \(\widetilde{x\partial_xf}(s)=-s\widetilde f(s)\) give \(\widetilde{S_Cf}(s)=\mathcal C(s)\widetilde f(s)\) with \(\mathcal C(s)=s\int_0^\infty U_C(m)m^{-s-1}\dd m\). For a pole at one this is the Mellin transform with the polar contribution removed~\cite[Lemma~3.1 and (3.1)--(3.5)]{DFMR}. To include the shifted poles of \(B\), write
\[
 P_C(s)=s\sum_\rho\Res_{z=\rho}\frac{C(z)}{z(s-z)} .
\]
Integrating the residue terms in \(U_C\) gives
\[
 \begin{aligned}
 s\int_1^\infty U_C(m)m^{-s-1}\dd m&=C(s)-P_C(s) &&(\Real s>1),\\
 s\int_0^1 U_C(m)m^{-s-1}\dd m&=P_C(s) &&(\Real s<1-\delta).
 \end{aligned}
\]
The first integral is holomorphic for \(\Real s>4/5\) by \Cref{j8:lem:signed}. Thus \(\mathcal C(s)=C(s)\) in the common strip, proving \eqref{j8:eq:multiplier}.

For $g=S_Af$ the bounds already proved, with $\eps<1-\sigma$, give $g,x\partial_xg\in L^1(x^{\sigma-1}\dd x)$ and $U_B(m)g(mx)\to0$ at both ends. The same integration by parts therefore defines $S_Bg$ as a continuous improper integral with transform $B(s)A(s)\widetilde f(s)=\widetilde f(s)$. Mellin uniqueness gives \eqref{j8:eq:SBSA}.
\end{proof}

\section{The construction with positive coefficients}\label{j8:sec:recovery}

We apply the interpolation and fixed point arguments of \Cref{sec:reflection,sec:manyfixed} with $S_A$ in place of $S$, completion factor $Q^sG(s)$ with $G(s)=\GR(s)^d$, and root number one. All coordinates are real. In this section we replace the parameters of \Cref{sec:construction} by
\begin{equation}\label{j8:eq:params}
 \varpi=0.002,\qquad \tau=\frac\eta{4d},\qquad\theta=\frac\tau8,\qquad J=40,\qquad L=Q^{0.35},
\end{equation}
and take \(d\) so large that \(d(1/2-\varpi)>41\). Thus \(\tau<\varpi\), \(\theta<3\tau/16\) and \(\theta=31.25\delta\). Here $\Primes=\{p:p\ge L\}$, so $\ell\notin\Primes$ for large $Q$.

\subsection{Test functions, the kernel and the main term}

On the real subspace of the test functions in \Cref{sec:reflection} we use the kernel $K$ for $G$. The scale factor $Q^s$ changes the transform to
\[
 Rf(x)=\frac1Q\int_0^\infty K(xy/Q^2)f(y)\dd y .
\]
Since \(|G(\varpi+it)/G(1-\varpi+it)|\asymp(1+|t|)^{-d(1/2-\varpi)}\) and \(d(1/2-\varpi)>41\), absolute integration gives
\begin{equation}\label{j8:eq:Rbound}
 |(x\partial_x)^jRf(x)|\ll Q^{-1+2\varpi}x^{-\varpi}\norm f\qquad(0\le j\le40).
\end{equation}
Let \(\Phi\) be the inverse Mellin transform of \(G\) and \(\Psi_y(x)=\Phi(xy/Q)\) for \(y>0\). Both \(\Psi_y\) and smooth functions of compact support satisfy the hypotheses of \Cref{j8:lem:inverse}. As in \Cref{sec:reflection}, \(R\Psi_y=y^{-1}\Psi_{1/y}\), so \(f=\Psi_y-y^{-1}\Psi_{1/y}\) satisfies \(Rf=-f\).

We apply \Cref{lem:mainterm} to \(G\), with \(h=d/2\), \(\mathcal B=1\) and \(\tau\) from \eqref{j8:eq:params}, so that \(\nu=1/2+\eta/8\), and put
\begin{equation}\label{j8:eq:V}
 V(x)=Q^{-\tau}\mathcal W(x/Q),\qquad \Vcal(f)=\int_0^\infty V(x)f(x)\dd x .
\end{equation}
Then \(|V(x)|\ll x^{-\tau}\), \(\Vcal\) vanishes on \(\Psi_y-y^{-1}\Psi_{1/y}\), and the function \(\Theta_V(y)=\int_0^\infty V(x)\Phi(xy/Q)\dd x\) satisfies
\begin{equation}\label{j8:eq:ThetaV}
 \int_0^\infty\Theta_V(y)y^s\frac{\dd y}y=Q^{1-\tau}\mathcal H(s)=Q^sG(s)\cdot Q^{1-\tau-s}M(s)\qquad(0<\Real s<1),
\end{equation}
with \(\mathcal H\) and \(M\) as in \eqref{eq:mainterm}.

\subsection{Interpolation and recovery}

Here $\mathfrak a=A^\circ$, $\mathfrak b=B^\circ$ in \eqref{eq:twsample}, so $S=S_A$, $S_{\mathfrak b}=S_B$ and $z=z(S_Af)$ throughout this section. We partition $[L,\infty)$ into consecutive intervals $I=[X,X+H)$ with $H=X^{0.88}$. By \Cref{lem:shortprimes}(i) each of the $J=40$ middle thirds has $\gg H/\log X$ primes. Thus \eqref{eq:Dinfty}--\eqref{eq:duality} apply with real coordinates. In \eqref{eq:recoveryE} we use
\[
 M_0=Q^{1/4}\max(X,X^{-1})^{1/2},\qquad B_M=M^{0.9},
\]
taking $X=x$ for $x<L$. This time we need $Ef$ even on $(0,L)$ because $B^\circ$ has a continuous part there. For $f$ as in \Cref{j8:lem:inverse} with $Rf=-f$, we have $\Delta S_Af=Ef$ on $(0,\infty)$.

\begin{proposition}\label{j8:prop:K}
For the measures $A^\circ,B^\circ$ the conclusions of \Cref{prop:twrecover} hold. In particular $f=\mathcal Kz(S_Af)$ whenever $f$ satisfies the hypotheses of \Cref{j8:lem:inverse} and $Rf=-f$.
\end{proposition}

\begin{proof}
We take $\delta_\circ=\delta$, $\eps_1=\tau/100$. The variation hypothesis follows from the divisor bound and the estimates for $\varrho_B$. By \eqref{j8:eq:Rbound}, the $Rf$ integral in \eqref{eq:recoveryU} is $O(Q^{-1+2\varpi}L^{1-\varpi-\sigma}\norm f)$. We prove
\begin{equation}\label{j8:eq:E}
 |Ef(1)|+\int_0^L|Ef(x)|x^{-\delta}\dd x\ll Q^{-0.02}\norm f,\qquad
 |Ef(x)|\ll Q^{-0.02}x^{-1.04}\norm f\quad(x\ge L).
\end{equation}
For $\norm f=1$ the blocks $M\le M_0$ in \eqref{eq:recoveryE} contribute
\[
 \ll Q^{-1+2\varpi}x^{-\varpi}M_0^{1-\varpi+\eps}
 \begin{cases}
 1&x<L,\\
 X^{-4.8}&x\ge L.
 \end{cases}
\]
Indeed $\int_{(0,2M_0]}m^{-\varpi}\dd|A^\circ|(m)\ll M_0^{1-\varpi+\eps}$, and above $L$ subtraction of the Taylor polynomial of degree $39$ in \eqref{j8:eq:Rbound} gains $(H/X)^{40}$ by \eqref{eq:ls} and \eqref{eq:Dinfty}. Below $L$ integration costs at most $O(Q^{-3/4+2\varpi}L^{3/2})$ for $\eps<\varpi$, since the power of $x$ at zero is greater than $-0.51$ before weighting.

For $M>M_0$ the kernel of the term with $f(t)$ is
\[
 (xB_M)^{-1}\int_{I_M}\kappa((t/x-m)/B_M)\dd A^\circ(m)
 \ll x^{-1}M^{-0.1}
\]
by partial summation and \Cref{j8:lem:signed}. It is supported on $t\asymp Mx$. For the terms involving $Rf$ in \eqref{eq:recoveryE}, the moments of $\kappa$ cancel the Taylor polynomial of $Rf((m+B_Mv)x)-Rf(mx)$ through degree $39$ in $v$. By \eqref{j8:eq:Rbound} this gives a factor $(B_M/M)^{40}=M^{-4}$. Thus these blocks together contribute
\[
 \ll x^{-1+\varpi}M_0^{-0.098}+Q^{-1+2\varpi}x^{-\varpi}M_0^{-3}.
\]
The first term is $Q^{-0.0245}x^{-1+\varpi}\min(x,x^{-1})^{0.049}$. These bounds prove \eqref{j8:eq:E}, hence \eqref{eq:recoveryU}.

Finally, for $L\le x\le X^{1/4}$, partial summation of the polynomial $(\Dcal e)(mx)$ against $B^\circ$ gives $|\mathcal Je(x)|\ll H^{-1}\log X\,(X/x)^{0.8}$ by \Cref{j8:lem:signed}. Its integral is $O(X^{-0.03}\log X)$, proving \eqref{eq:recoveryJ}. The inversion and decay conditions are precisely \Cref{j8:lem:inverse}.
\end{proof}

\subsection{The functional equation and the zeros near one}\label{j8:sec:solution}

At $p\ge L$ the quotient in \eqref{eq:rub} is now $C_p(c_p,T)$ of \eqref{j8:eq:ratio}. Its coefficient bounds give the same majorant \eqref{eq:maj} for $r_{\mathbf u}$ and its difference quotients. Since $H=X^{0.88}$ and $\theta<1/2000$ for large $d$, \eqref{eq:twshort} applies. By \Cref{j8:prop:K} and \eqref{j8:eq:E} all the hypotheses of \Cref{prop:twfixed} hold. At its real fixed point the product \eqref{j8:eq:local} is $F(s)=A(s)\sum_nB_{\mathbf u}(n)n^{-s}$ with coefficients $a=a_A*B_{\mathbf u}$.

The quotient series converges absolutely near $1$, so
\[
 \varrho_F(x)=\Res_{s=1}F(s)x^{s-1}
   =\sum_n\frac{B_{\mathbf u}(n)}n\varrho_A(x/n).
\]
Thus for real $f$ as in \Cref{j8:lem:inverse} the left side of \eqref{eq:twmaster} is
\begin{equation}\label{j8:eq:master}
 \sum_n B_{\mathbf u}(n)S_Af(n)=\int f\dd a^\circ,\qquad
 a^\circ=\sum_n a(n)\delta_n-\varrho_F(x)\dd x .
\end{equation}
Let \(\Theta_F(y)=\sum_na(n)\Phi(ny/Q)\) and \(\Pi(y)=\int_0^\infty\varrho_F(x)\Phi(xy/Q)\dd x=\Res_{s=1}Q^sG(s)F(s)y^{-s}\). For \(f=\Psi_y-y^{-1}\Psi_{1/y}\) we have \(Rf=-f\), hence \(\mathcal Kz=f\) by \Cref{j8:prop:K} and \(S_Af-\Dcal z=Ef\) on \(\{1\}\cup[L,\infty)\), and \eqref{eq:twmaster} and \eqref{j8:eq:master} give \(\int f\dd a^\circ=\Vcal(f)=0\). Thus
\begin{equation}\label{j8:eq:thetasym}
 \Theta_F(y)-\Pi(y)=y^{-1}\big(\Theta_F(1/y)-\Pi(1/y)\big).
\end{equation}
Write \(P_1(s)\) for the principal part of \(\Lambda(s)=Q^sG(s)F(s)\) at \(1\). Then \(\Pi(y)\) is \(y^{-1}\) times a polynomial of degree at most \(k-1\) in \(\log y\), zero if \(k=0\). The Mellin formula for \eqref{j8:eq:thetasym}, with the polar terms included~\cite[(6) and (9)]{Dok}, gives
\begin{equation}\label{j8:eq:split}
 \begin{aligned}
 \Lambda(s)&=\int_1^\infty\big(y^s+y^{1-s}\big)\Theta_F(y)\frac{\dd y}y+P_1(s)+P_1(1-s)\\
           &=\int_0^\infty y^s\big(\Theta_F(y)-\Pi(y)\big)\frac{\dd y}y
                  \qquad(0<\Real s<1).
 \end{aligned}
\end{equation}
The first line gives \eqref{j8:eq:nearfe} by symmetry. The bound \(\Theta_F(y)\ll_Q\exp(-c_Qy^{2/d})\) for \(y\ge1\) gives an entire integral of order at most one. At zero the pole of \(G\) has order \(d>k\). Together with \(|a(n)|\le\tau_d(n)\) and \(|b_F(p^j)|\le d/j\), this proves \(F\in\Sel\). Both \(F\) and \(\Lambda\) are entire if \(k=0\).

On \(\Real s>1\) we have \(F(s)=A(s)\prod_{p\ge L}C_p(c_p,p^{-s})\). Since \(|c_p|\le p^{-\theta}(\log p)^{-3}\), the linear terms converge absolutely for \(\Real s>1-\theta\), and by \eqref{j8:eq:ratio} the terms of degree at least two converge absolutely for \(\Real s>1/2\). Hence $F/A$ is holomorphic and zero-free on $\Real s>1-\theta$. In the smaller half-plane $\Real s>1-\delta$, \eqref{j8:eq:factor}, boundedness of $D^{\pm1}$ and the Riemann hypothesis for $\zeta$~\cite{Alp} show that the zeros of $A$ are exactly the simple zeros $s_z$. Its only possible pole is at $1$, of order $k$ when $k\ge1$. For $k=0$ it is holomorphic there, with a simple zero if $0\in\cA$. The same statements hold for $F$. Since \(\theta=31.25\delta\) and \(c_p=0\) for \(p<L=Q^{0.35}\), the bound for \(c_p\) gives \eqref{j8:eq:trace} for large \(Q\).

\subsection{A zero-free strip}

The density $V$ of \eqref{j8:eq:V} gives the main term $Q^{1-\tau-s}M(s)$ in $F$. To compare the two functions near $\Real s=1$ we first bound the error in integrating smooth test functions against $a^\circ-V(x)\dd x$.

\begin{lemma}\label{j8:lem:weak}
Let \(Z\ge L\), and let \(f\) be smooth, supported in \([Z,4Z]\), with \(|f|+|xf'|\le N\). Then
\[
 \Big|\int f\dd a^\circ-\Vcal(f)\Big|\ll N\big(Z^{1-\varpi}+Z^{0.8}L^{0.2}\big).
\]
\end{lemma}

\begin{proof}
Integration by parts as in \Cref{j8:lem:inverse} gives \(|S_Af(y)|\ll N(Z/y)^{0.8}\) for \(y\le Z\), and \(|S_Af(y)|\ll N(Z/y)\mathsf L(y/Z)^k\) for \(y>Z\). Also
\[
 y\partial_yS_Af(y)=\int(x\partial_xf)(my)\dd A^\circ(m),
\]
so \(|y\partial_yS_Af(y)|\ll N|A^\circ|([Z/y,4Z/y])\), and this is \(\ll_\eps N((Z/y)^{1+\eps}+(Z/y)^{1-\eps})\). Since \(\Dcal\) reproduces constants, for \(y\ge L\) we have \(|(S_Af-\Dcal z)(y)|\ll(H/X)\sup_I|y\partial_yS_Af|\), with \(H/X=X^{-0.12}\), and also \(\ll\sup_I|S_Af|\). We use the first bound for \(y\ge\sqrt Z\) and the second for \(L\le y<\sqrt Z\). With \(|r_{\mathbf u}(n)|\ll n^\eps\), \(r_{\mathbf u}(n)=0\) for \(1<n<L\) and \(|S_Af(1)|\ll NZ^{0.8}\), this gives
\[
 \sum_n|r_{\mathbf u}(n)(\Delta S_Af)(n)|\ll NZ^{0.95},\qquad
 \int_L^\infty|\Delta S_Af(y)|y^\eps\dd y\ll NZ^{0.95}.
\]
On $[L,\infty)$, \eqref{j8:eq:SBSA} gives $f-\mathcal Jz=S_B(\Delta S_Af)$, and below $L$ both $f$ and $\mathcal Jz$ vanish. By \eqref{eq:SBnorm} the range $y<L$ contributes $O(NZ^{0.8}L^{0.2})$ to each norm of this difference, and the rest contributes $O(NZ^{0.95})$. The result follows from \eqref{eq:testloss}, \eqref{j8:eq:master} and $\norm f\ll NZ^{1-\varpi}$.
\end{proof}

Let \(b_0=\varpi/2\), \(\sigma_0=1-b_0\), and
\[
 \mathcal R(s)=F(s)-Q^{1-\tau-s}M(s),\qquad T=2+|\Imag s| .
\]

\begin{lemma}\label{j8:lem:R0}
On \(\Real s=\sigma_0\) we have \(\mathcal R(s)\ll_\eps TL^{b_0+\eps}\).
\end{lemma}

\begin{proof}
Write $\dd\mu=\dd a^\circ-V(x)\dd x$ and use a smooth dyadic partition of unity $\sum_Z\phi(x/Z)=1$ with $\phi$ supported in $[1,4]$. By \Cref{j8:lem:weak} applied to the real and imaginary parts, at $\sigma=\sigma_0$,
\[
 \left|\int\phi(x/Z)x^{-s}\dd\mu(x)\right|
 \ll T\big(Z^{-b_0}+L^{0.2}Z^{b_0-0.2}\big)\qquad(Z\ge L).
\]
For $Z<L$ we have $|\mu|([Z,4Z])\ll_\eps Z^{1+\eps}+Z\mathsf L(1/Z)^k$. Indeed $|a(n)|\le\tau_d(n)$, $V$ is bounded there and $|\varrho_F(x)|\ll(1+|\log x|)^k$ by the residue formula and $\sum_n|B_{\mathbf u}(n)|n^{-1+\theta/2}\ll1$. The two ranges therefore contribute $O(TL^{b_0})$ and $O_\eps(L^{b_0+\eps})$, respectively.

To identify the sum with $\mathcal R(s)$, apply \eqref{j8:eq:split} and \eqref{j8:eq:ThetaV} to write $Q^sG(s)\mathcal R(s)$ as the Mellin transform of $\int\Phi(xy/Q)\dd\mu(x)$. We may integrate the blocks separately. For $Z\ge L$ the function $\phi(x/Z)\Phi(xy/Q)$ satisfies the hypotheses of \Cref{j8:lem:weak} with
\[
 N(y)\ll\sup_{Z\le x\le4Z}\big(|\Phi(xy/Q)|+|(xy/Q)\Phi'(xy/Q)|\big),\qquad
 \int_0^\infty N(y)y^{\sigma_0}\frac{\dd y}y\ll(Q/Z)^{\sigma_0}.
\]
Thus the absolute integrals of the blocks satisfy the same summable estimates up to a factor $O(Q^{\sigma_0})$, using total variation below $L$. The Mellin transform of $\Phi$ now gives the desired identity.
\end{proof}

\begin{proof}[Completion of the proof of \Cref{j8:thm:additional}]
Put $b=(1+\eta)/d$, $\sigma_1=1-b$ and $\lambda=(b+\delta)/(b_0+\delta)$. For large $d$ we have $\sigma_1>\sigma_0$ and $\lambda<\eta/8$. On $\Real s=1+\delta$ both terms of $\mathcal R$ are bounded. Applying the three lines theorem to $((s-1)/(s+1))^k\ee^{(s-it)^2}\mathcal R(s)$ between $\sigma_0$ and $1+\delta$, with \Cref{j8:lem:R0} and $\eps\le\delta$, gives
\[
 |\mathcal R(\sigma_1+it)|\ll (TL^{b_0+\eps})^\lambda\le T^\lambda L^{b+\delta}.
\]
Since $\mathcal B=1$ in \eqref{eq:mainterm} and $G$ has no poles in $b\le\Real s\le1-b$, the quotient $D_1(s)=\mathcal R(s)/(Q^{1-\tau-s}M(s))$ is holomorphic there. Equations \eqref{j8:eq:nearfe} and \eqref{j8:eq:ThetaV} give $D_1(1-s)=D_1(s)$. Hence \eqref{eq:Msize} gives on both boundaries
\[
 |D_1(s)|\ll L^{b+\delta}Q^{\tau-b}T^{\lambda-3\eta/8}
             \ll Q^{-0.65/d}T^{-\eta/4},
\]
since $L=Q^{0.35}$ and $0.35(b+\delta)+\tau-b<-0.65/d$. The Phragm\'en--Lindel\"of principle applied to $(s+2)^{\eta/4}D_1(s)$ gives this bound throughout the strip. For large $Q$ it is less than one, proving \eqref{j8:eq:middle}. On the critical line it yields
\[
 |F(1/2+it)|\sim |Q^{1/2-\tau-it}M(1/2+it)|
              \asymp_F |t|^{d/4-1/2-\eta/8}.
\]
The resulting first moment has exponent $d/4+1/2-\eta/8>(d+1)/4$, excluding a factorization by \eqref{eq:productmean}. Positivity in the stated range follows from \Cref{j8:sec:initial}.
\end{proof}

\section{A restriction on the diagonal sum}\label{sec:fejer}

The diagonal sums in \Cref{thm:large} grow faster than $\log\log x$. The axioms alone then force zeros of arbitrarily large positive ordinate in $1/2<\Real s<1$.

\begin{theorem}\label{thm:rhdiag}
If $F\in\Sel$ has no zeros in $1/2<\Real s<1$ above some height, then $\pair{F}{F}\ll_F\log\log x$.
\end{theorem}

\begin{proof}[Proof of \Cref{thm:rhdiag}]
We shall bound the contribution of $L<\log p\le2L$ to $\pair FF$ by a constant independent of $L$. The Fej\'er means of the Taylor series of $-F'/F$ about $2+it$, evaluated at $1/2+it$, have a one-sided bound from the zeros. On the prime side the same means give a Dirichlet polynomial whose positive part detects the sum of the squares of its coefficients.

For $L$ large let $m=\lceil12L\rceil$, $T=\ee^{200m}$, $h=3/2$ and $c=2+it$, with $T\le t\le2T$. We consider
\[
 Z_m(t)=\sum_{k=0}^{m-1}\Big(1-\frac{k+1}{m+1}\Big)
 \frac{(-h)^k}{k!}\Big(-\frac{F'}F\Big)^{(k)}(c).
\]
We omit the intervals of length $3$ at both ends of $[T,2T]$ and the points within distance $3$ of the ordinate of a zero on $\Real s=1$. The omitted set $E$ has measure $o(T)$ by \Cref{thm:densityupper} at $\sigma=1$. For $t\notin E$, all zeros $\rho$ with $|\rho-c|\le5/2$ have $\Real\rho\le1/2$ by hypothesis and the Euler product. There are $O_F(\log T)$ of them by \eqref{eq:rvm}. Writing
\[
 F(s)=F(c)G_c(s)\prod_{|\rho-c|\le5/2}\frac{s-\rho}{c-\rho},
\]
we have $\log|G_c|\ll_F\log T$ on $|s-c|=6$ by polynomial growth in vertical strips, since $1/F(c)\ll_F1$ and $|(c-\rho)/(s-\rho)|\le5/7$ there. The maximum principle, the Borel--Carath\'eodory inequality for $\log G_c$ with $\log G_c(c)=0$, and Cauchy's estimates give $G_c'/G_c\ll_F\log T$ on $|s-c|\le2$. Its contribution is $O_F(\log T)$ since $h<2$.

Each removed zero contributes $-h^{-1}\sum_{j=1}^m(1-j/(m+1))w^j$ with $w=h/(c-\rho)$ and $|w|\le1$. Its real part is at most $1/(2h)$ by the minimum principle and the identity
\[
 1+2\Real\sum_{j=1}^m\Big(1-\frac{j}{m+1}\Big)w^j
 =\frac{|1+w+\cdots+w^m|^2}{m+1}\qquad(|w|=1).
\]
Thus $\Real Z_m(t)\le C_F\log T$ off $E$.

On expanding the logarithmic derivative we obtain
\[
 Z_m(t)=\sum_n b_F(n)(\log n)n^{-2-it}K_m(h\log n),\qquad
 K_m(z)=\sum_{k=0}^{m-1}\Big(1-\frac{k+1}{m+1}\Big)\frac{z^k}{k!}.
\]
For $z\ge0$ the omitted terms in the infinite series are nonpositive, whence
\[
 \ee^z\Big(1-\frac{z+1}{m+1}\Big)\le K_m(z)\le\min(\ee^z,8^m\ee^{z/8}).
\]
With $N=\lceil\ee^{32m}\rceil$ the tail is $\ll_F8^m\sum_{n>N}(\log n)n^{-21/16}\ll1$, since $b_F(n)\ll_F n^{c_0}$ with $c_0<1/2$. Write the sum up to $N$ as $P(t)+J(t)$, where $P(t)=\sum_{p\le N}c_pp^{-it}$ is the prime part. The lower bound for $K_m$ gives
\[
 V:=\sum_{p\le N}|c_p|^2\ \ge\ \frac{L^2}4\sum_{L<\log p\le2L}\frac{|a_F(p)|^2}{p}.
\]
For Dirichlet polynomials we use the mean value theorem of Montgomery and Vaughan~\cite{MV74}. For $t_0\in\R$ and $U>0$,
\begin{equation}\label{eq:mvt}
 \int_{t_0}^{t_0+U}\Big|\sum_{n\le N}c_nn^{-it}\Big|^2\dd t=\sum_{n\le N}|c_n|^2(U+O(n)).
\end{equation}

Writing $\mathbb E$ for the average over $[T,2T]$, we have by \eqref{eq:mvt}
\[
 \mathbb E|J|^2\ll\sum_{p,\,j\ge2}\frac{|b_F(p^j)|^2j^2\log^2p}{p^j}\ll_F1.
\]
Indeed, the bound with $c_0$ suffices for large $j$, and for each fixed $j$ the Ramanujan bound gives $b_F(p^j)\ll_{F,j,\eps}p^\eps$ by expansion of the local logarithm.

Termwise integration and $\sum_{p\le N}|c_p|\le\sqrt{NV}$ give $|\mathbb E P|\ll\sqrt{NV}/T$ and $|\mathbb E P^2|\ll NV/T$. Hence for $X=\Real P$ we have $|\mathbb E X|=o(\sqrt V)$ and $\mathbb E X^2=(1/2+o(1))V$ by \eqref{eq:mvt}. Since $N^2\le T/\log T$, the fourth moment bound of Soundararajan~\cite[Lemma~3]{Sou09} with $a(p)=\sqrt p\,c_p$ gives $\mathbb E X^4\le\mathbb E|P|^4\ll V^2$.

For $V>0$, H\"older's inequality gives $\mathbb E|X|\ge(\mathbb E X^2)^{3/2}/(\mathbb E X^4)^{1/2}$, hence $\mathbb E X_+\gg\sqrt V$. The contribution of $E$ is $o(\sqrt V)$ by Cauchy--Schwarz. Elsewhere $X_+\ll_F\log T+|J|$, so $\sqrt V\ll_F\log T\ll L$. Summation over dyadic $L$ up to $\log x$ gives the result.
\end{proof}

\section{A construction by reflection}\label{sec:rh}

A sum $B_\chi(z)+\omega_\chi B_{\bar\chi}(-z)$, with $z=s-1/2$, satisfies the required reflection law. If $|B_\chi|$ increases strictly along horizontal lines and $B_{\bar\chi}(\bar z)=\overline{B_\chi(z)}$, the summands have equal modulus only on the critical line. The difficulty is to realize this sum, up to a nonvanishing symmetric factor, by Euler products with the same prime coefficients before twisting. The pole of a character sum supplies exactly the Cauchy integral needed to continue these products across the line.

\subsection{The Euler product and its zeros}

Fix $0<\theta_0<1/4$ and $0<r_0\le1/8$. Let $\Xs\subset\Ch$ be closed under conjugation and contain $\chi_0$. The data are functions $\mathcal G_\chi$, numbers $\omega_\chi$, continuous $\ell_\chi\colon\R\to[1,\infty)$ and measurable $E_\chi\colon\R\to(0,1/2]$ for $\chi\in\Xs$, with $\ell_{\bar\chi}=\ell_\chi$ and $E_{\bar\chi}=E_\chi$, satisfying the following conditions.
\begin{enumerate}[label=(G\arabic*),leftmargin=3.2em]
\item\label{G1} $\mathcal G_\chi$ is holomorphic and zero-free near $\Real s\ge1/2-\theta_0$, $\mathcal G_{\bar\chi}(s)=\overline{\mathcal G_\chi(\bar s)}$, $|\omega_\chi|=1$ and $\omega_{\bar\chi}=\overline{\omega_\chi}$.
\item\label{G2} $\ell_\chi$ is even and $\ell_\chi(t)\ge\log(q_\chi(2+|t|))$.
\item\label{G3} $\Real(\mathcal G_\chi'/\mathcal G_\chi)(1/2+x+it)\ge(1/2+r_0)\ell_\chi(t)$ for $|x|\le\theta_0$.
\item\label{G4} $e^{2\theta_0r_0\ell_\chi(t)}|\mathcal G_\chi(1/2-\theta_0+it)|\le E_\chi(t)|\mathcal G_\chi(1/2+\theta_0+it)|$.
\end{enumerate}
Their size is measured by
\[
 \ell_0=\inf_{\chi\in\Xs}\inf_{t\in\R}\ell_\chi(t),\qquad
 \eta=\sum_{\chi\in\Xs}\int_\R E_\chi(t)\ell_\chi(t)^2\dd t .
\]
At a prime $p$ the local factor is $\mathcal L_p(t;X)=\exp(\sum_{k\ge1}s_k(t)X^k/k)$ for $|t|\le t_*$, where $0<t_*\le1$. The functions $s_k$ may depend on $p$, which we suppress in the notation. They are real for real $t$, $s_k(t)=t^k$ for $k\le3$, and uniformly in $p$, for some $C_{\mathcal L}\ge1$,
\begin{equation}\label{eq:rh-local}
 |s_k(t)|\le C_{\mathcal L},\qquad |s_k(t)-s_k(t')|\le C_{\mathcal L}\,k\,|t-t'|\qquad(k\ge4).
\end{equation}

\begin{proposition}\label{prop:rh}
Suppose $\ell_0$ is sufficiently large and $\eta,\epsilon\ge0$ sufficiently small in terms of $\theta_0,r_0,t_*$ and $C_{\mathcal L}$. For every real sequence $(u_p)_p$ with $|u_p|\le\epsilon/p$ there are real $t_p$ with
\begin{equation}\label{eq:rh-small}
 |t_p-u_p|\le\frac2\pi\,\eta\,(\log p)p^{\theta_0-1/2},\qquad |t_p|\le t_*
\end{equation}
such that for each $\chi\in\Xs$ the product $F_\chi(s)=\prod_p\mathcal L_p(t_p;\chi(p)p^{-s})$ converges absolutely on $\Real s>1/2+\theta_0$ and $\Lambda_\chi=\mathcal G_\chi F_\chi$ continues to an entire function with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Lambda_\chi(s)=\omega_\chi\Lambda_{\bar\chi}(1-s)$ and $\Lambda_{\bar\chi}(s)=\overline{\Lambda_\chi(\bar s)}$.
\item $\Lambda_\chi$ has infinitely many zeros, all simple and on $\Real s=1/2$.
\item For $|\Real z|\le\theta_0/2$ we have
\[
 |\Lambda_\chi(1/2+z)|\le e^{C+r_0\ell_\chi(\Imag z)}
        \big(|\mathcal G_\chi(1/2+z)|+|\mathcal G_\chi(1/2-\bar z)|\big),
\]
where $C$ depends only on $\theta_0$. For $\Real z\ge\theta_0/2$ the bound holds with only the first summand.
\end{enumerate}
\end{proposition}

The shifts $u_p$ will let us vary the zeros in \Cref{sec:rhprimitive}. The analytic input is the following bound for the regular part of the character sum.

\begin{lemma}\label{lem:rh-kernel}
For $\chi,\nu\in\Xs$ the function defined on $\Real u>1$ by
\[
 H_{\chi\nu}(u)=\sum_p\frac{\chi(p)\bar\nu(p)\log p}{p^u}-\frac{\1_{\chi=\nu}}{u-1}
\]
extends holomorphically to $\Real u>1/2$, and $|H_{\chi\nu}(u)|+|H'_{\chi\nu}(u)|\le C_H\log(q_\chi q_\nu(2+|\Imag u|))$ for $\Real u\ge1-2\theta_0$, with $C_H$ depending only on $\theta_0$.
\end{lemma}

\begin{proof}
Let $\xi$ be the primitive character inducing $\chi\bar\nu$ and put $J(u)=(u-1)^{\1_{\chi=\nu}}L(u,\xi)$. The difference $H_{\chi\nu}+J'/J$ consists of higher prime powers and terms at primes dividing $q_\chi q_\nu$. It is holomorphic on $\Real u>1/2$, and both it and its derivative are $O_{\theta_0}(1+\log(q_\chi q_\nu))$ on $\Real u\ge1-2\theta_0$.

By the generalized Riemann hypothesis~\cite{Alp}, $J$ is zero-free on $\Real u>1/2$. For $u=\sigma+it$ with $1-2\theta_0\le\sigma\le2$, the partial fraction expansion of $J'/J$ and the unit interval zero count~\cite[\S\S12, 15--16]{Dav} give
\[
 \left|\frac{J'}J(u)\right|+
 \left|\left(\frac{J'}J\right)'(u)\right|
 \ll_{\theta_0}1+\sum_\rho\frac1{1+(t-\Imag\rho)^2}
 \ll_{\theta_0}\log(q_\xi(2+|t|)).
\]
Indeed, subtracting the expansion at $2+it$ bounds the contribution of each nontrivial zero by the displayed summand, as does differentiation of its partial fraction. The gamma terms have bounded differences and derivatives by Stirling's formula. Absolute convergence suffices for $\sigma\ge2$.
\end{proof}

\subsection{Recovering the Euler product}

\begin{proof}[Proof of \Cref{prop:rh}]
We first specify the boundary values that determine the prime coefficients. Let $D=(D_\chi)_{\chi\in\Xs}$ range over holomorphic functions on $|\Real z|<\theta_0$, of class $C^1$ up to the boundary, with $D_{\bar\chi}(\bar z)=\overline{D_\chi(z)}$. We use the closed ball of radius $r_0$ for the Banach space norm
\begin{equation}\label{eq:rhnorm}
 \norm D=\sup_{\chi,\,|\Real z|\le\theta_0}
 \frac{|D_\chi(z)|+|D'_\chi(z)|}{\ell_\chi(\Imag z)} .
\end{equation}
Put $B_\chi(z)=\mathcal G_\chi(1/2+z)\exp D_\chi(z)$ and $R_\chi(z)=\omega_\chi B_{\bar\chi}(-z)/B_\chi(z)$. For $0\le x\le\theta_0$, \ref{G3} and \ref{G4} give
\begin{equation}\label{eq:rh-decay}
 \log|R_\chi(x+it)|=-\int_{-x}^x\Real\frac{B_\chi'}{B_\chi}(v+it)\dd v
 \le-x\ell_\chi(t),\qquad |R_\chi(\theta_0+it)|\le E_\chi(t).
\end{equation}
Indeed the integrand is at least $\ell_\chi(t)/2$, and the change of $\Real D_\chi$ across the strip is at most $2\theta_0r_0\ell_\chi(t)$.

Thus $f_\chi=\log(1+R_\chi)$ is holomorphic in the right half of the strip. For $\ell_0$ large we have $|R_\chi|\le1/2$ when $x\ge\theta_0/8$, and
\begin{equation}\label{eq:rh-f}
 |f_\chi(x+it)|\le2(2+|t|)^{-x}\quad(\theta_0/8\le x\le\theta_0),
 \qquad |f_\chi(\theta_0+it)|\le2E_\chi(t).
\end{equation}
At $w=\theta_0+it$ its differential in a direction $\dot D$ is
\begin{equation}\label{eq:rh-lip}
 \dot f_\chi(w)=\frac{R_\chi(w)}{1+R_\chi(w)}
     \big(\dot D_{\bar\chi}(-w)-\dot D_\chi(w)\big),\qquad
 |\dot f_\chi(w)|\le4 E_\chi(t)\ell_\chi(t)\norm{\dot D}.
\end{equation}

We want the polar part of the prime sum in $\log F_\chi$ to be
\begin{equation}\label{eq:rh-cauchy}
 C_{\chi,c}(z)=\int_{(c)}
   \left(\frac{f_\chi(w)}{z-w}-\frac{f_{\bar\chi}(w)}{z+w}\right)\frac{\dd w}{2\pi i}
 \qquad(c=\theta_0).
\end{equation}
The two poles then give the symmetry $C_{\chi,c}(z)=C_{\bar\chi,c}(-z)$ and the jump $f_\chi$ across the right boundary. By \Cref{lem:rh-kernel} this prescribes the coefficients
\begin{equation}\label{eq:rh-tp}
 t_p=u_p+\frac{\log p}{\sqrt p}\sum_{\nu\in\Xs}\bar\nu(p)
       \int_{(\theta_0)}\big(f_\nu(w)p^w-f_{\bar\nu}(w)p^{-w}\big)\frac{\dd w}{2\pi i}.
\end{equation}
They are real by conjugation. With $\tau_p=(\log p)p^{\theta_0-1/2}$ we obtain from \eqref{eq:rh-f} and \eqref{eq:rh-lip}, for fixed $u_p$,
\begin{equation}\label{eq:rh-tbound}
 |t_p-u_p|\le 2\eta\tau_p/\pi,\qquad
 |t_p(D)-t_p(\widetilde D)|\le4\eta\tau_p\norm{D-\widetilde D}/\pi .
\end{equation}
In particular $|t_p|\le\min(\tau_p,t_*)$ for small $\eta,\epsilon$.

It remains to identify $D$ with the regular part. Write
\[
 U_\chi(z)=\sum_p\frac{u_p\chi(p)}{p^{1/2+z}}
       +\sum_p\sum_{k\ge2}\frac{s_k(t_p)\chi(p)^k}{kp^{k(1/2+z)}} .
\]
Substitution in the Euler product on $\Real z>\theta_0$ gives
\begin{align}
 \log F_\chi(1/2+z)&=(\mathcal TD)_\chi(z)+C_{\chi,\theta_0}(z),\label{eq:rh-right}\\
 (\mathcal TD)_\chi(z)&=U_\chi(z)+\sum_{\nu\in\Xs}\int_{(\theta_0)}
 \big\{f_\nu(w)H_{\chi\nu}(1+z-w)-f_{\bar\nu}(w)H_{\chi\nu}(1+z+w)\big\}
 \frac{\dd w}{2\pi i}.\label{eq:rh-map}
\end{align}
Indeed only $\nu=\chi$ gives the poles in \eqref{eq:rh-cauchy}. The estimates \eqref{eq:rh-f} and \eqref{eq:rh-tbound} give absolute convergence in this half-plane.

The map on the right of \eqref{eq:rh-map} extends to $\Real z\ge-\theta_0$. There $U_\chi$ and $U_\chi'$ are bounded, with Lipschitz constants $O(\eta)$ in $D$. The linear term is $O(\epsilon)$ with its derivative. For $k=2,3$ the powers $t_p^k$ give the summable majorant $(\log p)^4p^{-2(1-2\theta_0)}$, and for $k\ge4$ the same majorant follows from \eqref{eq:rh-local}. Differences gain $O(\eta\norm{D-\widetilde D})$ by \eqref{eq:rh-tbound}. The kernels and their derivatives cost $O(\ell_\chi(\Imag z)+\ell_\nu(\Imag w))$ by \Cref{lem:rh-kernel} and \ref{G2}. Thus \eqref{eq:rh-f} and \eqref{eq:rh-lip} give
\begin{equation}\label{eq:rhcontract}
 \norm{\mathcal TD}\ll \ell_0^{-1}+\eta,\qquad
 \norm{\mathcal TD-\mathcal T\widetilde D}\ll\eta\norm{D-\widetilde D},
\end{equation}
even with the supremum on the left taken over the enlarged half-plane. The map preserves conjugation symmetry and is a contraction of the ball with constant at most $1/2$ for the stated choices of parameters. Its fixed point extends by \eqref{eq:rh-map} with the same bound $r_0$.

For this fixed point, moving the line in \eqref{eq:rh-cauchy} to $c=\theta_0/4$ leaves the integral unchanged for $\Real z>\theta_0$ and adds $f_\chi(z)$ for $c<\Real z<\theta_0$. The horizontal integrals tend to zero by \eqref{eq:rh-f}. Thus $B_\chi(z)\exp C_{\chi,c}(z)$ continues the completion to $\Real z>c$ and agrees in the overlap with
\begin{equation}\label{eq:rhsum}
 \big(B_\chi(z)+\omega_\chi B_{\bar\chi}(-z)\big)\exp C_{\chi,\theta_0}(z).
\end{equation}
This expression is holomorphic throughout the strip and has the symmetry in (i), giving the entire continuation. By \eqref{eq:rh-decay} the zeros can occur only at $z=it$ with $R_\chi(it)=-1$. The argument of $R_\chi(it)$ has derivative $-2\Real(B_\chi'/B_\chi)(it)\le-\ell_\chi(t)$, so there are infinitely many such points and all zeros are simple.

For $|\Real z|\le\theta_0/2$ the denominators in $C_{\chi,\theta_0}$ are bounded below by $\theta_0/2$. For $\Real z\ge\theta_0/2$ the kernels in $C_{\chi,\theta_0/4}$ are bounded by $\min(4/\theta_0,|\Imag z\mp\Imag w|^{-1})$. H\"older's inequality against \eqref{eq:rh-f} bounds both integrals in their respective ranges by $O_{\theta_0}(1)$. The bound on $D$ now gives (iii).
\end{proof}

\subsection{The local representations}\label{sec:localrep}

Suppose that at every prime $p$ we have a conjugation invariant set of $d$ distinct numbers $\alpha_{p,l}$ of modulus one and product one. To this set we attach the normalized induction of the unramified characters taking the values $\alpha_{p,l}$ at $p$. At infinity we induce from the unitary discrete series of $\GL_2(\R)$ of weights $k_1,\ldots,k_g$, with one further block $\operatorname{sgn}^g$ if $\delta=1$. These normalized inductions are tempered, irreducible and generic. For irreducibility see Lapid and M\'inguez~\cite[Corollary~6.4]{LM} at the finite places and Badulescu and Renard~\cite[Theorem~8.2]{BR} at infinity. The latter result also gives genericity there, and at a finite place the open Bruhat cell gives the Whittaker functional.

Their restricted tensor product $\Pi$ has trivial central character. Indeed, $\prod_l\alpha_{p,l}=1$ and the real discrete series have central characters $\operatorname{sgn}^{k_j}$. The infinitesimal character consists of the distinct numbers $\pm\mu_j$ together with $0$ in odd degree. They belong to $(d-1)/2+\mathbb Z$, giving regular algebraicity. The archimedean constituents are self-dual. At the finite places inversion permutes the parameters, so $\Pi$ is self-dual.

We check that \eqref{eq:twdata} gives the standard local factors of $\Pi\otimes\chi$. We use the normalizations of Humphries~\cite[Sections~2.1, 2.2 and 2.4]{Hum}, with Fourier kernel $e^{-2\pi ixy}$ over $\R$. Twisting by the sign character preserves each two-dimensional block at infinity. The one-dimensional block, when present, becomes $\operatorname{sgn}^{e_\chi}$. This gives $G_\chi$ and the power of $i$ in $w_\chi$. At $p\nmid q_\chi$ the factor is $\prod_l(1-\alpha_{p,l}\chi(p)p^{-s})^{-1}$.

We write $\chi=\prod_{p\mid q_\chi}\chi_{(p)}$ with $\chi_{(p)}$ primitive modulo $p^{\mathfrak f_p}$, $p^{\mathfrak f_p}\parallel q_\chi$. The local id\`ele class character $\chi_p$ restricts to $\bar\chi_{(p)}$ on the units, and $\chi_p(p)=\prod_{r\mid q_\chi,\,r\ne p}\chi_{(r)}(p)$ by triviality on $\mathbb Q^\times$. For an unramified character $\alpha$, the twist $\alpha\chi_p$ has local factor one and conductor exponent $\mathfrak f_p$. Tate's local constant formula~\cite[(2.3)]{MM} with $c=p^{\mathfrak f_p}$ gives the root number
\[
 (\alpha(p)\chi_p(p))^{\mathfrak f_p}p^{-\mathfrak f_p/2}\mathfrak g(\chi_{(p)}).
\]
On multiplying, the $\alpha_{p,l}$ cancel and the Chinese remainder theorem gives
\[
 \prod_{p\mid q_\chi}\chi_p(p)^{\mathfrak f_p}\mathfrak g(\chi_{(p)})
   =\prod_{p\mid q_\chi}\chi_{(p)}(q_\chi/p^{\mathfrak f_p})\mathfrak g(\chi_{(p)})
   =\mathfrak g(\chi).
\]
Thus the total epsilon factor is $w_\chi q_\chi^{d(1/2-s)}$. Also $w_{\bar\chi}=\bar w_\chi$ by $\mathfrak g(\bar\chi)=\chi(-1)\overline{\mathfrak g(\chi)}$ and $\sum_j k_j+\delta e_\chi\equiv d\mathfrak p_\chi\bmod 2$.

A further twist by $|\cdot|^{iu}$ replaces $s$ by $s+iu$ and shifts the dual in the opposite direction.

\section{A common Artin factor and the prime sums}\label{sec:artin}

By \eqref{eq:rh-small}, the prime coefficients obtained directly from \Cref{prop:rh} give a bounded diagonal sum. To obtain the unbounded mixed sum in \Cref{thm:twists}, we include a common Artin trace in the two sets of prime coefficients. We divide the desired completion factor by the Artin completion factor before applying \Cref{prop:rh}. Omitting the Artin factor gives the following complementary result.

\begin{theorem}\label{thm:rh}
Let $d\ge5$ be an integer and $\Xs=\{\chi_0\}$, or let $d\ge9$ be an integer and $\Xs=\Ch$. For every sufficiently large integer $L$ there is a primitive entire function $F\in\Sel$ of degree $d$ with real coefficients and Euler product \eqref{eq:unit} such that for every $\chi\in\Xs$ the twist $F_\chi$ is primitive and entire in $\Sel$ and
\[
 \sum_p |a_{F_\chi}(p)|^2/p<\infty .
\]
Each completion is entire of finite order, bounded in vertical strips and satisfies \eqref{eq:twfe}. All its zeros are simple and lie on $\Real s=1/2$. No automorphic representation has the local parameters of $F$ as its Satake parameters at almost all primes.
\end{theorem}

We treat \Cref{thm:twists,thm:rh} together. In both cases we vary the zeros without changing the main terms of the prime sums. This freedom will allow us to rule out factorizations in \Cref{sec:rhprimitive}.

\subsection{The common Artin factor}

For \Cref{thm:twists} let $\rho$ be the two-dimensional standard representation of the Galois group $S_3$ of the splitting field of $X^3-3$. Put
\[
 M_\chi(s)=L(s,\rho\otimes\chi),\qquad
 J_\chi(s)=N_\chi^{s/2}\GC(s),
\]
where $N_\chi$ is the Artin conductor. The polynomial is Eisenstein at $3$ with discriminant $-3^5$. Only $3$ ramifies, and its inertia group is all of $S_3$, since both the cubic field and the quadratic subfield $\Q(\sqrt{-3})$ are totally ramified there. Thus the restriction of $\rho$ to inertia at $3$ remains irreducible, even after tensoring with a character, and the local factor at $3$ is always one. At $p\ne3$ the parameters are multiplied by $\chi(p)$, so the local factor is one if $p\mid q_\chi$. Thus $M_\chi$ is the twist of $M_{\chi_0}$ by $\chi$.

We have $\rho=\operatorname{Ind}_{A_3}^{S_3}\lambda$ for a nontrivial character $\lambda$ of $A_3$. The two conjugate characters $\lambda$ and $\lambda^{-1}$ remain distinct after twisting by the restriction of $\chi$ to $\Q(\sqrt{-3})$. Quadratic automorphic induction over $\Q(\sqrt{-3})$ therefore realizes $M_\chi$ as the $L$-function of a unitary cuspidal representation of $\GL_2(\mathbb A_{\Q})$~\cite[\S4]{Hum19}. In particular $M_\chi\in\Sel$ has degree two, and its completion $J_\chi M_\chi$ is entire of order one with root number $v_\chi$ satisfying $v_{\bar\chi}=\bar v_\chi$. Complex conjugation has eigenvalues $1,-1$ for either parity of $\chi$, giving the factor $\GR(s)\GR(s+1)=\GC(s)$. The conductor satisfies
\begin{equation}\label{eq:artconductor}
 N_\chi\asymp q_\chi^2 .
\end{equation}
Indeed, the twisted conductor exponent is $2a_p(\chi)$ whenever $a_p(\chi)>a_p(\rho)$~\cite[(2)--(3)]{Cor19}. The only ramified prime of $\rho$ is $3$, where the remaining exponents are bounded by the same conductor estimate.

To locate its zeros put $N=3q_\chi$, $K=\Q(\zeta_N)$ and $E=K(\sqrt[3]{3})$. The maximal abelian subextension of the splitting field of $X^3-3$ is $\Q(\sqrt{-3})$, so $[E:K]=3$. Artin formalism gives
\[
 \zeta_E(s)=\zeta_K(s)\prod_{\xi\bmod N}M_{\xi^*}(s),
\]
where $\xi^*$ is the primitive character inducing $\xi$. Indeed the character of the regular representation of $\operatorname{Gal}(E/\Q)$ is $(1+\operatorname{tr}\rho)\sum_{\xi\bmod N}\xi$. The sum vanishes off $\operatorname{Gal}(E/K)$, and $\operatorname{tr}\rho=-1$ on the two nonidentity elements of this subgroup. The simple poles of $\zeta_E$ and $\zeta_K$ at one cancel. The Riemann hypothesis for the Dedekind zeta function of $E$~\cite{AS26} therefore places every zero of $J_\chi M_\chi$ in $\Real s>0$ on the critical line. The functional equation gives the assertion in the remaining half-plane.

For \Cref{thm:rh} put $M_\chi=J_\chi=v_\chi=1$. In both cases let $m=d-\deg M_\chi$, take $\theta_0=7/30$, and use \Cref{prop:rh} with
\begin{equation}\label{eq:auxGamma}
 \mathcal G_\chi(s)=\frac{q_\chi^{ds/2}G_\chi(s)}{J_\chi(s)},\qquad
 \omega_\chi=w_\chi/v_\chi,\qquad \ell_\chi(t)=\log(q_\chi(L+|t|)).
\end{equation}
We choose $0<r_0\le1/100$ small and then $L$ large. For $a=\deg M_\chi\in\{0,2\}$ put $\delta'=\max(0,\delta-a)$. By \eqref{eq:artconductor} and Stirling's formula, uniformly on $|x|\le\theta_0$,
\[
 \Real\frac{\mathcal G_\chi'}{\mathcal G_\chi}(1/2+x+it)
 \ge \frac m2\log q_\chi+\frac{m-\delta'}2\log(L+|t|)
                 +\frac{\delta'}2\log(2+|t|)-O_d(1).
\]
Indeed division by $J_\chi$ subtracts $\tfrac a2\log(q_\chi(2+|t|))+O(1)$, and a negative coefficient of $\log(2+|t|)$ permits replacement by $\log(L+|t|)$. This gives \ref{G3}. Integrating in $x$ gives \ref{G4} with
\[
 E_\chi(t)=C_d q_\chi^{-b}(L+|t|)^{-b+\delta'\theta_0}
                   (2+|t|)^{-\delta'\theta_0},\qquad b=(m-2r_0)\theta_0 .
\]
Conditions \ref{G1}--\ref{G2} follow from \eqref{eq:auxGamma} and \Cref{sec:localrep}. Since $b>1$ for $m\ge5$ and $b>2$ for $m\ge9$, the bound of $q$ characters per conductor $q$ gives
\begin{equation}\label{eq:artE}
 E_\chi(t)\ll_d(q_\chi(2+|t|))^{-b},\qquad
 \sum_{\chi\in\Xs}\int_\R E_\chi(t)\ell_\chi(t)^2\dd t\ll_d L^{1-b}\log^2 L=o(1).
\end{equation}
The loss of two degrees to the Artin factor explains the threshold $d\ge11$ for all twists.

\subsection{Local parameters and prime sums}\label{sec:artinsums}

Let $b_{p,k}$ be the $k$th power sum of the local parameters of $M_{\chi_0}$, zero for the empty set. For each $p$ we choose $d$ distinct unimodular numbers depending smoothly on a small real $t$, invariant as a set under conjugation and with product one, whose power sums $S_{p,k}$ satisfy
\begin{equation}\label{eq:artlocal}
 S_{p,k}(t)=b_{p,k}+t^k\quad (k\le3),\qquad
 |S_{p,k}(t)|+k^{-1}|S'_{p,k}(t)|\ll_d 1.
\end{equation}
When $b_{p,k}=0$ for every $k$ we use $P^*_t$ from \eqref{eq:twpoly} and \Cref{lem:Pz}. Otherwise adjoin to the two Artin eigenvalues the $m=d-2$ roots of $z^m=\pm1$, choosing the sign to make the product one. The added power sums through order three vanish. Reserve three distinct, nonreal conjugate pairs of added roots disjoint from the Artin eigenvalues. This is possible since $m\ge9$ and at most one nonreal pair coincides. For a pair $\ee^{\pm i\alpha}$ the contribution in the variable $x=2\cos\alpha$ is
\[
 (x,x^2-2,x^3-3x).
\]
The Jacobian for the three reserved pairs is a nonzero multiple of the Vandermonde determinant. Split repeated real roots two at a time into nearby conjugate pairs and move any repeated nonreal pair slightly. The implicit function theorem adjusts the reserved pairs to give the first three identities in \eqref{eq:artlocal} for all small $t$, keeping all roots distinct. The determinant stays one. The Artin eigenvalues depend only on the Frobenius conjugacy class in $S_3$. Choosing the sign and the perturbations once for each class gives a common interval $|t|\le t_*$. Differentiating the power sums gives the bounds in \eqref{eq:artlocal}.

For the auxiliary product $A_\chi$ we use \Cref{prop:rh} with
\begin{equation}\label{eq:perturbed-t}
 s_k(t)=S_{p,k}(t)-b_{p,k},\qquad u_p=\epsilon y_p/p,\qquad -1\le y_p\le1 ,
\end{equation}
where $\epsilon>0$ is fixed sufficiently small. The bounds \eqref{eq:artlocal} give \eqref{eq:rh-local} uniformly in $p$. In particular the auxiliary completion $\Lambda_{A,\chi}=\mathcal G_\chi A_\chi$ has only simple critical zeros. With $F_\chi=M_\chi A_\chi$ we obtain
\begin{equation}\label{eq:rhprod}
 q_\chi^{ds/2}G_\chi F_\chi=(J_\chi M_\chi)\Lambda_{A,\chi},
 \qquad a_F(p)=b_{p,1}+O_d((\log p)p^{-4/15}),\qquad F=F_{\chi_0}.
\end{equation}
Comparing Euler factors for $\Real s>1$ shows that $F_\chi$ is the twist of $F$ by $\chi$ and that $F$ has the local parameters of \eqref{eq:artlocal}. The completed products have the prescribed functional equations, are nonzero at $0,1$ and have all their zeros on the critical line. By \Cref{prop:rh}(iii) and Stirling's formula they have finite order and are bounded in vertical strips. Division by the prescribed factors gives entire $F_\chi$ in $\Sel$, since the Euler parameters give $|a_{F_\chi}(n)|$ at most the $d$-fold divisor function and $|b_{F_\chi}(p^k)|\le d/k$.

When $M_\chi=1$, \eqref{eq:rhprod} gives $\sum_p|a_{F_\chi}(p)|^2/p<\infty$. In the Artin case $b_{p,1}$ for $p\ne3$ is the real trace of Frobenius in the irreducible representation $\rho$. The Chebotarev calculation in the proof of Murty's Theorem~3.1~\cite[p.~6]{Mur} gives
\begin{equation}\label{eq:artprime}
 \sum_{p\le x}b_{p,1}^2/p=\log\log x+O(1).
\end{equation}
For any two solutions $F_i,F_j$ the products $a_{F_i}(p)\overline{a_{F_j}(p)}$ differ from $b_{p,1}^2$ by $O_d((\log p)p^{-4/15})$ by \eqref{eq:rhprod}. This error is summable against $1/p$, and a common twist only removes primes dividing its conductor. Thus \eqref{eq:artprime} gives $\pair{F_{i,\chi}}{F_{j,\chi}}=\log\log x+O_\chi(1)$ for all $i,j$.

In the Artin case the poles of $\GC(s)$ at $-1$ and $-2$ force $M_\chi$ to vanish at both points, whereas $G_\chi$ is regular at one or both points and the left side of \eqref{eq:rhprod} is nonzero at both.

\section{Primitivity of the twists}\label{sec:rhprimitive}

In \eqref{eq:rhprod} the zeros of the Artin factor stay fixed. We call the zeros of $\Lambda_{A,\chi}$ the \emph{moving zeros}. At large heights we can move two consecutive zeros in opposite directions with little effect on their neighbours. A factor vanishing at exactly one of the two zeros must satisfy the explicit formula for test functions whose Fourier supports avoid all prime power frequencies. Imposing these identities at many disjoint pairs confines the parameters admitting a factorization to a set of measure zero.

\subsection{Moving consecutive zeros}

The fixed point depends continuously on the parameters $\mathbf y=(y_p)_p$ of \eqref{eq:perturbed-t} in the product topology, since the tails of the terms involving $u_p$ tend uniformly to zero and the contraction is uniform. In any finite set of coordinates it is $C^1$, with $\norm{\partial D/\partial y_p}\ll1$ uniformly in $p,\mathbf y$. Indeed, the contraction extends to a slightly larger cube. Its differential in $D$ has norm at most $1/2$ by \eqref{eq:rhcontract}, and at fixed $D$ only the $p$th term of $U_\chi$ varies with $y_p$. Its derivative is bounded in \eqref{eq:rhnorm} by \eqref{eq:artlocal} and $\partial u_p/\partial y_p=\epsilon/p$. The majorants in \eqref{eq:rh-lip} and \eqref{eq:artE} justify differentiation under the integrals, so the assertion follows by implicit differentiation.

Fix $\chi$ and a continuous argument of $\mathcal G_\chi$ on the critical line. By \eqref{eq:rhsum} the ordinates of the moving zeros form the increasing sequence $(\gamma_n)_{n\in\Z}$ given by
\begin{equation}\label{eq:zerophase}
 \Phi(t)=\arg\mathcal G_\chi(1/2+it)+\Imag D_\chi(it),\qquad
 \Phi(\gamma_n)=c_\chi+n\pi ,
\end{equation}
where $2c_\chi$ is an argument of $-\omega_\chi$. By \eqref{eq:rh-decay} and its proof, $\Phi'\ge\ell_\chi/2$, and uniformly for $T/2\le t\le3T$,
\begin{equation}\label{eq:zeromotion}
 \Phi'(t)=\left(\frac m2+O(r_0)\right)\log T+O_{\chi,L}(1),\qquad
 \dot\gamma_n=-\frac{\Imag\dot D_\chi(i\gamma_n)}{\Phi'(\gamma_n)} .
\end{equation}
The analogous bound holds at negative heights. In particular there are $O_{\chi,L}(\log(2+|t|))$ ordinates in each unit interval, uniformly in $\mathbf y$. Moreover, $\left|\partial\gamma_n/\partial y_p\right|\ll1$ uniformly in $n,p$, since the weight $\ell_\chi(\gamma_n)$ in \eqref{eq:rhnorm} is at most $2\Phi'(\gamma_n)$.

\begin{lemma}\label{lem:localmotion}
Let $0<a<b'<m-2r_0$, $\alpha\in C_c^\infty((a,b'))$ be complex valued, and
\[
 \phi(x)=\Real\int_a^{b'}\alpha(v)\ee^{-ivx}\dd v .
\]
For $T\le Y\le2T$ there is a real direction independent of $\mathbf y$, supported on $T^a<p<T^{b'}$, with components in the $y_p$ coordinates bounded by a fixed power of $T$, such that
\begin{equation}\label{eq:localmotion}
 \Imag\dot D_\chi(it)=\phi((t-Y)\log T)+O(T^{-c})
 \qquad (T/2\le t\le3T)
\end{equation}
for some $c>0$. The estimate is uniform in $\mathbf y$ and $Y$.
\end{lemma}

\begin{proof}
Write $v_p=\log p/\log T$ locally and take
\[
 \dot u_p=\frac{\log p}{\sqrt p\log T}
       \left(i\bar\chi(p)p^{iY}\alpha(v_p)
               +\overline{i\bar\chi(p)p^{iY}\alpha(v_p)}\right),
 \qquad g_\nu(z)=\sum_p\dot u_p\nu(p)p^{-1/2-z}.
\]
Thus $\dot y_p=p\dot u_p/\epsilon$ has the required bound. For $z=x+it$, $|x|\le\theta_0$, the first summand in parentheses contributes
\begin{equation}\label{eq:localpeak}
 i\1_{\nu=\chi}\int_a^{b'}\alpha(v)T^{-(z-iY)v}\dd v
 +O\big(T^{-a\theta_0}\log(3q_\nu q_\chi(2+|t|+T))\big)
\end{equation}
to $g_\nu(z)$. Indeed the weight in the prime sum of \Cref{lem:rh-kernel} has Mellin transform
\[
 \int_0^\infty \frac{i u^{-1-z+iY}}{\log T}
     \alpha\left(\frac{\log u}{\log T}\right)u^s\frac{\dd u}u
      =i\int_a^{b'}\alpha(v)T^{(s-1-z+iY)v}\dd v .
\]
Moving the Mellin inversion contour from $\Real s=2$ to $1-2\theta_0$ gives the integral in \eqref{eq:localpeak} as residue. On the new line the transform is
$O(T^{-a\theta_0}(1+|\Imag s-t+Y|)^{-2})$ by two integrations by parts, since the support is compact in $(a,b')$. The second summand has the conjugate weight, with $\chi,Y$ replaced by $\bar\chi,-Y$.

Each main term has bound $O_N(T^{b'\theta_0}(1+|t\mp Y|)^{-N})$ for any $N$ by the same argument. The first estimate of \eqref{eq:artE} and $b'<m-2r_0$ therefore give, decreasing $c>0$ if necessary,
\begin{equation}\label{eq:weightedpeak}
 \sum_\nu\int_\R E_\nu(t)\ell_\nu(t)
      \big(|g_\nu(\theta_0+it)|+|g_\nu(-\theta_0+it)|\big)\dd t\ll T^{-c}.
\end{equation}
Indeed near either centre only one character contributes a main term and the saving is $T^{-(m-2r_0-b')\theta_0}$ up to logarithms. Away from the centres the rapid decay applies, and the errors are summable by \eqref{eq:artE}.

Let $K$ denote the differential of $\mathcal T$ in $D$ with $\mathbf y$ held fixed. The differential of $f_\nu$ in direction $g$ on $\Real w=\theta_0$ is bounded by a constant times $E_\nu(t)$ times the sum of the two moduli in \eqref{eq:weightedpeak}. Inserting this in \eqref{eq:rh-map} and \eqref{eq:rh-tp} gives $\norm{Kg}\ll T^{-c}$. In the latter formula the change in the trace is $O(T^{-c}(\log p)p^{\theta_0-1/2})$, so the same bound in norm holds for the induced variation of $U_\nu$. At fixed $D$ the variation of $U$ is $g+V$, where $V$ comes from the powers $k\ge2$ and has norm
\[
 \ll\sum_{p>T^a}(\log p)p^{-1/2-2(1/2-\theta_0)}\ll T^{-c},
\]
since $1/2+2(1/2-\theta_0)>1$. Differentiating the fixed point equation gives $\dot D=g+(1-K)^{-1}(Kg+V)$. Taking the imaginary part for $\nu=\chi$ and $T/2\le t\le3T$ proves \eqref{eq:localmotion} by \eqref{eq:localpeak}, with the other centre at $-Y$.
\end{proof}

We choose $\alpha$ so that
\begin{equation}\label{eq:twosample}
 \sum_{\substack{j\in\Z\\ T/2\le\gamma_{n+j}\le3T}}
 \left|\phi((\gamma_{n+j}-\gamma_n)\log T)-
                     \1_{j=0}+\1_{j=1}\right|<1/100
 \qquad(T\le\gamma_n\le2T)
\end{equation}
for all large $T$. First consider the exact lattice $2\pi j/m$. The function $(1-\ee^{2\pi iv/m})/m$ on $(0,m)$ gives the required samples exactly. Cut it off smoothly within distance $\delta$ of both endpoints, with a fixed rescaled smooth cutoff. The discarded Fourier coefficients are $O_m(\delta^2(1+\delta|j|)^{-2})$, by the zero at the endpoints and two integrations by parts on the circle. Thus the $\ell^1$ error can be made arbitrarily small. Fix this cutoff and $0<a<b'<m$ enclosing the support. By \eqref{eq:zeromotion}, the scaled gaps are uniformly bounded below and, for fixed $j$,
\[
 (\gamma_{n+j}-\gamma_n)\log T=2\pi j/m+O_{m,j}(r_0)+o(1).
\]
Schwartz decay bounds the tails uniformly. Choosing $r_0$ sufficiently small, with $b'<m-2r_0$, then $L$ large, gives \eqref{eq:twosample}.

We give the parameters $y_p$ independent uniform distributions on $[-1,1]$. For fixed sufficiently large $t>0$, the direction in the proof of \Cref{lem:localmotion} with $T=Y=t$ is independent of $\mathbf y$. In this direction the derivative of $\Phi(t)$ is $\phi(0)+O(t^{-c})$, uniformly in $\mathbf y$, with $\phi(0)$ close to one. Fix the coordinates outside its finite support. On each line segment parallel to this direction, $\Phi(t)$ is strictly monotone, so \eqref{eq:zerophase} holds for at most countably many points. Fubini's theorem, first on this finite cube and then over the remaining coordinates, gives probability zero for $t$ to be the ordinate of a moving zero. For $t<0$ the same conclusion follows by conjugation with $\bar\chi$. Taking the union over any prescribed countable set of ordinates and all $\chi\in\Xs$, we find that almost surely the moving zeros of each twist avoid the set above a threshold in absolute height depending on $\chi$. We include the ordinates of all Dirichlet $L$-functions and all $M_\nu$ in this set.

\subsection{Zeros of the factors}

Fix a twist and parameters with the avoidance property just proved. Suppose that $F_\chi=H_1H_2$ in $\Sel$ with both factors nonconstant. The zeros of $F_\chi$ in $\Real s<0$ are precisely the poles of $G_\chi$ by \eqref{eq:rhprod}, and all are real. Hence the shifts in the gamma factors of either $H_i$ are real. There are only countably many possible lists of slopes and shifts, since two consecutive negative poles of any gamma factor determine both of its parameters and must belong to this fixed countable set. The completions of the $H_i$ have all their zeros and poles on the critical line or at $0,1$. Indeed in the open strip the gamma factors are regular, and on $\Real s=1$ away from $1$ both factors are holomorphic and their product is nonzero. The functional equation gives the rest.

At large absolute heights the moving zeros are simple and disjoint from the zeros of $M_\chi$, so each belongs to exactly one factor. To move a zero of $H_1$ independently of its neighbours we need consecutive moving zeros belonging to different factors.

\begin{lemma}\label{lem:moving-factors}
For each $H\in\{H_1,H_2\}$ and all sufficiently large $Y$, there is a moving zero of $H$ with ordinate $\gamma$ satisfying $|\gamma-Y|\ll_{H,\chi}\log\log Y$.
\end{lemma}

\begin{proof}
We first show that $\deg H\ge\deg M_\chi$. This is automatic when $M_\chi=1$. In the Artin case the only possible smaller degree is one~\cite{CG,KP11}. The degree-one classification~\cite[Theorem~3]{KP99} would give $H(s)=L(s,\psi)$ for a primitive Dirichlet character $\psi$, since the negative zeros are real and hence the shift is zero. By our choice of parameters the moving zeros avoid the zeros of $H$ at all sufficiently large absolute heights. Thus \eqref{eq:rhprod} places every such zero of $H$, with its multiplicity, among the zeros of $M_\chi$. The quotient of the completed $L$-functions of $M_\chi$ and $L(s,\psi)$ would have only finitely many poles. This contradicts Booker's theorem~\cite[Corollary~1.9]{Boo} for the inequivalent unitary cuspidal representations of degrees two and one.

Also $H\ne M_\chi$. Indeed $H$ is nonconstant, and in the Artin case $M_\chi$ vanishes at both $-1$ and $-2$ whereas $F_\chi$ vanishes at most at one of them. The distinct-zero theorem of Srinivas~\cite[p.~202]{Sri} now gives a zero $\rho$ with $|\Imag\rho-Y|\ll_{H,\chi}\log\log Y$ and
\[
 \ord_\rho F_\chi\ge\ord_\rho H>\ord_\rho M_\chi .
\]
By \eqref{eq:rhprod} the excess multiplicity comes from $\Lambda_{A,\chi}$.
\end{proof}

By \Cref{lem:moving-factors} applied at the midpoint, every interval of length $\sqrt T$ in $[T,2T]$ contains a moving zero of each factor for large $T$. In particular it contains two consecutive moving zeros belonging to different factors. Taking alternate intervals in $[T+2,2T-2]$ gives $M=\lceil(\log T)^2\rceil$ such pairs with ordinates $\gamma_{n_j},\gamma_{n_j+1}$, where the $\gamma_{n_j}$ are separated by at least $\sqrt T$.

\subsection{Excluding the factorizations}

We use the explicit formula for $H=H_1$ with $G_H$ denoting its full completion factor, including $Q_H^s$. For real Schwartz $f$ with smooth compactly supported Fourier transform $\widehat f(\xi)=\int_\R f(t)\ee^{-it\xi}\dd t$, Booker's formula~\cite[Definition~1.3 (A4) and Example~1.4(1)]{Boo} with $g=\widehat f/(2\pi)$ gives
\begin{equation}\label{eq:factor-explicit}
 \begin{aligned}
 2\pi\sum_\rho\ord_\rho\Lambda_H\,f((\rho-1/2)/i)
   &=2\int_\R f(t)\Real\frac{G_H'}{G_H}(1/2+it)\dd t\\
   &\quad-2\Real\sum_{p,k\ge1}k(\log p)b_H(p^k)p^{-k/2}\widehat f(k\log p).
 \end{aligned}
\end{equation}
The sum includes $0$ and $1$, with $\ord_\rho\Lambda_H<0$ at a pole.

For $H_1$ we fix the slopes and shifts of the gamma factors and the orders of $\Lambda_{H_1}$ at $0,1$. The value of $Q_{H_1}$ is arbitrary. Let $f$ be a real odd Schwartz function with $f'(0)=1$, $|f'|\le1$ and Fourier support in $(-\tfrac12\log2,\tfrac12\log2)$. For instance, we can average $\sin(vt)/v$ against a smooth probability density compactly supported in $0<v<\tfrac12\log2$. Put
\[
 f_T(t)=f(t)\left(\frac{\sin(t/(CT))}{t/(CT)}\right)^{2T},
 \qquad T\in\N .
\]
For fixed $C$ sufficiently large the Fourier support expands by at most $2/C$ on each side, so it still avoids all nonzero prime power frequencies. Oddness gives $\int f_T=0$. The functions $f_T$ and their first two derivatives have uniform rapid decay, with $f_T'(0)=1$ and $|f_T'|\le2$, since differentiating the base costs $O(1/(CT))$. On $|t|\ge T$ they gain a further factor $O(\ee^{-cT})$ for some $c>0$, since the base is bounded away from one in absolute value.

For any real $x$, \eqref{eq:factor-explicit} with $f_T(t-x)$ determines
\begin{equation}\label{eq:fixedmoment}
 \sum_{\gamma\ {\rm of}\ H_1} f_T(\gamma-x)=B_T(x)
\end{equation}
from these data alone. The sum runs over the zeros on the critical line with multiplicity. The prime sum vanishes by the support condition, and $\int f_T=0$ eliminates the term in $\log Q_{H_1}$.

For each pair we take $x_j\in[T+1,2T-1]\cap T^{-1}\Z$ within $1/T$ of $\gamma_{n_j}$. In \eqref{eq:fixedmoment} we retain the moving zeros with $|n|\le C_1T\log T$ and the zeros of $M_\chi$ up to absolute height $4T$. By \eqref{eq:zeromotion}, for $C_1$ large this includes all moving zeros up to absolute height $4T$, uniformly in $\mathbf y$. The omitted tails are $O(\ee^{-cT})$ by the decay of $f_T$ and the unit interval bounds.

We fix the set $\mathcal N$ of indices of the retained moving zeros assigned to $H_1$. For each zero $\rho$ of $M_\chi$ with $|\Imag\rho|\le4T$ we fix how many of its occurrences belong to $H_1$. We also fix $n_j$ and $x_j$ with $|x_i-x_j|\ge\sqrt T/2$ for $i\ne j$. Exactly one of $n_j,n_j+1$ belongs to $\mathcal N$ for each $j$. There are $O(T\log T)$ zeros counted with multiplicity and only polynomially many possibilities for each $n_j,x_j$, hence at most
\begin{equation}\label{eq:numberlabels}
 \exp\big(O(T\log T+M\log T)\big)
\end{equation}
choices in all. Write $V_T$ for the vector of truncated left sides of \eqref{eq:fixedmoment} minus $B_T(x_j)$. A factorization with these data requires
\begin{equation}\label{eq:labelconditions}
 |\gamma_{n_j}-x_j|\le 1/T\quad(1\le j\le M),\qquad
 \|V_T\|_\infty\ll\ee^{-cT}.
\end{equation}

The use of a grid lets us fix all $M$ directions before varying $\mathbf y$. Let $\mathsf A$ have as columns the directions of \Cref{lem:localmotion} with $Y=x_j$. Wherever $|\gamma_{n_j}-x_j|\le 2/T$ for all $j$, the matrix $DV_T\,\mathsf A$ has diagonal entries of modulus $\gg1/\log T$ and off-diagonal entries $O(T^{-c'})$ for some $c'>0$. Indeed its $(i,j)$ entry is
\[
 -\sum_{\substack{n\in\mathcal N\\T/2\le\gamma_n\le3T}}
 \frac{f_T'(\gamma_n-x_i)}{\Phi'(\gamma_n)}
       \phi((\gamma_n-x_j)\log T)+O(T^{-c}).
\]
This follows from \eqref{eq:localmotion}, \eqref{eq:zeromotion} and $\sum_n|f_T'(\gamma_n-x_i)|\ll\log T$. The remaining ordinates contribute less than any fixed inverse power of $T$ by rapid decay and the polynomial bounds on the directions. Replacing $x_j$ by $\gamma_{n_j}$ in $\phi$ costs $O((\log T)/T)$. For $i=j$, only one of the two indices singled out by \eqref{eq:twosample} belongs to $\mathcal N$. There $f_T'=1+o(1)$, and by \eqref{eq:zeromotion} the error in \eqref{eq:twosample} is smaller than half the modulus of this term. For $i\ne j$ the separation $|x_i-x_j|\gg\sqrt T$ and rapid decay give the off-diagonal bound.

We estimate the volume in \eqref{eq:labelconditions} by translations in these directions. Fix all coordinates outside $T^a<p<T^{b'}$, and let $E\subset[-1,1]^{n_T}$ be the set satisfying \eqref{eq:labelconditions} in the remaining $n_T$ coordinates. Since $n_T$ and the entries of $\mathsf A$ are polynomially bounded, we can choose $r=T^{-C_2}$ with $C_2$ fixed so large that $\|\mathsf A z\|_\infty\le 1/(n_T T^2)$ for $\|z\|_\infty\le r$. For fixed $y\in\R^{n_T}$, if $y+\mathsf A z$ and $y+\mathsf A z'$ both lie in $E$ with $z,z'\in[-r,r]^M$, every $\gamma_{n_j}$ varies by $O(T^{-2})$ along the segment joining them, by the uniform coordinate derivative bound. Hence the matrix bounds hold along the segment. Each diagonal entry keeps its sign, so integration in a row with $|z_j-z'_j|=\|z-z'\|_\infty$ gives
\[
 \frac{\|z-z'\|_\infty}{\log T}
 \ll\|V_T(y+\mathsf A z)-V_T(y+\mathsf A z')\|_\infty\ll\ee^{-cT}.
\]
Thus the set $\{z\in[-r,r]^M:y+\mathsf A z\in E\}$ has volume at most $(C_3\ee^{-cT}\log T)^M$. By translation invariance and Fubini,
\[
 (2r)^M |E|=\int_{\R^{n_T}}\int_{[-r,r]^M}\1_E(y+\mathsf A z)\dd z\dd y
 \le (2+2/(n_T T^2))^{n_T}(C_3\ee^{-cT}\log T)^M .
\]
Dividing by $2^{n_T}(2r)^M$, integrating over the other coordinates and using \eqref{eq:numberlabels} gives probability at most
\[
 \exp\{-cTM+O(T\log T+M\log T)\}=o(1).
\]
A factorization with the fixed data would require such identities for every sufficiently large integer $T$. Thus it occurs on a null set. The slopes and shifts, the orders of $\Lambda_{H_1}$ at $0,1$ and the character $\chi$ range over countable sets. Hence almost surely all the twists are primitive.

\begin{proof}[Proof of \Cref{thm:rh}]
Take $M_\chi=1$ in \eqref{eq:rhprod} and choose parameters giving simultaneous primitivity. The auxiliary completions have only simple zeros by \Cref{prop:rh}, and the real local coefficients in \eqref{eq:artlocal} give \eqref{eq:unit}. The bounded diagonal sum in \Cref{sec:artinsums} excludes automorphy by \Cref{lem:aut}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:twists}]
In the Artin case the calculation in \Cref{sec:artinsums} gives the asserted matrix for any two solutions. We choose three solutions successively with the same $L$. At each step we require simultaneous primitivity and add the ordinates of the earlier moving zeros to the countable sets to be avoided at large heights. Both conditions hold almost surely. For each $\chi$ the three functions are pairwise distinct, since each new completion has arbitrarily high moving zeros disjoint from the previous zeros and the fixed Artin zeros.

The parameters of each solution give a representation by \Cref{sec:localrep}. At most one of the three is nearly equivalent to an automorphic representation. Indeed the pole order formula \eqref{eq:pole-order} and the diagonal coefficient one would force each automorphic system to consist of a single unitary cuspidal constituent. The mixed coefficient one would force any two such constituents to be isomorphic. The two systems would then agree outside finitely many primes. A common primitive character with conductor divisible by all these primes would make the two twists identical, a contradiction. The remaining two solutions have all the desired properties.
\end{proof}

\section{Character twists and the converse conjecture}\label{sec:powers}

The converse theorem of Cogdell and Piatetski-Shapiro~\cite[Theorem~1]{CPS} uses twists up to $\GL_{d-2}$. Piatetski-Shapiro asked whether twists by characters alone suffice for the following conclusion.

An irreducible admissible representation $\Pi$ of $\GL_d(\mathbb A_{\mathbb Q})$ is \emph{quasi-automorphic} if there is an automorphic representation $\Pi'$ with $\Pi'_p\simeq\Pi_p$ at every prime $p$ where both are unramified. A twist $L(s,\Pi\otimes\omega)$ by a character $\omega$ of $\mathbb Q^\times\backslash\mathbb A^\times$ is \emph{nice} if it and $L(s,\widetilde\Pi\otimes\omega^{-1})$ extend to entire functions bounded in vertical strips and satisfy the functional equation with the global $\varepsilon$-factor.

\begin{conjecture}[Piatetski-Shapiro~{\cite[p.~166]{CPS94}, \cite[Conjecture~5.1]{Cog14}}]\label{conj:ps}
Let $\Pi$ be an irreducible admissible representation of $\GL_d(\mathbb A_{\mathbb Q})$ whose central character is trivial on $\mathbb Q^\times$ and whose $L$-function converges absolutely in some half-plane. If all twists of $\Pi$ by characters of $\mathbb Q^\times\backslash\mathbb A^\times$ are nice, then $\Pi$ is quasi-automorphic, with the same twisted $L$- and $\varepsilon$-factors.
\end{conjecture}

The conjecture holds for $d=2$ and $d=3$~\cite[p.~166]{CPS94}. For $r=\wedge^j$ or $\operatorname{Sym}^j$ we write $r(\Pi)$ for the restricted tensor product obtained by applying $r$ to the local parameters of $\Pi$, including the real Weil parameter at infinity.

\begin{corollary}\label{cor:ps}
For every integer $d\ge9$, let $r_1$ be the standard representation of $\GL_d(\C)$ and for each integer $2\le j<d/2$ choose either $r_j=\wedge^j$ or $r_j=\operatorname{Sym}^j$. There is a self-dual irreducible admissible representation $\Pi$ of $\GL_d(\mathbb A_{\mathbb Q})$ with trivial central character, everywhere tempered and locally generic, regular algebraic at infinity and unramified at every finite prime, with the following properties for all the chosen $r_j$, including $r_1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All character twists of $r_j(\Pi)$ are nice. For unitary characters the completed $L$-functions have only simple zeros, all on $\Real s=1/2$.
\item No $r_j(\Pi)$ is nearly equivalent to an automorphic representation of $\GL_{\dim r_j}(\mathbb A_{\mathbb Q})$.
\end{enumerate}
In particular $\Pi$ satisfies the hypotheses of \Cref{conj:ps} and is not quasi-automorphic.
\end{corollary}

\begin{proof}[Proof of \Cref{cor:ps}]
Write $m=\lfloor(d-1)/2\rfloor$ and $D_j=\dim r_j$ for the representations in the statement. We shall solve the equations of \Cref{prop:rh} for all $r_j$ at once. The traces at each prime give $m$ independent real variables. Higher prime powers couple the equations. Only one series requires cancellation, arising from the prime squares in the standard $L$-function.

\medskip
\noindent\emph{Local parameters.}
For small real $e_1,\ldots,e_m$, with $e_0=1$, put
\[
 P_{\mathbf e}(X)=\sum_{i=0}^m(-1)^ie_i X^i+
                         \sum_{i=0}^m(-1)^{d-i}e_i X^{d-i}.
\]
In even degree the middle coefficient is zero. The first sum $A(X)$ has no zeros in the closed unit disc for small $\mathbf e$. Since the coefficients are real, $X^d A(1/X)/A(X)$ is a finite Blaschke product of degree $d$. Its preimages of $(-1)^{d+1}$ are the $d$ simple unimodular roots of $P_{\mathbf e}$~\cite[Corollary~7.6]{GMR}. Let $V$ be diagonal with the reciprocal roots as entries, so $P_{\mathbf e}(X)=\det(1-XV)$ and $\det V=1$. The trace $t_j$ of $r_j(V)$ is $e_j$ for $\wedge^j$, and is
\[
 [X^j]P_{\mathbf e}(X)^{-1}=(-1)^{j+1}e_j+
                          \text{a polynomial in }e_1,\ldots,e_{j-1}
\]
for $\operatorname{Sym}^j$. Thus any sufficiently small $\mathbf t=(t_1,\ldots,t_m)$ determines $V=V(\mathbf t)$ up to permutation. We have $e_1=t_1$. The power sums
\[
 s_{j,k}(\mathbf t)=\operatorname{tr}\big(r_j(V(\mathbf t))^k\big)
\]
are real, bounded by $D_j$ and Lipschitz with constant $O_d(k)$, by analytic dependence of the eigenvalues. At the origin $\operatorname{tr}(V^l)=0$ for $1\le l<d$. Since $2j<d$, the formula for elementary or complete symmetric functions of $V^2$ in terms of power sums gives $s_{j,2}(0)=0$. We also have
\begin{equation}\label{eq:powers-square}
 s_{1,3}(0)=0,\qquad s_{1,2}(\mathbf t)=t_1^2-2e_2,\qquad
 e_2=t_2\ \text{or}\ t_1^2-t_2 .
\end{equation}

At infinity we apply $r_j$ to the same real Weil parameter as in \Cref{sec:localrep}. Exterior and symmetric powers preserve unitarity and self-duality. Their determinants are powers of the original determinant and are therefore trivial here. The real parameter is a sum of characters $1,\operatorname{sgn}$ and two-dimensional blocks with factors $\GC(s+n/2)$, $n\ge1$. At least one such $n$ is $\gg L$, by taking $j$ distinct positive weights on the unit circle in $\C^\times$ in the exterior power, or $j$ copies of a single positive weight in the symmetric power. The local calculation of \Cref{sec:localrep} gives the completion factor and root number
\[
 \mathcal G_{j,\chi}(s)=q_\chi^{D_js/2}G_{j,\chi}(s),\qquad
 \omega_{j,\chi}=\epsilon_{\infty,j,\chi}
             \left(\frac{\mathfrak g(\chi)}{\sqrt{q_\chi}}\right)^{D_j},
\]
where $G_{j,\chi}$ and $\epsilon_{\infty,j,\chi}$ are the gamma factor and root number of this parameter twisted by $\operatorname{sgn}^{\mathfrak p_\chi}$. Each sign constituent contributes $i^{-1}$ and each two-dimensional block $i^{-(n+1)}$ to the root number at infinity. The parity of the total exponent is $D_j\mathfrak p_\chi$ modulo two by the determinant, giving $\omega_{j,\bar\chi}=\overline{\omega_{j,\chi}}$.

\medskip
\noindent\emph{The simultaneous equations.}
We use $\ell_\chi(t)=\log(q_\chi(L+|t|))$, $r_0=0.01$ and half-widths $\theta_1=0.225$, $\theta_j=0.08$ for $j\ge2$. With $T=2+|t|$ and $|x|\le\theta_j$, Stirling's formula gives
\begin{equation}\label{eq:powers-gamma}
 \Real\frac{\mathcal G'_{j,\chi}}{\mathcal G_{j,\chi}}(1/2+x+it)
 \ge\frac{D_j}2\log q_\chi+\log(L+|t|)
                  +\left(\frac{D_j}2-1\right)\log T-O_d(1).
\end{equation}
Consequently \ref{G1}--\ref{G4} hold with
\[
 E_{j,\chi}(t)=C_d q_\chi^{-(D_j-2r_0)\theta_j}
          (L+|t|)^{-2(1-r_0)\theta_j} T^{-(D_j-2)\theta_j}.
\]
Since $D_1\ge9$ and $D_j\ge36$ for $j\ge2$, the exponent of $q_\chi$ in the denominator exceeds two and that of $T$ exceeds one. Thus $\eta_j\to0$ for each $j$ by dominated convergence.

We give the product of the spaces for \eqref{eq:rh-map} the maximum norm. For each $j$ we use \eqref{eq:rh-tp} with $u_p=0$, $f_{j,\chi}$ and $\theta_j$ to obtain $t_{j,p}$, and in $U_{j,\chi}$ we use $s_{j,k}(\mathbf t_p)$. The integral terms in \eqref{eq:rh-map} still act separately. To obtain the contraction \eqref{eq:rhcontract} we need $U_{j,\chi}$ and its first derivative to be uniformly bounded on $\Real z\ge-\theta_j$, and their Lipschitz constants in the product norm to be $o(1)$.

By \eqref{eq:rh-tbound}, $t_{j,p}$ and its difference quotients are $o(1)(\log p)p^{-0.275}$. For $j\ge2$, since $s_{j,2}(0)=0$, the contribution of $p^2$ to $U_{j,\chi}$ and its derivative is $O_d((\log p)^2p^{-1.115})$, where $1.115=2(1/2-\theta_j)+0.275$. The series over $k\ge3$ converges absolutely even after differentiation.

For $j=1$ the sum over $k\ge4$ at each prime is $O_d((\log p)p^{-1.1})$ also after differentiation, since $4(1/2-\theta_1)=1.1$. By \eqref{eq:powers-square}, $s_{1,3}(0)=0$ and $s_{1,2}(\mathbf t_p)=\pm(t_{1,p}^2-2t_{2,p})$. The contributions of $p^3$ and of $t_{1,p}^2$ are thus $O_d((\log p)^3p^{-1.1})$, including derivatives. In all these bounds the difference quotients gain a factor $o(1)$. It remains to prove
\begin{equation}\label{eq:powers-needed}
 \sum_p |t_{2,p}|(\log p)p^{-0.55}=o(1)
\end{equation}
and the same bound for the difference quotients.

\medskip
\noindent\emph{A large sieve estimate for $t_{2,p}$.}
Write $t_{2,p}^{(M)}$ for the part of \eqref{eq:rh-tp} from $M\le q_\chi<2M$, with $M$ dyadic. To save a power of $p$ we shift the line of integration to $\Real w=x$ with $0.04\le x\le0.08$. Integrating \eqref{eq:powers-gamma} as in \eqref{eq:rh-decay} gives, for $f_{2,\chi}$ and its difference quotients,
\[
 |f_{2,\chi}(x+it)|\ll_d (1+\ell_\chi(t))q_\chi^{-(D_2-2r_0)x}
 (L+|t|)^{-2(1-r_0)x}T^{-(D_2-2)x}
 \ll_d L^{-x}M^{-35x}T^{-34x}.
\]
Indeed $D_2\ge36$ and $1+\ell_\chi(t)\ll(q_\chi(L+|t|))^{x/2}$. Since $34x>1$, the contour shift is valid for each character.

At fixed $t$ the phases $p^{\pm it}$ are independent of $\chi$. The dual multiplicative large sieve~\cite[\S27]{Dav} gives
\[
 \sum_{P\le n<2P}\left|\sum_{\chi}c_\chi\bar\chi(n)\right|^2
       \ll(P+M^2)\sum_\chi|c_\chi|^2
\]
for coefficients supported on this block of primitive characters. Cauchy--Schwarz over the primes, followed by integration in $t$, therefore gives
\[
 \sum_{P\le p<2P}|t_{2,p}^{(M)}|
 \ll_d L^{-x}P^x\log(2P)\,(P+M^2)^{1/2}M^{1-35x}.
\]
For $M\le\sqrt P$ we take $x=0.04$, obtaining $O_d(L^{-0.04}P^{0.54}M^{-0.40}\log(2P))$. For $M>\sqrt P$ the original line $x=0.08$ gives $O_d(L^{-0.08}P^{0.08}M^{-0.80}\log(2P))$. Thus the sum in \eqref{eq:powers-needed} and its analogue for difference quotients are both
\[
 \ll_d L^{-0.04}\sum_{P\ \mathrm{dyadic}}P^{-0.01}\log^2(2P)=o(1).
\]

For large $L$ the map defined by \eqref{eq:rh-map} on the product space is therefore a contraction on the ball of radius $r_0$. Its fixed point gives one matrix $V(\mathbf t_p)$ at each $p$. Since $\operatorname{tr}r_j(V(\mathbf t_p))=t_{j,p}$, we obtain \eqref{eq:rh-right} for each $j$. With $\mathcal G_{j,\chi}$ and $\omega_{j,\chi}$ as above, the proof of \Cref{prop:rh} gives an entire completion with simple zeros on the critical line. The reciprocal roots are unimodular, which gives the coefficient bounds for $\Sel$. Stirling's formula and \Cref{prop:rh}(iii) give finite order and boundedness of the completions in vertical strips.

The standard parameters give $\Pi$ by \Cref{sec:localrep}. The parameters of $r_j$ give the corresponding tempered local representations by the same normalized induction, allowing repeated constituents. A character of $\mathbb Q^\times\backslash\mathbb A^\times$ is the product of a finite order character and $|\cdot|^{s_0}$. The latter translates $s$ by $s_0$ and the dual variable by $-s_0$, so all the twists are nice and unitary twists preserve the critical line and simplicity. Finally, $\sum_p|t_{j,p}|^2/p$ converges for each $j$. By \Cref{lem:aut} none of these systems can agree almost everywhere with an automorphic one. The same conclusion holds after twisting, since the twist can be inverted.
\end{proof}

\section{Real degrees and factorization}\label{sec:factorization}

\subsection{A single gamma factor}

In the untwisted case we can take a single gamma factor. For $D=d/2$ the functional equation is
\begin{equation}\label{j6:eq:ourfe}
 \Lambda(s)=(Q\pi^{-D})^s\Gamma(Ds)F(s)=\Lambda(1-s).
\end{equation}

\begin{theorem}\label{thm:rhdegree}
Let $d>4$ be real. For every sufficiently large real $Q$ there is an entire function $F\in\Sel$ of degree $d$ satisfying \eqref{j6:eq:ourfe}, with real completely multiplicative coefficients and $\sum_p|a_F(p)|/p<\infty$, whose completed function has only simple zeros, all on $\Real s=1/2$.
\end{theorem}

\begin{proof}
To allow a prescribed pole at a trivial zero of another function in the next two proofs, we include a shift $u\ge0$ and a factor $\rho(s)=1$ or $s+\beta$ with $\beta>0$. For $\Xs=\{\chi_0\}$ take $\mathcal G(s)=(Q\pi^{-D})^s\Gamma(Ds+u)\rho(s)$, $\omega=1$ and $\ell(t)=\log(Q(2+|t|))$. Choose $\theta_0<1/4$ and $0<r_0\le1/8$ with $b=(d-2r_0)\theta_0>1$. On $|\Real s-1/2|\le\theta_0$, Stirling's formula and $\Real(\rho'/\rho)\ge0$ give
\[
 \Real(\mathcal G'/\mathcal G)(s)\ge\log Q+D\log(2+|\Imag s|)-O_d(1).
\]
Thus \ref{G1}--\ref{G4} hold for large $Q$ with $E(t)=C_d Q^{-(2-2r_0)\theta_0}(2+|t|)^{-b}$, so $\eta=o(1)$. By \Cref{prop:rh} with $u_p=0$, $s_k(t)=t^k$ and $t_*=C_{\mathcal L}=1$ we obtain
\begin{equation}\label{eq:auxproduct}
 A(s)=\prod_p(1-t_pp^{-s})^{-1},\qquad
 \Lambda_A(s)=(Q\pi^{-D})^s\Gamma(Ds+u)\rho(s)A(s).
\end{equation}
Here $|t_p|\le1$ and $\sum_p|t_p|/p<\infty$ by \eqref{eq:rh-small}. By \Cref{prop:rh} and Stirling's formula, $\Lambda_A$ is entire of order one, bounded in vertical strips, invariant under $s\mapsto1-s$ and has only simple zeros on the critical line. Thus $\rho A$ is entire of finite order, and for $\rho(s)=s+\beta$ the function $A$ has a simple pole at $-\beta$ whenever $\Gamma(u-D\beta)$ is finite. With $u=0$ and $\rho=1$ we obtain \eqref{j6:eq:ourfe} for $F=A$. Its coefficients are real and completely multiplicative of modulus at most one, and $|b_A(p^k)|\le1/k$.
\end{proof}

For these functions $\pair FF$ is bounded, so \Cref{conj:diag} fails under the Riemann hypothesis in every real degree $d>4$.

\subsection{Prime elements and unique factorization}

Every nonconstant member of $\Sel$ is a product of primitive functions~\cite[Corollary~3.3]{CG}. \Cref{conj:mixed} would imply both uniqueness of this factorization and the formula $n_F=\sum_i e_i^2$ for $F=\prod_i P_i^{e_i}$ with distinct primitive $P_i$~\cite[Propositions~2.4--2.5]{Mur}. In fact no primitive function has the divisibility property that would give uniqueness.

Recall that a nonunit $P$ of a multiplicative monoid is \emph{prime} if $P\mid FG$ implies $P\mid F$ or $P\mid G$, with divisibility taken in that monoid.

\begin{theorem}\label{thm:noprime}
Neither $\Sel$ nor the submonoid of functions in $\Sel$ satisfying the Riemann hypothesis has a prime element.
\end{theorem}

\begin{proof}[Proof of \Cref{thm:noprime}]
Let $P\ne1$ belong to $\Sel$. In $\Real s<0$ its zeros with multiplicities are exactly the poles of its gamma factors, since its completion is nonzero there by the functional equation and Euler product. It has positive degree~\cite{CG}. For one factor $\Gamma(\lambda s+\mu)$ let $z',z$ be the poles with $\lambda z'+\mu=-1$ and $\lambda z+\mu=-2$. Write $z=-\beta+iT$, so $\beta>0$. We seek a function $E$ with a simple pole at $z$ and an $H\in\Sel$ vanishing at $z$ but not at $z'$, with both $PE$ and $HE$ in $\Sel$.

With $D=5/2$, $\rho(s)=s+\beta$ and $u=D\beta+1/2$ in \eqref{eq:auxproduct}, $E(s)=A(s-iT)$ has just one pole, simple at $z$. Its completion contains the factor $s-z$. With the same $D$, $\rho=1$ and $u=D\beta$, a second application followed by the same translation gives an entire $H\in\Sel$ whose gamma factor is $\Gamma(D(s-z))$. Thus $H(z)=0$ and $H(z')\ne0$. Translation multiplies the prime parameters by $p^{iT}$ and changes the root number only by a constant of modulus one.

In both $PE$ and $HE$ the pole of $E$ cancels. For $HE$ we have $(s-z)\Gamma(D(s-z))=D^{-1}\Gamma(D(s-z)+1)$. For $PE$, Gauss's triplication formula and the same recurrence give, with $w=\lambda s+\mu$,
\[
 (s-z)\Gamma(w)=\frac{3^{w+1/2}}{2\pi\lambda}
 \Gamma(w/3)\Gamma((w+1)/3)\Gamma((w+5)/3).
\]
All shifts have nonnegative real part. The factor $3^\lambda$ enters the scale in \eqref{eq:fe}, and the constant changes the root number by a factor of modulus one. Finite order follows from \eqref{eq:auxproduct}, and multiplication preserves the Euler product and coefficient bounds. Thus $PE,HE\in\Sel$.

Now $P\mid(PE)H$ since the quotient is $EH$, whereas $P\nmid PE$ by the pole of $E$ and $P\nmid H$ by the value at $z'$. If $P$ satisfies the Riemann hypothesis, $PE,H,EH$ do also, since the auxiliary completions have all their zeros on the critical line. This proves both assertions.
\end{proof}

Every nonunit in either monoid factors into primitive functions, since the zeros of a factor in the open critical strip are zeros of the product. Hence unique factorization fails in both. A single function of degree seven already exhibits the failure.

\begin{theorem}\label{thm:ufd}
Let $L_3$ and $L_4$ be the $L$-functions of the primitive odd quadratic characters of conductors $3$ and $4$. There are entire functions $U_3,U_4\in\Sel$ of degree $6$ with $U_3L_4=U_4L_3$, whose zeros in $0<\Real s<1$ lie on the line $\Real s=1/2$, such that $L_3\nmid U_3$ and $L_4\nmid U_4$ in $\Sel$. Hence this function of degree $7$, which satisfies the Riemann hypothesis, has two factorizations into primitive functions, only one of which contains $L_3$.
\end{theorem}

\begin{proof}[Proof of \Cref{thm:ufd}]
With $D=5/2$, $\rho(s)=s+1$ and $u=0$ in \eqref{eq:auxproduct}, $A$ has a simple pole at $-1$.

For $j=3,4$ put $U_j=L_jA$. The simple trivial zero of $L_j$ at $-1$ cancels the pole of $A$, and $(s+1)\Gamma((s+1)/2)=2\Gamma((s+3)/2)$ absorbs the linear factor of $\Lambda_A$ into the gamma factor of $L_j$. As in the proof of \Cref{thm:noprime}, $U_j\in\Sel$ is entire of degree $6$ and satisfies the Riemann hypothesis by~\cite{Alp} and \Cref{prop:rh}. We have $U_3L_4=U_4L_3$ but $L_j\nmid U_j$, since the quotient $A$ has a pole at $-1$. Factoring $U_3$ and $U_4$ into primitive functions gives a factorization without $L_3$ and one with $L_3$, respectively, since $L_3,L_4$ are distinct and primitive.
\end{proof}

Since $a_{U_3}(p)=a_{L_3}(p)+t_p$, \eqref{eq:rh-small} and \eqref{eq:mertens} give $\pair{U_3}{L_3}=\log\log x+O(1)$. Write $U_3=P_1\cdots P_r$ with each $P_j$ primitive. Since $\sum_j\pair{P_j}{L_3}=\pair{U_3}{L_3}=\log\log x+O(1)$, at least one summand is unbounded. The corresponding $P_j$ has degree at most six, satisfies the Riemann hypothesis and is distinct from $L_3$ since $L_3\nmid U_3$.

\section{The density bound and its sharpness}\label{sec:meanvalues}

We return to \eqref{j6:eq:ourfe} and ask how far its zeros can lie from the critical line. In degree $d>3$ we shall concentrate almost all zeros near $\Real s=1-1/d$ and its reflection. This forces primitivity, but the zeros on the right could approach the line from the left. To attain the density exponent on the line itself and beyond it, we also count zeros at selected heights.

\subsection{An upper bound with the degree exponent}\label{j6:sec:density}

For every $F\in\Sel$ of degree $d$, Pintz~\cite{Pin24} proved $N_F(\sigma,T)\ll_{F,\eps}T^{\max(d,2)(1-\sigma)+\eps}$ for $1-\sigma\le1/10$. In degree $d\ge3$ this bound with exponent $d(1-\sigma)$ holds in the whole range where it is nontrivial. The extension is new for $3\le d<10$ and $1/10<1-\sigma<1/d$.

\begin{theorem}\label{thm:densityupper}
For $F\in\Sel$ of degree $d$ we put $d_*=\max(3,d)$. For each fixed $1/2\le\sigma\le1$ and each $\eps>0$,
\[
   N_F(\sigma,T)\ll_{F,\sigma,\eps} T^{\min(1,d_*(1-\sigma))+\eps}.
\]
\end{theorem}

We detect zeros with a short mollifier~\cite{Car21}. Multiplication by a truncation of $1/F(s)=\sum_n\mu_F(n)n^{-s}$ cancels the initial coefficients. For the remaining ones we need the following two estimates.

\begin{lemma}[Huxley's large values estimate]\label{j6:lem:large}
Let $N,T\ge3$ and $C>1$ be fixed, and put $D_0(t)=\sum_{N<n\le CN}c_nn^{-it}$ and $A=\sum_{N<n\le CN}|c_n|^2$. If $\mathcal J$ is a $1$-separated set of points in an interval of length $O(T)$ with $|D_0|\ge V>0$ on $\mathcal J$, then
\[
 |\mathcal J|\ll_C\log^6(2T)\Big(\frac{AN}{V^2}+\frac{TA^3N}{V^6}\Big),
\]
and the measure of $\{t:|D_0(t)|\ge V\}$ in this interval satisfies the same bound.
\end{lemma}

\begin{proof}
After translation in $t$ and subdivision into $O_C(1)$ dyadic blocks this is Matom\"aki and Radziwi{\l}{\l}~\cite[Lemma~4.2]{MR} with $a_n=nc_n$ up to a phase and threshold parameter $\asymp_C 1/V$. Intervals of radius one about a maximal separated set give the measure bound.
\end{proof}

\begin{lemma}\label{j6:lem:musq}
For $F\in\Sel$ and $\eta>0$,
\begin{equation}\label{j6:eq:musq}
 \sum_n|\mu_F(n)|^2n^{-1-\eta}<\infty ,
\end{equation}
and the same holds for $|a_F|$ and for finite Dirichlet convolutions of such sequences.
\end{lemma}

\begin{proof}
Kaczorowski and Perelli~\cite[pp.~5--6 and 8 of the preprint]{KPconv} give an integer $q=q(F,\eta)$ such that $\mu_F(n)\ll_{F,\eta}n^{\eta/4}$ when $(n,q)=1$. The inverse Euler factors at the primes dividing $q$ have absolutely convergent series at $1/2$. Their coefficients, weighted by $n^{-1/2}$, are therefore square summable. Multiplication gives \eqref{j6:eq:musq}. For $a_F$ the Ramanujan bound suffices. For a finite convolution, Cauchy--Schwarz introduces only a divisor function, absorbed by using the bounds with $\eta/2$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:densityupper}]
By \eqref{eq:rvm} we may assume $d_*(1-\sigma)<1$. We take $1-1/d_*<u<\sigma$, $a=1-u<1/3$, $X=T^b$ and $Y=T^{d_*/2}$ with a small $b>0$. For a smooth cutoff $V_0$ on $[0,\infty)$ equal to one on $[0,1]$ and to zero on $[2,\infty)$, the Mellin transform decreases rapidly in bounded vertical strips away from its only pole, a simple pole at zero of residue one. We put
\[
 M(s)=\sum_{n\le X}\mu_F(n)n^{-s},\qquad A_Y(s)=\sum_na_F(n)V_0(n/Y)n^{-s},
\]
and $R=FM-1=(F-A_Y)M+(A_YM-1)$. For $s=v+it$ in the rectangle $u\le v\le2$, $T/2\le t\le4T$, we have $|M(s)|\ll X$ by \Cref{j6:lem:musq}.

\emph{The first term.} Shifting the Mellin integral of $A_Y$ to $\Real(s+z)=1/2$ picks up $F(s)$ and, possibly, a negligible residue at $s+z=1$. Minkowski's inequality, \Cref{lem:rd-moments} on the critical line and the bound for $M$ give
\begin{equation}\label{j6:eq:errorU}
 \int_{T/2}^{4T}|(F-A_Y)(v+it)M(v+it)|^2\dd t
 \ll_\eta X^2Y^{1-2v}T^{\max(1,d/2)+\eta}\ll_\eta T^{d_*a+2b+\eta}.
\end{equation}

\emph{The second term.} The Dirichlet series $A_YM-1$ is supported on $X<n\le2XY$. For its part $B_P$ on a dyadic block $P<n\le2P$ we take the least positive integer $k$ with $N=P^k\ge\sqrt T$. Thus $k\ll_b1$ and $N\le2XY$. The polynomial $N^vB_P(v+it)^k$ is supported on $N<n\le2^kN$ and, by \Cref{j6:lem:musq}, its coefficients have square sum $O_\eta(NT^\eta)$. Applying \Cref{j6:lem:large} with $V=N^vT^{-2k\eta}$ and absorbing $\log^6(2T)$ into $T^{O_b(\eta)}$ gives
\[
 \operatorname{meas}\{t\in[T/2,4T]:|B_P(v+it)|>T^{-2\eta}\}
 \ll T^{O_b(\eta)}\big(N^{2a}+TN^{6a-2}\big)
 \ll T^{d_*a+2b+O_b(\eta)},
\]
since $N^{2a}\le(2XY)^{2a}\ll T^{d_*a+2b}$ and, as $6a<2$ and $N\ge\sqrt T$, we have $TN^{6a-2}\le T^{3a}\le T^{d_*a}$.

\emph{Counting zeros.} Combining \eqref{j6:eq:errorU} with the estimates for the $O_b(\log T)$ blocks, we find that the set $\{u\le\Real s\le2,\ T/2\le\Imag s\le4T,\ |R(s)|>T^{-\eta}\}$ has area $\ll T^{d_*a+2b+O_b(\eta)}$. At each zero $\rho$ counted by $N_F(\sigma,T)$ we have $R(\rho)=-1$, so the subharmonic function $\log(1+T^\eta|R|)$ is at least $\eta\log T$ there. It is $O(\log T)$ on the disc of radius $(\sigma-u)/2$ about $\rho$ and at most $\log2$ outside the large values set. By the sub-mean inequality this set covers a fixed proportion of each disc. These discs overlap at most $O_F(\log T)$ times by \eqref{eq:rvm}. Therefore $N_F(\sigma,T)\ll T^{d_*(1-u)+2b+O_b(\eta)}$, and letting $u\to\sigma$, $b\to0$ and $\eta\to0$ proves the theorem, for $\sigma=1$ as well.
\end{proof}

\subsection{A primitive function of real degree}\label{sec:radialsetting}

Hardy~\cite{Har14} proved that the Riemann zeta function has infinitely many zeros on the critical line, and Selberg~\cite{Sel42} proved that a positive proportion of its zeros lie there. By Alp\"oge's proof of the Riemann hypothesis~\cite{Alp}, all nontrivial zeros of $\zeta$ lie there. For every real $d>3$ we construct a primitive function of degree $d$ whose completion has no zeros on the critical line. This also disproves the degree conjecture.

Fix $c_W>0$ and $0<\vartheta<1$, and set $W(x)=\exp(-c_W(\log x)^\vartheta)$ for $x\ge1$. Write $N_F^{(1)}(\sigma,T)$ for the number of simple zeros counted by $N_F(\sigma,T)$. As in \eqref{j6:eq:ourfe}, $D=d/2$.

\begin{theorem}\label{thm:combined}
Let $d>3$ be real, and let
\begin{equation}\label{j4:eq:width}
 \max\Big(\frac1d,\frac1{2(d-2)}\Big)<b<\frac12 .
\end{equation}
For every sufficiently large real $Q$ there is a primitive entire $F\in\Sel$ of degree $d$ satisfying \eqref{j6:eq:ourfe}, with real completely multiplicative coefficients satisfying $|a_F(p)|\le W(p)$. Its completion has no zeros in $b\le\Real s\le1-b$ and is positive on the critical line. As $T\to\infty$, all but $o(T\log T)$ zeros of $\Lambda$ with $T\le\Imag s\le2T$ are simple and at distance $o(1)$ from the union of the lines $\Real s=1/d$ and $\Real s=1-1/d$, and for this same $F$
\begin{equation}\label{j6:eq:profile}
 \lim_{T\to\infty}\frac{\log(1+N_F^{(1)}(\sigma,T))}{\log T}
 =\lim_{T\to\infty}\frac{\log(1+N_F(\sigma,T))}{\log T}
 =\min\{1,d(1-\sigma)\}\qquad(1/2\le\sigma<1).
\end{equation}
\end{theorem}

The Dirichlet series of $F$ has abscissa of absolute convergence one and converges absolutely on $\Real s=1$. Its Euler product is nonzero on $\Real s\ge1$. All zeros of $\Lambda$ therefore lie in the two bands $0<\Real s<b$ and $1-b<\Real s<1$. Thus the Riemann hypothesis and even the analogue of Hardy's theorem fail in every real degree $d>3$. Since $\sum_p|a_F(p)|/p<\infty$, the diagonal sum is bounded, disproving \Cref{conj:diag} and part~(i) of \Cref{conj:mixed} in the same degrees.

The width $1/d$ is optimal for $d\ge4$. Indeed, if $0<b<1/d$ and $H\in\Sel$ has degree $d>3$, then $N_H(1-b,T)\ll_{H,b,\eps}T^{db+\eps}$ by \Cref{thm:densityupper}. By reflection the two outer bands together contain $o(T)$ zeros, whereas \eqref{eq:rvm} gives $dT\log T/(2\pi)+O_H(T)$ zeros in total at these heights. For $d\ge4$, \eqref{j4:eq:width} allows every $1/d<b<1/2$.

The conductor $q_F$ is expected to be an integer for every $F\in\Sel$~\cite[Remark~2 after Theorem~1]{KP15},~\cite[\S1]{KPR23}. Since \eqref{j6:eq:ourfe} gives $q_F=d^dQ^2$ and \Cref{thm:combined} allows every sufficiently large real $Q$, there are primitive entire functions of nonintegral conductor in every integer degree $d\ge4$.

\begin{corollary}\label{cor:lindelof}
The Lindel\"of hypothesis fails for every function chosen in \Cref{thm:density} and for the functions of \Cref{thm:combined}.
\end{corollary}

\subsection{Outline of the proof of \texorpdfstring{\Cref{thm:combined}}{Theorem \ref*{thm:combined}}}\label{sec:twocounts}

The proof hinges on a change in the size of the main term at $\scrit=1-1/d$. Write
\[
  \mathbb S=\{s:0<\Real s<1\},\qquad \alpha=(d-1)/2>1 .
\]
We seek a real completely multiplicative sequence $a$ for which
\begin{equation}\label{j4:eq:family}
 F(s)=\sum_{n\ge1}a(n)n^{-s}\quad(\Real s>1),\qquad
 \Lambda(s)=\Lambda(1-s)=\overline{\Lambda(\bar s)} .
\end{equation}
In \Cref{j4:sec:radial} we interpolate a continuous density at the primes in the coordinate $n^{1/d}$. For a point mass in an interval of length $\asymp P^{1-u}$ in $(P,2P]$, the radial transform of the interpolation error is $O(P^{-\alpha u})$ uniformly in the transform variable (\Cref{j4:lem:transform}). For $d\le5$, a single level $u<1/2$ gives $\alpha u<1$, while at $u\ge1/2$ the pointwise prime count no longer guarantees enough nodes. The subdivision of \Cref{def:subdivision} gives total length $O(P^{\rho(u)})$ at each level with $\rho(u)<\alpha u$.

The interpolated series is a sum of a main term and a remainder, as in \eqref{j4:eq:main}. At height $T$ the main term has size $T^{D(1-\sigma)-1/2+o(1)}$ before two modifications. In \Cref{j4:sec:density} we increase it at $T^{\gamma+o(1)}$ selected heights by a factor $T^{(1-\gamma)/2+o(1)}$, moving the transition from $\scrit$ to $1-\gamma/d$. A second modification, made simultaneously with the choice of the prime coefficients in \Cref{j4:sec:equations}, ensures that the main term dominates throughout $b\le\Real s\le1-b$. Both modifications use translates of $1/\cos(s-1/2)$.

\begin{proposition}\label{prop:twocounts}
For each sufficiently large $Q$ the fixed point of \Cref{sec:jointfixed} gives a function with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item All but $o(T\log T)$ zeros of $\Lambda$ with $T\le\Imag s\le2T$ are simple and at distance $o(1)$ from the union of the lines $\Real s=1/d$ and $\Real s=\scrit$.
\item For each fixed $0<\gamma<1$ and all sufficiently large $T$, at least $T^{\gamma+o(1)}$ simple zeros in this height interval satisfy $\Real s=1-\gamma/d+o(1)$.
\end{enumerate}
\end{proposition}

In \Cref{j4:sec:zeros} we prove both assertions by applying Rouch\'e's theorem to the approximation \eqref{j4:eq:localmodel} on discs of radius $\asymp1/\log T$. Part~(i) forces primitivity. For any $\sigma<1$ in \eqref{j6:eq:profile}, part~(ii) gives the lower bound for every exponent $\gamma<\min(1,d(1-\sigma))$, including at $\sigma=\scrit$.

\section{Radial interpolation at the primes}\label{j4:sec:radial}

The reflection identity below holds for every real $d>1$. From \Cref{j4:sec:prime} onwards we use $d>3$.

\subsection{Coordinates and reflection}\label{j4:sec:coordinates}

We pass from $n>0$ to the radial coordinate $r$ by
\[
 r(n)=(n/Q)^{1/d},\qquad
 \OmD(r)=\frac{2\pi^D}{\Gamma(D)}r^{d-1}\dd r
        =\frac{\pi^D}{\Gamma(1+D)}\,\frac{\dd n}{Q}.
\]
A continuous real density $f$ of the radial variable denotes the measure $f(r(n))\dd\Omega(r(n))$ in $n$. We write $\delta_n$ for a point mass at any $n>0$ in this coordinate, and $\delta=\delta_1$. For $y>0$ we put
\[
  \Th_\nu(y)=\int_0^\infty
       \exp(-\pi y r(n)^2)\dd\nu(n),\qquad
  (\cR\phi)(y)=y^{-D}\phi(1/y).
\]
We call a measure $\nu$ \emph{symmetric} if $\Th_\nu(y)=y^{-D}\Th_\nu(1/y)$ for $y>0$. For $z>0$ put $j(z)=\Gamma(D)(\pi z)^{1-D}J_{D-1}(2\pi z)$. Poisson's integral~\cite[10.9.4]{DLMF} gives its even entire extension with $j(0)=1$. For compactly supported finite measures we define the radial density $\widehat\nu(t)=\int j(r(n)t)\dd\nu(n)$. We use
\begin{align}
 |j^{(l)}(z)|&\ll_{d,l}(1+|z|)^{-\alpha}\qquad (z\in\R,\ l\ge0),\label{j4:eq:bessel}\\
 \Th_{\widehat\nu}&=\cR\Th_\nu.\label{j4:eq:reflection}
\end{align}
The Hankel asymptotics~\cite[10.17.5--10.17.6]{DLMF} bound $j$ by $O_d(|z|^{-\alpha})$ on $|\Imag z|\le1$, $\Real z\ge1$, so Cauchy's estimates give \eqref{j4:eq:bessel}. For \eqref{j4:eq:reflection} we integrate Weber's formula~\cite[10.22.51]{DLMF}
\[
 \int_0^\infty j(rt)e^{-\pi yt^2}\dd\Omega(t)=y^{-D}e^{-\pi r^2/y}
\]
against $\nu$ at $r=r(n)$.

\subsection{The interpolation intervals}\label{j4:sec:prime}

The length bound at level $u$ must give convergence of the radial transform and a mean square saving in the central strip. By \eqref{j4:eq:width} we may fix $1<c_1<5/4$ so close to one that
\begin{equation}\label{j6:eq:margins}
 3c_1^2<d,\qquad (d-2c_1^2)b>1/2 .
\end{equation}
We use \Cref{def:subdivision} with finitely many levels from $u_0=1/(2c_1)$ to $u_M=1/c_1$, spaced so that $2u_{i+1}-u_i<c_1u_i$ for $i<M$. We fix an integer $k>\alpha$ with $k(c_1-1)>2c_1^2+3$. By \Cref{lem:ulevels} and the trivial bound at the last level, the pieces retained at level $u$ have total length $O(P^{\rho(u)})$ with $\rho(u)=c_1u<\alpha u$. Moreover,
\begin{equation}\label{j4:eq:grid}
 1-d(1-x)+c_1\frac{1+\rho(u)-2x}{u}<\frac12
\end{equation}
on a neighbourhood of $[b,1-b]$. Indeed the left side is affine in $x$. At $b$ and $1-b$ its maxima over $u$ are $1-d(1-b)+c_1^2(3-4b)$ and $1-(d-2c_1^2)b$, respectively. The first is smaller by $(d-3c_1^2)(1-2b)$.

We take the intervals open on the left and closed on the right on each dyadic range $(P,2P]$ with $P\ge\Pstar=2^{\lfloor0.8\log_2 Q\rfloor}$. For the initial interval $I=(0,\Pstar]$ we define $J_r(I)$ using the $k$ equal subintervals of its right half. Each such middle third contains $\gg_k\Pstar/\log\Pstar$ primes by the prime number theorem.

In an ordinary interval $I$ of length $Y\asymp P^{1-u}$ we put
\[
       B=(P/Q)^{1/d},\qquad \varrho=BY/P\asymp B P^{-u}.
\]
The radii are comparable to $B$, their diameter is $O(\varrho)$, and the radii from different $J_r(I)$ have separation $\gg\varrho$. In the initial interval the last two estimates hold with $\varrho=(\Pstar/Q)^{1/d}$, and the radii in the $J_r(I)$ are comparable to this $\varrho$.

To move a point mass at $n\in I$ to primes while preserving the first $k$ radial moments, we use \eqref{eq:ls} with $J=k$ and nodes the primes in $\bigcup_r J_r(I)$. We set the weights at all other primes equal to zero. For endpoints $a_I<b_I$ the coordinate and the resulting measure are
\[
 t_x=\frac{x^{1/d}-a_I^{1/d}}{b_I^{1/d}-a_I^{1/d}},\qquad
 \Dr\delta_n=\sum_{p\in\mathcal P_I} \omega_p(n)\delta_p .
\]
The separation just established gives \eqref{eq:Minverse} in this coordinate, so
\begin{equation}\label{j6:eq:grid}
 \sum_p|\omega_p(n)|\ll1,\qquad |\omega_p(n)|\ll(\log P)/Y,
 \qquad \omega_p(n)\ne0\ \Longrightarrow\ p,n\in I,\ p>\Pstar/2 ,
\end{equation}
with $P=Y=\Pstar$ on the initial interval.

We identify a real sequence $\bb=(b_p)$ with the measure $\sum_pb_p\delta_p$ and extend $\Dr$ linearly to measures. Since $t_n$ is affine in $n^{1/d}$, \eqref{eq:ls} gives on each $I$, for every polynomial $P_1$ of degree $<k$,
\begin{equation}\label{j4:eq:exact}
    \int_I P_1(n^{1/d})\dd(\Dr\nu)(n)
     =\int_I P_1(n^{1/d})\dd\nu(n).
\end{equation}

\subsection{The radial transform of the interpolation error}

Let $\cF$ be the real Banach space of continuous real functions on $[0,\infty)$ with
\[
          \nx{f}=\sup_{t\ge0}(1+t)^\xi |f(t)|<\infty
\]
for a sufficiently small fixed $\xi>0$. For a continuous density $G$ and a measure $C$ on the composite integers $n\ge(\Pstar/2)^2$ we put
\[
       |G|_\eta=\sup_{n>0}(1+n)^{-\eta}|G(r(n))|,
       \qquad |C|_\eta=\sup_n n^{-\eta}|C(\{n\})| ,
\]
and define
\[
             \cT\nu=\widehat{(I-\Dr)\nu}
\]
by forming $\nu-\Dr\nu$ on each interval before transforming and summing. The transforms of the two measures separately need not converge.

\begin{lemma}\label{j4:lem:transform}
For some $\beta>0$ and all sufficiently small fixed $\xi,\eta>0$, the interval sums converge absolutely in $\cF$, and
\[
       \nx{\cT G}\ll Q^{-\beta}|G|_\eta,\qquad
       \nx{\cT C}\ll Q^{1-\beta}|C|_\eta,\qquad
       \Th_{\cT\nu}=\cR\Th_{(I-\Dr)\nu}.
\]
\end{lemma}

\begin{proof}
For a unit point mass in an ordinary interval, Taylor expansion, \eqref{j4:eq:exact} and \eqref{j4:eq:bessel} give
\[
       |\cT\delta_n(t)|\ll (1+Bt)^{-\alpha}\min(1,(\varrho t)^k),
\]
comparing the radii in the interval. Since $u\ge0.4>1/d$, $\varrho\ll1$, and splitting at $\varrho t=1$ gives
\[
    \nx{\cT\delta_n}\ll \varrho^{-\xi}(\varrho/B)^\alpha
         \ll Q^{\xi/d}P^{\xi-\alpha u}.
\]
On an interval of length $Y$ at scale $P$, the total variation of $G\dd\Omega$ is $O(YP^\eta Q^{-1}|G|_\eta)$ and that of $C$ is $O(YP^\eta|C|_\eta)$. Thus the sum of the norms at scale $P$ is
\[
 \ll Q^{\xi/d}P^{\xi+\eta-\varsigma}
   \big(Q^{-1}|G|_\eta+|C|_\eta\big),\qquad
 \varsigma=\min_u(\alpha u-\rho(u))>0 .
\]
For sufficiently small $\xi,\eta$ the dyadic sum over $P\ge\Pstar$ saves a fixed power of $Q$.

The initial interval contains no atoms of $C$. At radius $0<r\le(\Pstar/Q)^{1/d}$ the kernel and its interpolant have $\cF$-norm $O(r^{-\xi})$, since the interpolating primes have radii $\gg r$. Integration gives $O(\Pstar^\eta(\Pstar/Q)^{1-\xi/d}|G|_\eta)$. This integrable bound allows us to truncate the initial interval away from zero and pass to the limit in $\cF$. For each $y>0$ the identity \eqref{j4:eq:reflection} passes to the sum by norm convergence in $\cF$ on the left and Gaussian decay against measures of polynomial growth on the right.
\end{proof}

\subsection{The interpolation equations and the functional equation}\label{j4:sec:system}

For a real prime sequence $\bb$ vanishing below $\Pstar/2$, let $a_\bb$ be its completely multiplicative extension with $a_\bb(1)=1$, and put
\[
 C_\bb=\sum_{n\ \mathrm{composite}}a_\bb(n)\delta_n .
\]
Its support lies in $[(\Pstar/2)^2,\infty)$. For a real symmetric continuous density $G$ with $|G|_\eta<\infty$ we seek $f\in\cF$ and $\bb$ satisfying
\begin{align}
     f&=\widehat\delta+\cT(C_\bb-f-G),                  \label{j4:eq:f}\\
     \bb&=\Dr(f+G-C_\bb),                                 \label{j4:eq:b}
\end{align}
where $\widehat\delta(t)=j(r(1)t)$. For measures $\nu$ of polynomial growth we put, whenever the integral converges,
\[
    J_s(\nu)=\int_1^\infty
      \big(y^{Ds}+y^{D(1-s)}\big)\Th_\nu(y)
                       \frac{\dd y}{y}.
\]
For real measures $J_s(\nu)$ has both symmetries in \eqref{j4:eq:family}. For symmetric $\nu$ it agrees on the strip of convergence with the Mellin transform
\[
 \cL_\nu(s)=\int_0^\infty y^{Ds}\Th_\nu(y)\frac{\dd y}y .
\]

\begin{lemma}\label{j4:lem:axioms}
Suppose that $f\in \cF$ and $\bb$ satisfy \eqref{j4:eq:f} and \eqref{j4:eq:b}, with $|b_p|\le1/2$ and $\sum_p|b_p|/p<\infty$, and let $a=a_\bb$. Then
\begin{equation}\label{j4:eq:residual}
      \nu=\sum_{n\ge1}a(n)\delta_n,\qquad
                  \nu=\mathcal E+f+G,\qquad
      \mathcal E=\delta+(I-\Dr)L,\qquad
                     L=C_\bb-f-G,
\end{equation}
and $\nu$ is symmetric. The function $F(s)=\sum_na(n)n^{-s}$ belongs to $\Sel$, has the Euler product $\prod_p(1-b_pp^{-s})^{-1}$, which converges absolutely and is nonzero on $\Real s\ge1$, and satisfies \eqref{j4:eq:family} with $(Q\pi^{-D})^s\Gamma(Ds)F(s)=J_s(\nu)$.
\end{lemma}

\begin{proof}
The identity for $\nu$ follows from \eqref{j4:eq:b}. \Cref{j4:lem:transform} and \eqref{j4:eq:reflection} give $\Th_f=\cR\Th_{\mathcal E}$ by \eqref{j4:eq:f}. Since $G$ is symmetric and $\cR^2=I$, so is $\nu$. The coefficients satisfy $|a(n)|\le1$. For $\Real s>1$ the coefficients of $\log F$ at $p^j$ are $b_p^j/j$, which gives the Euler axiom with exponent zero, and since $\sum_p|b_p|/p<\infty$ the product and the Dirichlet series converge absolutely on $\Real s\ge1$ and the product is nonzero there. The Bochner--Chandrasekharan--Narasimhan modular relation~\cite[Theorem~1.1]{BDGZ}, with $\lambda_n=\mu_n=(n/Q)^{1/D}/2$, $\delta=D$, $x=2\pi y$ and Mellin variable $Ds$, identifies the symmetry of $\nu$ with \eqref{j4:eq:family}. There is no polar term. The completed function is $J_s(\nu)$, since the split Mellin integral agrees with $(Q\pi^{-D})^s\Gamma(Ds)F(s)$ for $\Real s>1$. The decay $\Th_\nu(y)\ll_Q e^{-c_Qy}$ at infinity bounds this entire integral by $\exp(O_Q((B+1)\log(B+2)))$ on $|s|\le B$. Division by the completing factor preserves finite order.
\end{proof}

To separate the contribution of $G$ from the interpolation error, write
\[
      C(s)=(Q\pi^{-D})^s\Gamma(Ds),\qquad
      X(s)=C(1-s)/C(s).
\]
For a symmetric continuous density $G$ of polynomial growth, $\Th_G(y)=O(y^{-D})$ at infinity and hence $O(1)$ at zero. Thus $\cL_G$ is holomorphic on $\mathbb S$. If $G$ decreases rapidly, Gaussian integration gives $\cL_G(s)/C(s)=\int n^{-s}\dd G(n)$. For $L$ as in \eqref{j4:eq:residual} we put
\begin{equation}\label{j4:eq:Eblocks}
 E(s)=1+E_0(s)+\sum_{P,u} E_{P,u}(s),
\end{equation}
where $E_0$ is the integral of $n^{-s}$ against $(I-\Dr)L$ on the initial interval, and $E_{P,u}$ is the same integral over the retained pieces of level $u$ at scale $P$. These block integrals are defined for general $L$ without a symmetry assumption.

\Needspace{5\baselineskip}
\begin{lemma}\label{j4:lem:strip}
Suppose that $L$ has a continuous density bounded by $M(1+n)^\eta$ with respect to $\dd n$ and atoms at integers bounded by $Mn^\eta$. For $\sigma=\Real s$ in a compact subinterval of $(0,1)$ and $H=2+|\Imag s|$,
\begin{align}
 |E_0(s)|&\ll M\Pstar^{1-\sigma+\eta},\label{j4:eq:Efirst}\\
 |E_{P,u}(s)|&\ll MP^{\rho(u)-\sigma+\eta}
                      \min(1,(H P^{-u})^k),\label{j4:eq:Etail}
\end{align}
so that \eqref{j4:eq:Eblocks} converges locally uniformly on $\mathbb S$ for all sufficiently small $\eta\ge0$, since $ku_0>1+\eta$. Moreover
\begin{equation}\label{j4:eq:expand}
 E_{P,u}(s)=\sum_{P<n\le2P}a_n^*n^{-s}
                      +\int_P^{2P} v^*(y)y^{-s}\dd y,
\end{equation}
where both supports have cardinality or length $O(P^{\rho(u)})$, $|v^*|\ll MP^\eta$ and $|a_n^*|\ll MP^\eta\log P$. If $f$ and $\bb$ are as in \Cref{j4:lem:axioms}, the atoms of $E$, including the initial one, are the coefficients $a(n)$, and
\begin{equation}\label{j4:eq:main}
 F(s)=\frac{\cL_G(s)}{C(s)}
               +E(s)+X(s)E(1-s)
               \qquad(s\in\mathbb S).
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{j4:eq:Efirst} we integrate $n^{-\sigma}$ from zero, using that the interpolating primes in the initial interval belong to its right half. On a piece $I$ of level $u$, Taylor's formula for $v^{-ds}$ with $v=n^{1/d}$ and \eqref{j4:eq:exact} bound the integral over $I$ by $O(|L|(I)P^{-\sigma}\min(1,(HP^{-u})^k))$, where $|L|$ denotes total variation. Summing over $I$ gives \eqref{j4:eq:Etail}. The bounds in \eqref{j4:eq:expand} follow from \eqref{j6:eq:grid} and the lower bound for the interval lengths. By \eqref{j4:eq:residual} the atoms of $\mathcal E$ are those of $\nu$, since $f$ and $G$ are continuous.

For \eqref{j4:eq:main}, the Gaussian transform of $\delta_n-\Dr\delta_n$ on an ordinary interval has absolute integral against $y^{D\sigma}\dd y/y$ of order $O(Q^\sigma P^{-\sigma-ku})$, locally uniformly in $\sigma$. Indeed, on comparable radii the $k$th derivative of the Gaussian is $O_k(y^{k/2}\exp(-c'yB^2))$. Multiplying by $O((BP^{-u})^k)$ and integrating gives the bound. On the initial interval the corresponding bound $O(Q^\sigma n^{-\sigma})$ is integrable against the bounded density there. Summing against the total variation of $L$ now gives $C(s)E(s)$ as the Mellin transform of $\Th_{\mathcal E}$. Since $\Th_f=\cR\Th_{\mathcal E}$, the Mellin transform of $\Th_f$ is $C(1-s)E(1-s)$. The contribution of $G$ is $\cL_G$, proving \eqref{j4:eq:main}.
\end{proof}

\section{The main term and the choice of heights}\label{j4:sec:density}

By \eqref{j4:eq:main} the density $G$ determines the main term $\cL_G(s)/C(s)$. We first choose a symmetric density $g$ for which $\cL_g$ has no zeros in $\mathbb S$. We then add symmetric densities to increase the modulus of the transform at selected heights. The decay of the density at large radii will give $|a_F(p)|\le W(p)$ after interpolation.

\subsection{Symmetric densities}

We use \eqref{eq:mainterm} with gamma factor $\pi^{-Ds}\Gamma(Ds)$, $h=D$ and $\tau=0$. To introduce the weight $W(x)$ we use $A(v)=c_W v^\vartheta$, with the principal power on $\Real v>0$. On the positive axis $A$ is subadditive, $A(v)=o(v)$ and $A(v+O(1))=A(v)+o(1)$. Since $\Real Z_*(s)\ge5$ for $-0.4\le\Real s\le1.4$, we may substitute $\tfrac D2\log Z_*(s)$ directly into $A$. Put
\begin{equation}\label{j4:eq:Wfactor}
 \mathcal H_0(s)=
 \frac{Z_*(s)^{(D-1)/2}}{(2\cos(\pi(s-1/2)/2))^D}
 \frac{\exp\big(-A(\tfrac D2\log Z_*(s))\big)}{1+\tfrac12\log Z_*(s)} .
\end{equation}
This function is holomorphic and zero-free on the strip, real on the real axis and invariant under $s\mapsto1-s$. On the critical line $Z_*(1/2+it)=25/4+t^2$ and $2\cos(i\pi t/2)=2\cosh(\pi t/2)$, so $\mathcal H_0(1/2+it)>0$. We distinguish the two normalizations
\begin{equation}\label{j4:eq:models}
 M_{\rm rad}(s)=\frac{\pi^{Ds}\mathcal H_0(s)}{\Gamma(Ds)},\qquad
 M(s)=Q^{-s}M_{\rm rad}(s)=\frac{\mathcal H_0(s)}{C(s)} .
\end{equation}
For $s=\sigma+it$ and $H=2+|t|$ we shall use
\begin{align}
 |M(s)|&\asymp Q^{-\sigma}H^{D(1-\sigma)-1/2}
                   \frac{W(H^D)}{1+\log H}, \label{j4:eq:height}\\
 \frac{M'}M(s)&=-\log Q-D\log(Dt/\pi)+O(t^{-1}),\qquad
 \left(\frac{M'}M\right)'(s)=\frac{iD}t+O(t^{-2})\quad(t\to+\infty).
 \label{j4:eq:derivative}
\end{align}
Estimate \eqref{j4:eq:height} holds on the whole strip for $|t|\ge1$ and on closed substrips of $\mathbb S$ for all $t$. Write $L_*=\tfrac12\log Z_*(s)$ and $\phi=\pi(s-1/2)/2$. As $|t|\to\infty$, $L_*=\log|t|+O(|t|^{-1})$, so the last factor in \eqref{j4:eq:Wfactor} is asymptotic to $W(H^D)/(1+\log H)$. Stirling's formula and $2\cos\phi=\ee^{i\phi}+\ee^{-i\phi}$ give
\[
 \left|\frac{\pi^{Ds}}{\Gamma(Ds)}\right|\sim
 \frac{\pi^{D\sigma}}{\sqrt{2\pi}}(D|t|)^{1/2-D\sigma}\ee^{\pi D|t|/2},
 \qquad |2\cos\phi|^{-D}\sim\ee^{-\pi D|t|/2}.
\]
The exponentials cancel, and multiplying by $|Z_*(s)|^{(D-1)/2}\sim |t|^{D-1}$ gives the power $|t|^{D(1-\sigma)-1/2}$. For bounded $t$, \eqref{j4:eq:height} follows by compactness since $1/\Gamma(Ds)\ne0$ in the stated ranges.

With $\psi=\Gamma'/\Gamma$, logarithmic differentiation gives
\[
 \frac{M'}M(s)=-\log Q+D\log\pi-D\psi(Ds)+\frac{\pi D}2\tan\phi
 +L_*'\left(D-1-DA'(DL_*)-\frac1{1+L_*}\right).
\]
As $t\to+\infty$, $\psi(Ds)=\log(Dt)+i\pi/2+O(t^{-1})$ and $\tan\phi=i+O(\ee^{-\pi t})$, so the imaginary constants cancel. Since $L_*^{(j)}\ll t^{-j}$ for $j=1,2$ and $A',A''$ are bounded on $\Real v\ge\tfrac D2\log5$, the term in $L_*'$ is $O(t^{-1})$ with derivative $O(t^{-2})$. As $\sec^2\phi=O(\ee^{-\pi t})$, the only term of order $t^{-1}$ in $(M'/M)'$ comes from $-D^2\psi'(Ds)=-D/s+O(t^{-2})=iD/t+O(t^{-2})$.

The translates
\[
 p_y(s)=1/\cos(s-1/2-iy)\qquad(y\in\R)
\]
have positive real part on the strip and are $O(\ee^{-|t-y|})$. Pairing $p_y$ with $p_{-y}$ preserves both symmetries. The corresponding densities are
\begin{equation}\label{j4:eq:inverse}
 \begin{pmatrix}g(x^{1/d})\\ H_y(x^{1/d})\end{pmatrix}
 =\frac{\Gamma(1+D)}{\pi^D}\frac1{2\pi i}
 \int_{(1.4)}M_{\rm rad}(s)
 \begin{pmatrix}1\\ p_y(s)+p_{-y}(s)\end{pmatrix}x^{s-1}\dd s .
\end{equation}

\begin{lemma}\label{j4:lem:inverse}
The densities $g,H_y$ are real, continuous and symmetric, with
$\cL_g=\mathcal H_0$ and $\cL_{H_y}=\mathcal H_0(p_y+p_{-y})$ on $\mathbb S$. We have
\begin{equation}\label{j4:eq:angularnorm}
 |g(r)|\ll1,\qquad |g(r)|\ll W(r^d)/(1+\log r)\quad(r\ge2).
\end{equation}
For $Y=1+|y|$ and $\lambda=1/d$,
\begin{equation}\label{j6:eq:Hy}
 |H_y(x^{1/d})|\ll Y^{-1/2}\min\{Y^D/x,(x/Y^D)^\lambda\},
 \qquad |\partial_{\log x}H_y(x^{1/d})|\ll Y^{1/2}.
\end{equation}
In particular $\nx{H_y}\ll Y^{-1/2+\xi/2}$.
\end{lemma}

\begin{proof}
The inverse Mellin transform of $\pi^{-Ds}\Gamma(Ds)$ is $D^{-1}\exp(-\pi x^{1/D})$. With $x=r^d$, either density $u$ in \eqref{j4:eq:inverse} therefore gives $\Th_u(t)=D\mathcal I(t^D)$ in \Cref{lem:mainterm}(ii), taking $\mathcal B$ equal to the last fraction of \eqref{j4:eq:Wfactor} times $1$ or $p_y+p_{-y}$. Both multipliers are bounded and symmetric. This gives the reflection and transform identities as well as continuity and the bound $O(x^{0.4})$ near zero.

For $H_y$ we can shift \eqref{j4:eq:inverse} to $\sigma=0$ or $1+\lambda$. Exponential localization at $\pm y$ gives $O(Y^{-1/2}(x/Y^D)^{\sigma-1})$ on either line, with an extra factor $Y$ after differentiation. This gives \eqref{j6:eq:Hy} and the norm bound since $Y^{D/d}=\sqrt Y$.

For $g$ we use cancellation on each interval $I\subset[K,2K]$, $K\ge1$. Uniformly for $0\le\sigma\le1.4$,
\begin{equation}\label{eq:radialosc}
 \left|\int_I M_{\rm rad}(\sigma+it)x^{\sigma+it-1}\dd t\right|
 \ll (x/K^D)^{\sigma-1}\frac{W(K^D)}{1+\log K}.
\end{equation}
Indeed the phase has second derivative $-D/t+O(t^{-2})$ by \eqref{j4:eq:derivative}. The amplitude has supremum and total variation bounded by $K^{-1/2}$ times the right side by \eqref{j4:eq:height}--\eqref{j4:eq:derivative}. The second derivative test~\cite[Lemma~4.4]{Tit} gives \eqref{eq:radialosc} for large $K$, and bounded $K$ is immediate.

For $x\ge2$ we move the contour to $\sigma=1-\lambda$ below height $x^{1/D}$ in absolute value and to $1+\lambda$ above it. The two joining segments cost $O(x^{-1/(2D)}W(x))$. By conjugation and \eqref{eq:radialosc} it remains to sum
\[
 \exp(-\lambda|\log x-D\log K|)\frac{W(K^D)}{1+\log K}
\]
over dyadic $K\ge1$, with $O(x^{-\lambda})$ for $|t|\le1$. Dividing by $W(x)/(1+\log x)$ bounds each summand by $O((1+v)\exp(A(v)-\lambda v))$ with $v=|\log x-D\log K|$, by subadditivity. The sum is bounded uniformly in $x$.
\end{proof}

For real $d_{-j}=d_j$ with $\sum_{j\in\Z}|d_j|(1+|j|)^{-1/2+\xi/2}<\infty$ we therefore have
\begin{equation}\label{j4:eq:packets}
 h=\tfrac12\sum_{j\in\Z}d_j H_j\in\cF,\qquad
 \cL_h(s)=\mathcal H_0(s)\sum_{j\in\Z}d_jp_j(s).
\end{equation}
Indeed the partial sums are symmetric and converge in $\cF$, so their theta functions are uniformly $O(\min(1,t^{-D}))$, justifying passage to the limit.

\subsection{Multipliers at random heights}\label{j6:sec:heights}

Suppose $U=R^v$ with $0<v<1$. At $s=1-v/d+iy$ with $y\asymp R$, \eqref{j4:eq:height} gives $|M(s)|=R^{(v-1)/2+o(1)}$ for fixed $Q$. A coefficient of size $(R/U)^{1/2}$ at $p_y$ cancels this power of $R$. We choose the heights at random to obtain cancellation among $U$ such terms and preserve the decay bound \eqref{j4:eq:angularnorm}.

We use the scales $R=(3/2)^l$ for large integers $l$. Every interval $[T,2T]$ then contains $[1.2R,1.3R]$ for some $T\le R<1.5T$, with room at both ends. For $B=2d$, $m=\lfloor\sqrt{\log R}\rfloor$ and $1\le j<m$ put
\begin{equation}\label{j6:eq:scales}
 U=U_{Rj}=\lfloor R^{j/m}\rfloor,\qquad a_{Rj}=\exp\big(-\sqrt{\log R}-A(B\log R)\big)\sqrt{R/U}.
\end{equation}
For each $(R,j)$ we choose a set $\mathcal Y_{Rj}$ of $U$ heights in $[1.2R,1.3R]$ and form
\begin{equation}\label{j6:eq:Z0}
 Z_0(s)=\sum_{R,j}a_{Rj}\sum_{y\in\mathcal Y_{Rj}}\big(p_y(s)+p_{-y}(s)\big),
\end{equation}
which converges locally uniformly on $0\le\Real s\le1+\lambda$ by the exponential decay of $p_y$, has positive real part there and has both symmetries in \eqref{j4:eq:family}.

\begin{lemma}\label{j6:lem:heights}
The sets $\mathcal Y_{Rj}$ can be chosen so that the following hold uniformly, with $y$ ranging over $\mathcal Y_{Rj}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item All but $o(U)$ points are \emph{isolated}, meaning that every other chosen height is at distance at least $(\log R)^2$.
\item For dyadic $1\le P\le R$ and complex $c_n$,
\begin{equation}\label{j6:eq:LS}
 \sum_y\Big|\sum_{P<n\le2P}c_nn^{-iy}\Big|^2\ll(U+P\log R)\sum_{P<n\le2P}|c_n|^2 .
\end{equation}
\item $\sup_{x>0}|\sum_yH_y(x^{1/d})|\ll\sqrt{U\log R/R}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We choose all heights independently and uniformly in their intervals.

(a) A given point has a neighbour within $(\log R)^2$ at the same scale with probability at most $q_R\ll m(\log R)^2R^{-1/m}$, by summing the lengths of the excluded intervals. Other scales are at distance $\gg R$. Markov's inequality bounds the probability that the proportion of such points exceeds $\sqrt{q_R}$ by $\sqrt{q_R}$. Since $m=\lfloor\sqrt{\log R}\rfloor$, we have $\sum_R m\sqrt{q_R}<\infty$.

(b) The matrices $X_y=v_yv_y^*$, $v_y=P^{-1/2}(n^{iy})_{P<n\le2P}$, are independent, positive semidefinite, of norm one, and $\mathbb EX_y\le CI/P$ by \eqref{eq:mvt}, as the interval has length $\asymp R\ge P$. The matrix Chernoff inequality~\cite{Tro12} bounds the probability that $\norm{\sum_yX_y}>C'U/P+5\log R$ by $PR^{-5}$. Summing over dyadic $P\le R$ gives $O(R^{-4})$ for each $j$. The bound so obtained persists for subsets, for $-y$ (conjugate coefficients) and for shifts $y+h$ (twisted coefficients).

(c) On $\Real s=1$ the average of $p_y(s)$ over $[1.2R,1.3R]$ has supremum and total variation $O(R^{-1})$ as a function of $\Imag s$, by convolution of $1/\cos(1/2+it)$ with the normalized interval indicator. Outside $[R/2,3R]$ it has exponentially small integral. In \eqref{j4:eq:inverse} we move to this line and apply \eqref{eq:radialosc} with $\sigma=1$ by partial integration on $[R/2,3R]$. The term for $p_{-y}$ is conjugate. Hence $\mathbb E_y H_y(x^{1/d})\ll R^{-1}$ uniformly in $x$.

For fixed $x$ the centred summands are independent and $O(R^{-1/2})$. Hoeffding's inequality gives
\[
 \Pr\left(\left|\sum_y\big(H_y(x^{1/d})-\mathbb E_yH_y(x^{1/d})\big)\right|
       >C\sqrt{U\log R/R}\right)\le 4R^{-cC^2}.
\]
The sum of the means is $O(U/R)$. A grid of mesh $R^{-4}$ in $|\log x|\le B\log R$ has $O(R^4\log R)$ points, and by \eqref{j6:eq:Hy} the error between grid points is $O(UR^{1/2}R^{-4})$. For $|\log x|>B\log R$ the bound $U$ times \eqref{j6:eq:Hy} suffices since $B>D+1$ and $\lambda(B+D)>1$.

For $C$ sufficiently large the three exceptional probabilities are summable over $R,j$. By the Borel--Cantelli lemma all three assertions hold simultaneously for all sufficiently large $R$.
\end{proof}

With these heights and the coefficients in \eqref{j6:eq:scales}, the series
\begin{equation}\label{j6:eq:gtilde}
 \widetilde g=g+\sum_{R,j}a_{Rj}\sum_{y\in\mathcal Y_{Rj}}H_y
\end{equation}
converges uniformly to a real symmetric continuous density satisfying \eqref{j4:eq:angularnorm}, with
\begin{equation}\label{j6:eq:Lg}
 \mathcal L_{\widetilde g}(s)=\mathcal H_0(s)(1+Z_0(s))\qquad(s\in\mathbb S).
\end{equation}
By \Cref{j6:lem:heights}(c) the contribution of each $\mathcal Y_{Rj}$ to \eqref{j6:eq:gtilde} is $O(\sqrt{\log R}\,\ee^{-\sqrt{\log R}-A(B\log R)})$. For $x=r^d\ge1$, the scales with $R^B\ge x$ therefore contribute $O(W(x)/(1+\log x))$, and those with $R^B<x$ contribute $O(x^{-1}\sum_{R<x^{1/B}}mR^{D+1/2})=O(x^{-1/2})$ by \eqref{j6:eq:Hy}, $a_{Rj}U\le R$ and $B>2D+1$. \Cref{j4:lem:inverse} gives the transform of each $H_y$, and the partial sums are symmetric and uniformly bounded with theta functions $O(\min(1,y^{-D}))$, which justifies \eqref{j6:eq:Lg} in the limit.

\section{Constructing the Euler product}\label{j4:sec:equations}

We take $G=S(\widetilde g+h)$ with $e=b/4$, $S=Q^{1-e}$ and $h$ a real symmetric density with $\nx h\le1$. The correction $h$ will keep the central strip free of zeros. For given $h$ and prime coefficients $\bb$ we can already solve \eqref{j4:eq:f} for $f$ and use \eqref{j4:eq:b} to obtain new coefficients $\bb'$.

\subsection{The prime coefficients}

Let $w$ be completely multiplicative with $w(p)=W(p)$. For the prime sequence $\bb$, viewed as a measure supported on $p\ge\Pstar/2$, and its composite part $C_\bb$ we use the same norm
\[
       \nw{\nu}=\sup_{n\ge1}|\nu(\{n\})|/w(n).
\]

\Needspace{5\baselineskip}
\begin{lemma}\label{j4:lem:inner}
For sufficiently large $Q$ and $\nw\bb\le Q^{-e/2}$, equation \eqref{j4:eq:f} has a unique solution $f\in\cF$, and
\[
 \nx f=o(S),\qquad \bb'=\Dr(f+G-C_\bb),\qquad \nw{\bb'}\le Q^{-e/2}.
\]
With the product topology on the prime sequences and the norm topology on $\cF$, the map $(\bb,h)\mapsto(\bb',f)$ is continuous.
\end{lemma}

\begin{proof}
Each composite coefficient contains at least two prime factors counted with multiplicity, so $\nw{C_\bb}\le Q^{-e}=S/Q$. By \Cref{j4:lem:transform}, $I+\cT$ has uniformly bounded inverse on $\cF$. Applying it to $\widehat\delta+\cT(C_\bb-G)$ and using \eqref{j4:eq:bessel} gives
\[
 \nx f\ll Q^{\xi/d}+Q^{-\beta}(Q\nw{C_\bb}+S)=o(S).
\]

For an ordinary piece $I$ of length $Y$ at scale $P$ we have
\[
 \sum_{n\in I}w(n)\ll YW(P)/\log P .
\]
Indeed, as in \Cref{lem:squarefree}, we apply \eqref{eq:shiu} with $\lambda=c_W(\log(2P))^{\vartheta-1}$ and the completely multiplicative function with values $W(p)p^\lambda$ at $p\le2P$ and zero at larger primes. These values are at most one, and at $p\le\sqrt{2P}$ at most $\exp(-c_W(1-2^{\vartheta-1})(\log p)^\vartheta)$. Thus the exponential in \eqref{eq:shiu} is bounded by \eqref{eq:mertens}, and $P^{-\lambda}\asymp W(P)$. Since $Y\ge P^{1-u_M}$, this proves the estimate. By \eqref{j6:eq:grid} it gives $\nw{\Dr C_\bb}\ll\nw{C_\bb}$.

For a continuous density $q$, the same interpolation bound gives
\[
 \frac{|(\Dr q)_p|}{W(p)}\ll\frac{\log P}{QW(P)}\sup_{n\in I}|q(r(n))|
\]
also on the initial interval. For $P\le Q$ the factor is $Q^{-1+o(1)}$. For $P>Q$ we have $W(P)\ge W(Q)W(P/Q)$ by subadditivity. The extra factor $(1+\log(P/Q))/W(P/Q)$ is absorbed by the decay in $\cF$ for $f,h$ and by \eqref{j4:eq:angularnorm} for $\widetilde g$. Thus
\[
 \nw{\bb'}\ll Q^{-1+o(1)}(\nx f+S)+\nw{C_\bb}\ll Q^{-e+o(1)}.
\]
Coordinatewise convergence of $\bb$ implies convergence of $C_\bb$ in $|\cdot|_\eta$ for every $\eta>0$ by the uniform bound on its atoms. Thus $f$ depends continuously on $(\bb,h)$ by \Cref{j4:lem:transform}, and each coordinate of $\bb'$ uses only one interval.
\end{proof}

For these inputs the measure $L=C_\bb-f-G$ satisfies the bounds of \Cref{j4:lem:strip} with $M\ll Q^{-e}$ and $\eta=0$, since $\OmD(r(n))\asymp\dd n/Q$. If $\bb'=\bb$, then \eqref{j4:eq:b} holds and $\sum_p|b_p|/p\le Q^{-e/2}\sum_pW(p)/p<\infty$. Hence \Cref{j4:lem:axioms,j4:lem:strip} give an entire $F\in\Sel$ satisfying \eqref{j4:eq:family} and \eqref{j4:eq:main}.

\subsection{A large-values estimate for the central strip}\label{j4:sec:bands}

By \eqref{j6:eq:Lg} the contribution of $S\widetilde g$ to $F/(SM)$ has real part at least one. Adding $Sh$ as in \eqref{j4:eq:packets} increases this real part by at least $d_j/2$ on
\[
 \cK_j=\{s:b\le\Real s\le1-b,\ |\Imag s-j|\le1/2\}
\]
when $d_j=d_{-j}\ge0$. Indeed for $x=\Real s-1/2$ and $v=\Imag s-j$,
\[
 \Real p_j(s)=\frac{\cos x\cosh v}{\cos^2 x+\sinh^2v}
 \ge\frac{\cos x}{\cosh v}>\frac12\qquad(s\in\cK_j).
\]
We choose the new coefficient $d_j'$ from the size of the full error on this rectangle. For $\bb,h$ as in \Cref{j4:lem:inner}, with $E$ given by \eqref{j4:eq:Eblocks}, put
\begin{equation}\label{j4:eq:excess}
 V_j=\max_{s\in\cK_j}\left|\frac{E(s)}{SM(s)}\right|,\qquad
 d_j'=(16V_j-1)_+ .
\end{equation}
Both sequences are even since the measures are real. We write $j\sim T$ for $T\le1+|j|<2T$, with $T\ge1$ dyadic.

\begin{lemma}\label{j4:lem:cost}
For some $\eta>0$ independent of sufficiently small $\xi>0$, uniformly in $\bb,h$,
\begin{equation}\label{j4:eq:cost}
 \sum_{j\sim T}d_j'\ll Q^{-b}T^{1/2-\eta}.
\end{equation}
\end{lemma}

\begin{proof}
We keep only the blocks in \eqref{j4:eq:Eblocks} with $P\le T^{c_1/u}$. The rest at each level contribute $O(Q^{-e}T^{c_1(1-\sigma)/u-k(c_1-1)})=O(Q^{-e}T^{-3})$ by \eqref{j4:eq:Etail}. For $s\in\cK_j$, $j\sim T$, we have $Db>1/2$, so \eqref{j4:eq:height} and \eqref{j4:eq:Efirst} give
\[
 \frac{|1+E_0(s)+\sum_{P,u:\,P>T^{c_1/u}} E_{P,u}(s)|}{|SM(s)|}
 \ll Q^{e-b}+(\Pstar/Q)^b+Q^{-b}<1/32
\]
for large $Q$. Let $\cJ=\{j\sim T:V_j>1/16\}$ and $R_0=|\cJ|$. For each $j\in\cJ$ choose $s_j=x_j+it_j$ attaining the maximum in \eqref{j4:eq:excess}. With $U_{j,P,u}=|E_{P,u}(s_j)/(SM(s_j))|$, Cauchy--Schwarz over the $O(\log(2T))$ remaining pairs gives
\begin{equation}\label{j4:eq:mom}
 \sum_{j\in\cJ}V_j^2\ll\log(2T)\sum_{P,u:\,P\le T^{c_1/u}}\sum_{j\in\cJ}U_{j,P,u}^2 .
\end{equation}

For $T<P\le T^{c_1/u}$ we use \eqref{eq:mvt} for the polynomial in \eqref{j4:eq:expand} and Plancherel in $\log y$ for the integral. On a small enlargement of $[b,1-b]$ these give
\[
 \int_{T-3\le|t|\le2T+2}|E_{P,u}(x+it)|^2\dd t
 \ll Q^{-2e}(\log P)^2 P^{1+\rho(u)-2x}.
\]
Dividing by $|SM(x+it)|^2$ inside the integral gives a bound
\[
 Q^{-2(1-x)}T^{1-d(1-x)+o(1)}P^{1+\rho(u)-2x}.
\]
If the exponent of $P$ is nonnegative, \eqref{j4:eq:grid} bounds the exponent of $T$ strictly below $1/2$. Otherwise $db>1$ suffices. The sub-mean inequality on small discs centred at the $s_j$ now gives $\sum_{j\in\cJ}U_{j,P,u}^2\ll Q^{-b}T^{1/2-\eta_1}$ for some $\eta_1>0$, since the discs have bounded overlap.

For $P\le T$ we need a bound that depends on the number of exceptional ordinates. Consider $D_T c=(\sum_{P<n\le2P}c_n(n/P)^{-it_j})_{j\in\cJ}$. By duality its squared norm is bounded by a constant times the largest absolute row sum of the Gram matrix
\[
 \sum_{n\ge1}\psi(n/P)(n/P)^{i(t_k-t_j)},\qquad
 \psi(y)=y^{-1/2}(e^{-y/2}-e^{-y}),
\]
since $\psi$ is positive and bounded below on $[1,2]$. For $\log^2(5T)\le|t_k-t_j|\le5T$, Kerr's estimate~\cite[Lemma~30]{Ker} with $N=P$ and $\sigma=1/2$, together with the Lindel\"of bound for $\zeta$ under the Riemann hypothesis~\cite{Alp,Tit}, gives $O_\eps(P^{1/2}T^\eps)$. Each row has only $O(\log^2(5T))$ closer ordinates, with entries $O(P)$. Hence
\begin{equation}\label{j4:eq:gram}
 \|D_T\|_{\ell^2\to\ell^2}^2\ll_\eps T^\eps(P+R_0P^{1/2}).
\end{equation}
For the continuous part a smooth cutoff equal to one on $[1,2]$ and supported in $(1/2,3)$ gives Gram entries $O(P(1+|t_j-t_k|)^{-2})$ by integration by parts, hence squared norm $O(P)$. After extraction of $P^{-s_j}$ the factor $(n/P)^{-x_j}$ costs at most $\sum_{l\ge0}(\log 2)^l/l!=2$ in either operator norm, by expansion in powers of $-x_j\log(n/P)$.

The squared coefficient norms in \eqref{j4:eq:expand} are $O(Q^{-2e}P\log^2 P)$ for counting or Lebesgue measure. Since $D>1$ and $P\le T$, the bound from \eqref{j4:eq:height} is largest at $x_j=1-b$, giving
\[
 \frac{P^{-x_j}}{|SM(s_j)|}\ll Q^{e-b}T^{(1-db)/2+o(1)}P^{-1+b}.
\]
Together with \eqref{j4:eq:gram} this yields
\[
 \sum_{j\in\cJ}U_{j,P,u}^2
    \ll Q^{-2b}T^{1-db+o(1)}P^{2b}(1+R_0P^{-1/2}).
\]
The exponent of $T$ in the first term is at most $1-(d-2)b+o(1)$, and in the coefficient of $R_0$ at most $\max(1-db,1/2-(d-2)b)+o(1)$. By \eqref{j4:eq:width} these are strictly below $1/2$ and zero, respectively. Substitution in \eqref{j4:eq:mom} gives, for some $\eta>0$,
\[
 \sum_{j\in\cJ} V_j^2\ll Q^{-b}(T^{1/2-\eta}+R_0T^{-\eta}).
\]
Since $R_0\le256\sum_{j\in\cJ} V_j^2$, the last term can be absorbed for large $Q$. Now $d_j'\le256 V_j^2$ on $\cJ$ and $d_j'=0$ elsewhere. The exponents depend only on $d,b$ and the chosen levels.
\end{proof}

\subsection{The fixed point}\label{sec:jointfixed}

Let $K$ consist of the pairs $(\bb,\mathbf d)$ with $\nw\bb\le Q^{-e/2}$, $b_p=0$ below $\Pstar/2$, $d_j=d_{-j}\ge0$ and
\begin{equation}\label{j4:eq:sumd}
 \sum_{j\sim T}d_j\le C_2Q^{-b}T^{1/2-\eta}\qquad(T\ \text{dyadic}),
\end{equation}
where $C_2$ is the implicit constant in \eqref{j4:eq:cost}. This set is convex and compact in the product topology. For $\xi<2\eta$ sufficiently small the series for $h$ in \eqref{j4:eq:packets} converges uniformly in norm on $K$, with
\[
 \nx h\ll Q^{-b}\sum_{T\ \mathrm{dyadic}}T^{-\eta+\xi/2}\le1
\]
for large $Q$. Thus $\mathbf d\mapsto h$ is continuous, and \Cref{j4:lem:inner} gives $\bb'$ and $f$ continuously. Each finite sum in \eqref{j4:eq:Eblocks} depends continuously on $(\bb,\mathbf d)$ on every $\cK_j$, and \eqref{j4:eq:Etail} bounds the tails uniformly there. Hence the maxima in \eqref{j4:eq:excess} are continuous. By \Cref{j4:lem:cost} the map $(\bb,\mathbf d)\mapsto(\bb',\mathbf d')$ takes $K$ into itself, so the Schauder--Tychonoff theorem gives a fixed point.

At this fixed point write $Z(s)=\sum_{j\in\Z}d_jp_j(s)$. Equations \eqref{j6:eq:Lg} and \eqref{j4:eq:packets} give $\cL_G=S\mathcal H_0(1+Z_0+Z)$. Since $C(s)M(s)=\mathcal H_0(s)=\mathcal H_0(1-s)$ by \eqref{j4:eq:models}, \eqref{j4:eq:main} becomes
\begin{equation}\label{j4:eq:ratio}
 \frac{\Lambda(s)}{S\mathcal H_0(s)}
 =1+Z_0(s)+Z(s)+\frac{E(s)}{SM(s)}+\frac{E(1-s)}{SM(1-s)} .
\end{equation}
For $s\in\cK_j$ the two errors are each at most $(1+d_j)/16$ in modulus by \eqref{j4:eq:excess}, since $1-s\in\cK_{-j}$. All the multipliers have positive real part, so
\[
 \Real\frac{\Lambda(s)}{S\mathcal H_0(s)}
 \ge 1+\frac{d_j}{2}-\frac{1+d_j}{8}>0.
\]
Since $\mathcal H_0$ is zero-free by \eqref{j4:eq:Wfactor}, this excludes zeros throughout the closed strip. On the critical line $\Lambda$ is real by \eqref{j4:eq:family} and $\mathcal H_0$ is positive, so $\Lambda(1/2+it)>0$ for every real $t$.

\section{Counting the zeros}\label{j4:sec:zeros}

We first give the criterion for primitivity used in \Cref{sec:twocounts}. Concentration near two lines forces a large mean value on the critical line, as in the proof of \Cref{cor:primitive}.

\begin{lemma}\label{lem:primzeros}
Let $F\in\Sel$ have degree $d\ge3$, and suppose that for arbitrarily large $T$ all but $o(T\log T)$ zeros of $F$ with $T\le\Imag s\le2T$ lie within distance $o(1)$ of the union of the lines $\Real s=1/d$ and $\Real s=1-1/d$. Then for these $T$
\begin{equation}\label{eq:primmean}
 \int_{T-1}^{2T+1}|F(1/2+it)|\dd t\ge T^{d/4+1/2-o(1)}.
\end{equation}
Consequently $F$ is primitive, the Lindel\"of hypothesis fails for $F$, and the abscissa of absolute convergence of $F$ is $1$.
\end{lemma}

\begin{proof}
By \eqref{eq:rvm} and the symmetry of the zeros about the critical line, for fixed $1/2<x<1-1/d$ we have $N_F(x,T)\ge(d/(4\pi)-o(1))T\log T$ for these $T$. With $u=1/2$ in \eqref{eq:little} this gives $\int_{T_1}^{T_2}\log|F(1/2+it)|\dd t\ge(x-1/2)(d/2-o(1))T\log T$, and letting $x\to1-1/d$ and applying Jensen's inequality on $[T_1,T_2]\subset[T-1,2T+1]$ we obtain \eqref{eq:primmean}. A factorization into nonunits would bound the left side by $T^{(d+1)/4+o(1)}$ by \eqref{eq:productmean}, the Lindel\"of hypothesis by $T^{1+o(1)}$, and absolute convergence on $\Real s=\alpha<1$ by $T^{\max(1,(1+d\alpha/2)/2)+o(1)}$, by \Cref{lem:rd-moments}(ii) and the Cauchy--Schwarz inequality. All three exponents are smaller than $d/4+1/2$.
\end{proof}

\subsection{The remainder at ordinary and selected heights}

With $Q$ fixed, write \eqref{j4:eq:ratio} as
\begin{equation}\label{j4:eq:final}
 F(s)=SM(s)\big(1+Z_0(s)+Z(s)\big)+H(s),\qquad H(s)=E(s)+X(s)E(1-s).
\end{equation}
At the heights in either part of \Cref{prop:twocounts} the first summand changes by a factor of order one over distances of order $1/\log T$. We show that on this scale the second summand is nearly constant and rarely small. For the lower bound we multiply $H$ by a short truncation of $1/F$. Complete multiplicativity makes the product close to one in mean.

For $R\to\infty$ we use the following two averages. We write $\mathbb E_R$ for expectation and $\|\cdot\|_p$ for the associated $L^p$ norm.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item The uniform average on $[R,2R]$, with $U=R$.
\item The uniform average on the isolated points of $\mathcal Y_{Rj}$, with $R=(3/2)^l$, $j/m\to\gamma\in(0,1)$ and $U=U_{Rj}$ as in \eqref{j6:eq:scales}. There are $(1-o(1))U$ such points by \Cref{j6:lem:heights}(a).
\end{enumerate}
In both cases put $v=\log U/\log R$, $\sigma_R=1-v/d$ and $s_t=\sigma_R+it$. Thus $v$ tends to a fixed number in $(0,1]$. Let $N$ be the largest power of two with $N^2\le U/\log R$.

\begin{lemma}\label{j4:lem:mean}
For some $r>0$ depending on the limit of $v$,
\begin{equation}\label{eq:heightapprox}
 \left\|\sup_{|z|\le r}\left|H(s_t+z)-\sum_{n\le N}a(n)n^{-s_t-z}\right|\right\|_2=o(1).
\end{equation}
Given $\eps>0$ there is $K>1$ such that for all sufficiently large $R$, outside a set of probability at most $\eps$,
\begin{equation}\label{eq:typicalH}
 K^{-1}\le |H(s_t)|\le K,\qquad \sup_{|z|\le r/2}|H'(s_t+z)|\le K .
\end{equation}
\end{lemma}

\begin{proof}
For $P$ dyadic, $|h|\le1$ and either sign we have
\begin{equation}\label{eq:heightLS}
 \left\|\sum_{P<n\le2P}c_n n^{\pm i(t+h)}\right\|_2^2
 \ll \left(1+\frac{P\log R}{U}\right)\sum_{P<n\le2P}|c_n|^2 .
\end{equation}
This is \eqref{eq:mvt} in (i) and \eqref{j6:eq:LS} in (ii) for $P\le R$. For $P>R$ in (ii) the intervals of radius $1/2$ about the points are disjoint. The one-dimensional Sobolev inequality on these intervals and \eqref{eq:mvt} give the bound after factoring out $P^{\pm it}$, so differentiation costs only $\log(n/P)$. The same argument with Plancherel in $\log n$ bounds the squared norm for an integral on $(P,2P]$ by $O(P/U)$ times the squared $L^2(\dd n)$ norm of its coefficients.

Take $x$ near $\sigma_R$ and $x'=x$ or $1-x$. By \eqref{j4:eq:expand} and \eqref{eq:heightLS},
\begin{equation}\label{j4:eq:blocknorm}
 \|E_{P,u}(x'\pm i(t+h))\|_2
 \ll_Q (\log P)\left(1+\frac{P\log R}{U}\right)^{1/2}P^{\rho(u)/2-x'} .
\end{equation}
For $N^2\le P\le R^{c_1/u}$ put $w=\log P/\log R$ and $s=x+i(t+h)$. Since $N^2\asymp U/\log R$ and $|X(s)|\ll_Q R^{d(1/2-x)}$, the exponents of $R$ in the bounds from \eqref{j4:eq:blocknorm} for $E_{P,u}(s)$ and $X(s)E_{P,u}(1-s)$ are, apart from logarithms,
\[
 w\left(\frac{1+\rho(u)}2-x\right)-\frac v2,\qquad
 w\left(\frac{1+\rho(u)}2-(1-x)\right)-\frac v2+d\left(\frac12-x\right).
\]
Both are affine in $w$. At $x=\sigma_R=1-v/d$ the lower endpoint $w=v+o(1)$ gives upper bounds $v(1/2-\sigma_R)+o(1)$ and $(d-v)(1/2-\sigma_R)+o(1)$ since $\rho(u)\le1$. At $w=c_1/u$ we have $w\rho(u)=c_1^2$ and $c_1^2\le w\le2c_1^2$ since $1/2\le c_1u\le1$. The exponents there satisfy
\[
 \begin{aligned}
 \frac{c_1^2}2-\frac v2-w\left(\frac12-\frac vd\right)
 &\le v\left(\frac{c_1^2}d-\frac12\right),\\
 -\frac d2+\frac v2+\frac{c_1^2}2+w\left(\frac12-\frac vd\right)
 &\le -\frac d2+\frac v2+c_1^2\left(\frac32-\frac{2v}d\right).
 \end{aligned}
\]
By \eqref{j6:eq:margins}, replacing $c_1^2$ by $d/3$ strictly increases both right sides to $-v/6$. Since $v$ has a positive limit, all four bounds stay uniformly negative for $|x-\sigma_R|\le3r$ with $r>0$ small. These blocks contribute $o(1)$ in total, as does the tail by \eqref{j4:eq:Etail}.

For $P<N^2$ the contribution to $X(s)E(1-s)$ is $O_Q(R^{(d-v)(1/2-x)+o(1)})$. In $E(s)$ the integrals in \eqref{j4:eq:expand} contribute $O_Q(U^{-1/2}(N^2)^{1-x})=o(1)$ by Plancherel. On the initial interval the weighted density is integrable in $\log n$, so its transform tends uniformly to zero by the Riemann--Lebesgue lemma and compactness in $L^1$ as $x$ varies. By \Cref{j4:lem:strip} the discrete part of $E(s)$ up to $N^2$ is $\sum_{n\le N^2}a(n)n^{-s}$. The terms with $N<n\le N^2$ contribute $O_Q(N^{1/2-x})$ by summing \eqref{eq:heightLS}. This proves the approximation uniformly on the indicated vertical lines. The sub-mean inequality on discs gives \eqref{eq:heightapprox}.

Write $P_N(s)=\sum_{n\le N}a(n)n^{-s}$ and $D_N(s)=\sum_{n\le N}\mu(n)a(n)n^{-s}$, with $\mu$ the M\"obius function. Both have bounded second moments by \eqref{eq:heightLS}, also on the neighbouring lines. Thus $H$ and its derivative in \eqref{eq:typicalH} have bounded second moments by \eqref{eq:heightapprox} and Cauchy's formula. The coefficients of $P_ND_N-1$ vanish through $N$ by complete multiplicativity, and are bounded by the divisor function up to $N^2$. As $N^2\log R\le U$, another application of \eqref{eq:heightLS} gives
\[
 \|P_N(s_t)D_N(s_t)-1\|_2\ll_\eta N^{1/2-\sigma_R+\eta}=o(1)
\]
for small $\eta>0$. By Cauchy--Schwarz, $\|H(s_t)D_N(s_t)-1\|_1=o(1)$. Except where $|D_N(s_t)|>K/2$ or $|H(s_t)D_N(s_t)-1|>1/2$, we have $|H(s_t)|\ge1/K$. These bounds give \eqref{eq:typicalH}.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Simple zeros in the two ranges of heights}

\begin{proof}[Proof of \Cref{prop:twocounts}]
For $\eps>0$ take $r,K$ from \Cref{j4:lem:mean} and write $B(s)=1+Z_0(s)+Z(s)$. In case~(i) put $A_t=1$, and in case~(ii) put $A_t=a_{Rj}p_t(s_t)$. We claim that on a fixed disc about $s_t$, with radius reduced if necessary,
\begin{equation}\label{eq:multnear}
 B(s)=
 \begin{cases}
  1+o(1)&\text{in (i)},\\
  a_{Rj}\big(p_t(s)+o(1)\big)&\text{in (ii)}
 \end{cases}
\end{equation}
outside sets of probability $o(1)$. Indeed, exponential decay of the translates and \eqref{j4:eq:sumd} give
\[
 \mathbb E_R\sup_{|z|\le r}|Z(s_t+z)|\ll_Q R^{1/2-\eta}/U
\]
in both cases, using separation in (ii). This is $o(|A_t|)$ since $U|A_t|=R$ in (i) and $R^{(1+\gamma)/2+o(1)}$ in (ii). In (i) the analogous average for $Z_0$ in \eqref{j6:eq:Z0} is $o(1)$ by $a_{Rj}U_{Rj}\le R\ee^{-\sqrt{\log R}}$ and $m\le\sqrt{\log R}$ at each of the boundedly many comparable scales. In (ii) isolation places every other centre at distance at least $(\log R)^2$, and $a_{Rj}\to\infty$. This proves \eqref{eq:multnear}.

Let $\ell_R=D\log R$ and write $SM(s_t)A_t=\ee^{\mu_t}\xi_t$ with $\mu_t\in\R$ and $|\xi_t|=1$. Since $D(1-\sigma_R)=v/2$, the power $R^{(v-1)/2}$ in \eqref{j4:eq:height} cancels against $|A_t|=R^{(1-v)/2+o(1)}$. Hence $\mu_t=o(\ell_R)$ uniformly.

Suppose that \eqref{eq:typicalH} and \eqref{eq:multnear} hold at $t$. For bounded $z$ put $\delta=(\mu_t+z)/\ell_R=o(1)$. Along the segment from $s_t$ to $s_t+\delta$ we have $M'/M=-\ell_R+O_Q(1)$ by \eqref{j4:eq:derivative}, $p_t'=O(1)$ and $|H'|\le K$. Integrating these estimates and using $p_t(s_t)\asymp1$, we obtain
\[
 \begin{aligned}
 SM(s_t+\delta)&=SM(s_t)\exp\big(-\ell_R\delta+O_Q(|\delta|)\big)
                =SM(s_t)\ee^{-\mu_t-z}(1+o(1)),\\
 B(s_t+\delta)&=A_t(1+o(1)),\\
 H(s_t+\delta)&=H(s_t)+O(K|\delta|)=H(s_t)+o(1).
 \end{aligned}
\]
Substitution in \eqref{j4:eq:final} gives
\begin{equation}\label{j4:eq:localmodel}
 F\left(s_t+\frac{\mu_t+z}{\ell_R}\right)=H(s_t)+\xi_t\ee^{-z}+o(1)
\end{equation}
uniformly on compact sets. The zeros of $H(s_t)+\xi_t\ee^{-z}$ are $z_t+2\pi i k$, $k\in\Z$, where $z_t=\log(-\xi_t/H(s_t))$ with $|\Imag z_t|\le\pi$ and $|\Real z_t|\le\log K$. For fixed $0<\kappa<1/4$ and $|z-z_t|=\kappa$ we have $|H(s_t)+\xi_t\ee^{-z}|=|H(s_t)||1-\ee^{z_t-z}|\gg_\kappa K^{-1}$. Rouch\'e's theorem gives exactly one zero inside, necessarily simple, with real part $\sigma_R+o(1)$ in the original coordinate.

In (i) take $R=T$ and omit one unit at either end. The heights supplying a given zero $\rho$ all satisfy $|t-\Imag\rho|\le(\pi+\kappa)/\ell_T$. Thus there are at least
\[
 (1-\eps-o(1))\frac{T\ell_T}{2\pi+2\kappa}
\]
distinct simple zeros at distance $o(1)$ from $\Real s=\scrit$. Reflection doubles this count. By \eqref{eq:rvm} the total is $T\ell_T/\pi+O_Q(T)$, proving (i) as $\eps,\kappa\to0$.

In (ii) we take $T\le R<1.5T$ and $j=\lfloor\gamma m\rfloor$. The isolated heights in $[1.2R,1.3R]$ give disjoint discs inside the range $[T,2T]$ and hence $\gg U=T^{\gamma+o(1)}$ simple zeros with real part $1-\gamma/d+o(1)$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:combined}]
The fixed point in \Cref{sec:jointfixed} gives an entire $F\in\Sel$ with real completely multiplicative coefficients, $|a_F(p)|\le Q^{-e/2}W(p)$, the functional equation \eqref{j6:eq:ourfe}, no zeros in $b\le\Real s\le1-b$ and $\Lambda(1/2+it)>0$. By \Cref{j4:lem:axioms} its Euler product converges absolutely and is nonzero on $\Real s\ge1$. By reflection every zero of $\Lambda$ lies in $\mathbb S$. Part~(i) of \Cref{prop:twocounts} gives the asserted concentration, hence primitivity and abscissa of absolute convergence one by \Cref{lem:primzeros}. Part~(ii) and \Cref{thm:densityupper} give \eqref{j6:eq:profile} for this same $F$ at every $1/2\le\sigma<1$.
\end{proof}

\begin{proof}[Proof of \Cref{cor:lindelof}]
This follows from \Cref{cor:primitive} for the functions in \Cref{thm:density} and from \Cref{lem:primzeros} for the function in \Cref{thm:combined}.
\end{proof}

\pdfbookmark[1]{Open questions}{open-questions}
\subsection*{Open questions}

\Cref{conj:diag,conj:mixed} hold in degree one~\cite[Corollary, p.~211]{KP99}. The construction in \Cref{thm:range} starts in degree five.

\begin{question}
Do \Cref{conj:diag,conj:mixed} hold in degree two, and for which $2\le d\le4$ does part~(ii) of \Cref{conj:mixed} hold for pairs of primitive functions of degree $d$?
\end{question}

\begin{question}
Does \Cref{conj:ps} hold for $\GL_d$ over $\mathbb Q$ when $4\le d\le8$?
\end{question}

\pdfbookmark[1]{AI Declaration}{ai-declaration}
\subsection*{AI Declaration}
The construction and proof were discovered by OpenAI's GPT-6.3 Astra under the direction of the authors. The manuscript and the Lean formalization were written by Anthropic's Claude Opus~5.5. The authors take full responsibility for the content.

\Needspace{9\baselineskip}
\begingroup
\small
\pdfbookmark[1]{References}{references}

\endgroup

\end{document}